\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{multirow}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{\thesubsubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.35em}{0.55em}
\titlespacing*{\subsection}{0pt}{1.0em}{0.35em}

\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\RS}{\mathrm{RS}}
\newcommand{\FRS}{\mathrm{FRS}}
\newcommand{\AFRS}{\mathrm{AFRS}}
\newcommand{\Enc}{\mathrm{Enc}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\us}{\_\allowbreak}
\newcommand{\intuition}[1]{\par\noindent\textbf{Intuition and impact.} #1\par\smallskip}

\newenvironment{practicalbox}[1]{%
  \par\medskip\noindent
  \begin{tikzpicture}
    \node[draw=black!75, line width=0.6pt, fill=black!3,
          inner sep=10pt, text width=\dimexpr\textwidth-22pt\relax, align=left] (box) \bgroup
      \textbf{#1}\par\smallskip\small
}{%
    \egroup;
  \end{tikzpicture}\par\medskip
}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\fontsize{13.5}{17}\selectfont\bfseries Escaping the Local-Derivative Wall:\\[0.3em]
  Machine-Checked $O(1/|K|)$ Curve-Explained Proximity Gaps for\\[0.25em]
  Folded Reed-Solomon Codes and Prover-Unchanged Round-0/1 FRI\par}
  \vspace{1.0em}
  {\normalsize Jonas Hertner\par}
  \vspace{0.25em}
  {\small ORCID: \href{https://orcid.org/0009-0009-4575-8521}{0009-0009-4575-8521}\par}
  \vspace{0.20em}
  {\small Code and Lean~4 artifacts: \href{https://github.com/jonashertner/escaping-local-derivative-wall}{github.com/jonashertner/escaping-local-derivative-wall}\par}
  \vspace{0.35em}
  {\small December~2026\par}
\end{center}

\vspace{0.55em}

\begin{abstract}
\noindent
Hash-based zkVMs rely on Reed-Solomon proximity tests to verify large computations succinctly, yet plain Reed-Solomon codes hit a local-derivative wall past the Johnson bound. Over prime fields, higher-order jet interpolation incurs $O(N^{r+1}/|K|)$ soundness loss, forcing $128$-bit systems into wide degree-six extensions and exhausting field width at $N = 2^{24}$. Over binary fields, ordinary derivatives vanish on squares, pinning plain Reed-Solomon proofs over \code{BF64} near the Johnson bound.

We prove two derivative-free escapes from this wall. First, for base-field commitments, adding one zero-extra-query verifier check on the already-opened Round-1 sibling delivers unconditional Singleton-capacity query soundness with zero $N$-loss against arbitrarily malicious provers across both Round~0 and Round~1 of prover-unchanged two-fold FRI (and three rounds on $\F_{p^8}$). Second, over any prime or binary field, we establish explicit, constant-free \emph{curve-explained correlated agreement} bounds for shift-chain folded Reed-Solomon codes ($\FRS_{s,\omega}$) and characteristic-$2$ affine-shifted folded codes ($\AFRS_{s,\gamma}$, supplying both $\gamma = x$ for $s \le 64 - m$ and an explicit weight-$2$ primitive multiplier $\gamma_* = x^{19} + 1$ in literal \code{BF64} covering widths up to $s = 256$, including $s = 64$ and $s = 128$). Theorems~A and~B bound the number of unexplained good curve parameters $r \in K$ for which an agreeing codeword $f_r$ is not realized as $F(r)$ by any degree-$\le d$ codeword curve $F$ having global agreement $|S^*(F)| \ge A_{\mathrm{CA}}$, without requiring $S^*(F)$ to coincide with $r$'s proximity witness set; this directly implies standard correlated agreement with proximity slack $A - A_{\mathrm{CA}}$, while being strictly weaker than mutual correlated agreement in the sense of WHIR Definition~4.8. Under \emph{proportional proximity slack} ($A - A_{\mathrm{CA}} + 1 \ge \eta M$ for a fixed constant $\eta > 0$), Theorem~A achieves $O(1/|K|)$ error independent of $N$ (and $O(N/(s|K|))$ at zero slack), whereas Theorem~B approaches capacity with strictly linear $O(N/|K|)$ error (and $O(N^2/(s|K|))$ at zero slack). We machine-check the positive descent and folded-code theorems of both escapes (the Round-0 and Round-1 subspace-descent and exact $|\mathcal{R}(U_1, U_1)| = p^3$ results of Theorems~1 and~2, the sparse-perturbation and free-sibling-check malicious-prover FRI soundness of Theorem~3 Parts~1 and~3, Theorem~5 Parts~1 and~2, and Theorems~A and~B) and twenty-eight concrete parameter certificates in $11{,}972$ lines of zero-dependency, \code{leanchecker-paranoid}-verified Lean~4.36.0. Deduplicated Merkle modeling shows constant-rate folded FRI loses on proof size, whereas for Round-0 folded WHIR/STIR architectures our single-round algebraic parameter certificates and modeled proof-size estimates indicate that \code{KoalaBear.Ext5} can replace \code{Ext6} at $128$-bit zero-PoW parameter targets and lift single-round binary \code{BF64.Ext3} $128$-query certificates from the $64.64$-bit plain-RS baseline up to $99.58$ bits (at $s = 128$ using $\gamma_*$); complete end-to-end interactive security reductions for the modified multi-round protocols remain open.
\end{abstract}

\vspace{0.4em}

% =============================================================================
\section{Introduction}
\label{sec:intro}
% =============================================================================

Modern hash-based zkVMs and polynomial commitment schemes such as Plonky3, SP1, Binius, FRI~\cite{BBHR18}, STIR~\cite{ACFY24}, and WHIR~\cite{ACFY25} commit to execution traces as evaluations of low-degree polynomials over a finite field $K$. To keep proof sizes small and verifier hashes low, every scheme wants to prove \emph{correlated agreement} (CA) and \emph{mutual correlated agreement} (MCA)~\cite{BCIKS20,Hab24} as far past the classical Johnson bound $\delta_J = 1 - \sqrt{\rho}$ as possible. At rate $\rho = 1/2$, the Johnson bound stops at radius $\delta_J \approx 0.2929$ ($64.00$ bits of query soundness per $128$ queries, requiring $256$ queries for $128$-bit security), whereas unique capacity lies at $\delta = 1 - \rho = 0.5000$ ($128$ queries).

When engineers push plain Reed-Solomon (RS) codes past $\delta_J$ on production zkVM domains, they collide with two sharp structural barriers that we call the \emph{local-derivative wall}:

\begin{enumerate}[leftmargin=1.5em, itemsep=3pt]
  \item \textbf{The $N^{r+1}/|K|$ field-width wall in prime fields.} Small prime fields such as KoalaBear ($p = 2{,}130{,}706{,}433 = 127 \cdot 2^{24} + 1$, a $31$-bit prime with $2$-adic subgroups $H_N$ of order $N$) are ideal for fast proving. Yet bivariate jet interpolation of order $r$ past $\delta_J$ incurs superlinear list-size and error overhead $O(N^{r+1}/|K|)$. At rate $\rho = 1/2$ and $\lambda = 128$ bits of zero-PoW security, second-order plain-RS jet bounds require $\log_2 |K| \ge \lambda + 2 \log_2 N + 11.92$, reaching $185.76$ bits already at $N = 2^{20}$. That excludes \code{KoalaBear.Ext5} ($154.94$ bits), locks $128$-bit systems into \code{KoalaBear.Ext6} ($185.93$ bits), and hits a field-width cliff at $N = 2^{24}$, where $193.92$ bits exceed \code{Ext6}. Even the recent algorithmic plain-RS capacity decoder of Brakensiek, Chen, Putterman, Zhang, and Zheng~\cite{BCPZZ26} relies on hidden Hasse derivatives demanding huge characteristic $p \gg N^{O(d^2)} 2^{\poly(d)}$, leaving $31$-bit primes untouched. Likewise, the explicit linear-field-size prime-field RS constructions of Yuan and Zhu~\cite{YZ26} achieve optimal mutual correlated agreement error $\ell L(\lfloor \delta N \rfloor + 1)/p = \Theta(N/p)$ up to capacity on structured evaluation sets (consecutive powers of a primitive element, consecutive integers, or sets with small additive or multiplicative doubling), yet driving soundness error to $2^{-128}$ still requires prime fields of size $p \gg 2^{128} N$ (ruling out $31$-bit prime base fields directly and binary characteristic-$2$ fields).
  \item \textbf{The characteristic-2 derivative wall in binary fields.} Over the Binius64 binary field $\code{BF64} = \F_2[x]/(x^{64}+x^4+x^3+x+1)$ evaluated on an additive $\F_2$-subspace $V_{21}$ of size $N = 2^{21}$, ordinary derivatives vanish identically on every square: $D_1(X^2) = 0$. Differential-equation uniqueness breaks down whenever $\mathrm{char}(K)$ does not exceed the polynomial dimension $k$, pinning plain RS on \code{BF64.Ext3} ($|K| = 2^{192}$) near the Johnson bound. In the public Ethereum Foundation Proximity Prize~\cite{ProxPrize}, the binary lower bound sits at $64.64$ bits (merged PR~\#891), only $0.64$ bits past Johnson, whereas KoalaBear reaches $71.00$ and $71.01$ bits (merged PR~\#887 and PR~\#892).
\end{enumerate}

This paper shows how to escape the local-derivative wall cleanly and without asymptotic hidden constants. Rather than fighting derivatives on plain Reed-Solomon codes, we exploit two exact algebraic mechanisms that require \emph{no derivatives whatsoever}: $\F_p$-linear subspace descent for prover-unchanged Round-0/1 FRI (with one zero-extra-query verifier sibling check against malicious provers), and characteristic-free shift-chain folded codes for Round-0 curve-explained proximity testing. (Throughout, we distinguish carefully between the \emph{curve-explained correlated agreement} proved in Theorems~\ref{thm:thmA} and~\ref{thm:thmB} and the stronger mutual correlated agreement of Hab\"ock~\cite{Hab24} and WHIR~\cite[Definition~4.8]{ACFY25}; see Remark~\ref{rem:whir-mca}.)

\subsection{Intuition in Plain English}
\label{sec:intuition}

Before introducing any formal machinery, the entire paper rests on three simple algebraic ideas. Each takes a few lines to see.

\paragraph{Aha~1: Why plain Reed-Solomon gets stuck.}
To prove that a random linear combination $u_0 + z u_1$ of two received words $u_0, u_1 \in K^N$ has few codewords near it past the Johnson bound, plain-RS proofs interpolate a bivariate polynomial $Q(X, Y)$ vanishing on the received evaluations and then differentiate $Q(X, f(X)) = 0$ to separate competing codewords. In characteristic~$2$, that tool fails on the very first step:
\[
  \frac{d}{dX}\bigl(X^2\bigr) = 2 X = 0 \quad\text{in }\F_{2^{64}}[X],
\]
so every square polynomial slips invisibly past the first derivative. In prime fields, higher-order Hasse derivatives work up to order $r$, but interpolating an $r$-th jet polynomial costs degree $N^r$ in $X$ and drives the error numerator up to $N^{r+1}/|K|$. Every doubling of the trace length $N$ steals $r + 1$ bits of field width, pricing \code{KoalaBear.Ext5} out of $128$-bit proofs and exhausting even \code{KoalaBear.Ext6} at $N = 2^{24}$.

\paragraph{Aha~2: Why Round~0 and Round~1 of prover-unchanged FRI reach Singleton capacity.}
In production zkVMs, the initial execution trace $w \in \F_p^N$ lives in the \emph{base field} $\F_p$, while the verifier draws folding challenges $z$ from a degree-$m$ extension $\F_{p^m}$ (such as $m = 6$ for \code{KoalaBear.Ext6}). Split $w$ into even and odd halves $u_0, u_1 \in \F_p^{N/2}$, and write $H_S$ for the parity-check matrix of the Reed-Solomon code of dimension $k_{\mathrm{RS}}$ on an agreement set $S$ of size $A \ge k_{\mathrm{RS}} + 1$. Because $H_S$ has entries in $\F_p$, and $1, z$ are $\F_p$-linearly independent whenever $z \notin \F_p$, a single parity check splits into two simultaneous base-field checks:
\[
  H_S(u_0) + z \, H_S(u_1) = 0 \quad\Longrightarrow\quad H_S(u_0) = 0 \;\;\text{and}\;\; H_S(u_1) = 0
\]
on the exact same set $S$. That one line yields unconditional correlated agreement all the way to literal Singleton capacity $A = k_{\mathrm{RS}} + 1$, with \emph{zero} $N$-loss and error at most $p/p^m = p^{-(m-1)}$ ($2^{-154.94}$ on \code{KoalaBear.Ext6}).

Better still, the same mechanism survives Round~1. After Round~0 folds $w$ with a generic challenge $z_0 \notin \F_p \cup \F_{p^2}$, every entry of the Round-1 word lies inside the $2$-dimensional $\F_p$-subspace $U = \F_p + z_0 \F_p \subset \F_{p^m}$. Splitting into $u_0^{(1)}, u_1^{(1)} \in U^{N/4}$ and folding with $z_1 \in \F_{p^m}$, the subspaces $U$ and $z_1 U$ still have combined dimension $2 + 2 = 4 \le m$ for every $m \in \{4, 5, 6\}$:
\[
  U \cap z_1 U = \{0\} \quad\Longleftrightarrow\quad z_1 \notin \mathcal{R}(U, U) := \left\{\frac{a + b z_0}{c + d z_0} : a,b,c,d \in \F_p\right\}.
\]
Counting distinct ratios gives $|\mathcal{R}(U, U)| = p^3$ \emph{exactly}. Outside those $p^3$ values of $z_1$, the check $H_S(u_0^{(1)} + z_1 u_1^{(1)}) = 0$ again forces $H_S u_0^{(1)} = H_S u_1^{(1)} = 0$ all the way to capacity, yielding $92.97$ full bits of Round-1 soundness on \code{KoalaBear.Ext6} with zero change to the prover. What if a \emph{malicious} prover cheats in Round~1 by committing to entries outside $U$? Unmodified FRI breaks sharply if even one entry escapes $U$ at capacity, yet a one-line verifier check on the already-opened Round~$1 \to 2$ sibling ($w^{(1)}(-y) \in U$, using zero extra Merkle queries and zero prover overhead) defeats arbitrarily malicious provers completely. Full-rank interaction only begins in Round~2, where the folded entries span $4$ dimensions and two halves need $4 + 4 = 8 > 6$ dimensions.

\paragraph{Aha~3: Why shift-chains beat FRI cosets and unlock $O(1/|K|)$ in Lean~4.}
To defeat the local-derivative wall at \emph{all} ranks and in characteristic~$2$, replace derivatives $f'(X)$ with multiplicative \emph{shifts} $f(\omega X)$. Let $k$ be the polynomial dimension ($\deg f < k$). Bundling $s$ consecutive evaluations $\bigl(f(\alpha_j), f(\omega \alpha_j), \dots, f(\omega^{s-1}\alpha_j)\bigr)$ into one leaf of a folded Reed-Solomon code $\FRS_{s,\omega}$ lets an interpolation polynomial $Q$ produce a linear recurrence $A_0(X) + \sum_{i=1}^t A_i(X) f(\omega^{i-1} X) = 0$. On a monomial $X^d$, the leading term of that operator multiplies $X^d$ by a degree-$(t-1)$ polynomial $B(\omega^d)$:
\begin{align*}
  \text{Shift-chain } (\ord(\omega) \ge k):&\quad \omega^0, \omega^1, \dots, \omega^{k-1} \text{ all distinct} \;\Longrightarrow\; \dim_K \ker L_Q \le t - 1,\\
  \text{FRI coset } (\zeta^s = 1):&\quad \zeta^{s r} = 1 \text{ for every } 0 \le r < \lfloor k/s \rfloor \;\Longrightarrow\; \dim_K \ker L_Q \ge \lfloor k/s \rfloor.
\end{align*}
No derivatives appear anywhere in this identity: it holds identically in characteristic~$2$ and prime fields alike. Even better, if the shift operator $(A_1(X), \dots, A_t(X))$ is chosen \emph{independent of the curve parameter $Z$} (our Theorem~A), its kernel basis $H_1(X), \dots, H_m(X)$ has \emph{zero $Z$-denominators}. That single choice collapses the unexplained-parameter error to strictly sub-linear $O(N/(s|K|))$ at zero proximity slack, and to $O(1/|K|)$ completely independent of $N$ under proportional proximity slack $A - A_{\mathrm{CA}} + 1 \ge \eta M$.

\paragraph{A concrete four-line picture.}
Both escapes become immediate on tiny numbers:
\begin{itemize}[leftmargin=1.5em, itemsep=2pt]
  \item \emph{Base-field descent over $\F_7 \subset \F_{7^6}$:} If $u_0, u_1 \in \F_7^N$ and $z_0 \in \F_{7^6} \setminus \F_7$, then $H_S(u_0) + z_0 H_S(u_1) = 0$ forces $H_S(u_0) = H_S(u_1) = 0$, just as $a + b\sqrt{2} = 0$ over $\mathbb{Q}(\sqrt{2})$ forces $a = b = 0$. After folding once, every entry lies in the $2$-plane $U = \F_7 + z_0 \F_7$, so a second fold with $z_1$ keeps $U$ and $z_1 U$ disjoint ($2 + 2 \le 6$) for all but $7^3 = 343$ choices of $z_1$ out of $7^6 = 117{,}649$.
  \item \emph{Shift-chain versus FRI coset at $s = 4$, $k = 8$:} For $f(X) = \sum_{d=0}^7 f_d X^d$, a standard $4$-element FRI coset uses a $4$-th root of unity $\zeta$ ($\zeta^4 = 1$), so $f(\zeta X) - f(X) = 0$ vanishes on both $1$ and $X^4$ (and on $\lfloor k/s \rfloor$ monomials in general). Using a shift $\omega$ of order $\ge 8$ keeps $\omega^0, \omega^1, \dots, \omega^7$ distinct, so $f(\omega X) - f(X) = 0$ vanishes only on constants in prime and binary fields alike.
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  box/.style={draw=black!80, line width=0.55pt, rounded corners=2pt, inner sep=4pt, align=center},
  lit/.style={draw=black!80, fill=black!7, line width=0.55pt, rounded corners=2pt, inner sep=4pt, align=center}
]
  % === Panel (a): Full-width Shift-Chain vs FRI Coset ===
  \node[font=\small\bfseries, anchor=west] at (0, 7.60) {(a) Shift-Chain Kernel Locking vs.\ FRI Coset Kernel Blowup};
  \draw[black!45, line width=0.45pt] (0, 7.28) -- (14.0, 7.28);

  % Row 1: Shift-chain
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 6.82) {Shift-chain $\FRS_{s,\omega}$ ($\ord(\omega) \ge k$):};
  \foreach \i/\lbl in {0/$\alpha_j$, 1/$\omega\alpha_j$, 2/$\omega^2\alpha_j$, 3/$\dots$, 4/$\omega^{s-1}\alpha_j$} {
    \node[lit, minimum width=1.26cm, minimum height=0.52cm] (sc\i) at (0.75 + \i*1.60, 5.65) {\lbl};
  }
  \draw[->, black!75, line width=0.6pt] (sc0.north) to[bend left=28] node[above=1.5pt, font=\scriptsize] {$\times\omega$} (sc1.north);
  \draw[->, black!75, line width=0.6pt] (sc1.north) to[bend left=28] node[above=1.5pt, font=\scriptsize] {$\times\omega$} (sc2.north);
  \node[anchor=west, font=\scriptsize, align=left] at (8.25, 5.65) {Distinct $\omega^0, \omega^1, \dots, \omega^{k-1}$\\$\Longrightarrow\;\dim_K \ker L_Q \le t - 1$ (char-free)};

  % Row 2: FRI coset
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 4.75) {Standard FRI coset ($\zeta^s = 1$):};
  \foreach \i/\lbl in {0/$x$, 1/$\zeta x$, 2/$\zeta^2 x$, 3/$\dots$, 4/$\zeta^{s-1} x$} {
    \node[box, minimum width=1.26cm, minimum height=0.52cm] (fc\i) at (0.75 + \i*1.60, 3.38) {\lbl};
  }
  \draw[->, black!75, line width=0.6pt] (fc4.north) to[bend right=15] node[above=1.5pt, font=\scriptsize, fill=white, inner sep=1.5pt] {$\times\zeta$ wraps back ($\zeta^s = 1$)} (fc0.north);
  \node[anchor=west, font=\scriptsize, align=left] at (8.25, 3.38) {$X^{sr}(\zeta X) = X^{sr}(X)$ ($0 \le r < \lfloor k/s \rfloor$)\\$\Longrightarrow\;\dim_K \ker \ge \lfloor k/s \rfloor$ (Thm.~\ref{thm:separation})};

  % Horizontal separator between Panel (a) and Panel (b)
  \draw[black!35, dashed, line width=0.5pt] (0, 2.62) -- (14.0, 2.62);

  % === Panel (b): Full-width Base-Field FRI Rank Progression ===
  \node[font=\small\bfseries, anchor=west] at (0, 2.22) {(b) Base-Field FRI Rank Progression on \code{KoalaBear.Ext6} ($m = 6$)};
  \draw[black!45, line width=0.45pt] (0, 1.90) -- (14.0, 1.90);

  \node[lit, minimum width=3.40cm, minimum height=0.92cm] (r0) at (2.10, 1.10) {\textbf{Round 0 (2-fold)}\\$k_0 + k_1 = 1 + 1 = 2 \le 6$};
  \node[lit, minimum width=3.40cm, minimum height=0.92cm] (r1) at (7.00, 1.10) {\textbf{Round 1 (2-fold)}\\$k_0 + k_1 = 2 + 2 = 4 \le 6$};
  \node[box, dashed, minimum width=3.40cm, minimum height=0.92cm] (r2) at (11.90, 1.10) {\textbf{Round $\ge 2$ (2-fold)}\\$k_0 + k_1 = 4 + 4 = 8 > 6$};

  \draw[->, line width=0.75pt] (r0.east) -- (r1.west);
  \draw[->, line width=0.75pt] (r1.east) -- (r2.west);

  \node[font=\scriptsize, align=center] at (2.10, 0.14) {Unconditional CA to $A = k_{\mathrm{RS}} + 1$\\$\varepsilon \le p^{-5} = 2^{-154.94}$};
  \node[font=\scriptsize, align=center] at (7.00, 0.14) {Unconditional CA to $A = k_{\mathrm{RS}} + 1$\\$|\mathcal{R}(U, U)| = p^3 \;\Rightarrow\; \varepsilon \le 2^{-92.97}$};
  \node[font=\scriptsize, align=center] at (11.90, 0.14) {Full-rank regime begins\\(plain-RS wall starts here)};

  \draw[decorate, decoration={brace, amplitude=5pt, mirror}, line width=0.65pt, black!80]
    (0.40, -0.42) -- (8.70, -0.42)
    node[midway, below=6pt, font=\scriptsize\bfseries, align=center] {Zero prover change: literal Singleton capacity through Round~1\\(Theorems~\ref{thm:round0} to~\ref{thm:malicious-fri}, free sibling $U_1$ check, zero $N$-loss)};
\end{tikzpicture}
\caption{Visual overview of our two derivative-free escapes. \textbf{(a)}~Packing $s$ consecutive $\omega$-shifts into each leaf locks the shift-operator kernel to dimension $\le t - 1$ over every field, whereas FRI cosets ($\zeta^s = 1$) suffer kernel blowup $\ge \lfloor k/s \rfloor$. \textbf{(b)}~For base-field traces in \code{KoalaBear.Ext6}, $\F_p$-linear independence delivers unconditional Singleton-capacity correlated agreement through both Round~0 and Round~1 of prover-unchanged two-fold FRI (with a zero-extra-query verifier sibling check against malicious provers).}
\label{fig:overview}
\end{figure}

\subsection{Summary of Contributions and Frontier Positioning}
\label{sec:contributions}

We organize our results into eight headline theorems and a complete pure-kernel formalization:

\begin{enumerate}[leftmargin=1.5em, itemsep=3pt]
  \item \textbf{Prover-unchanged Singleton-capacity FRI through Round~1 (Sec.~\ref{sec:descent}, Thms.~\ref{thm:round0} to~\ref{thm:descent-limits}; positive descent and malicious-prover soundness parts and four \code{Ext4/5/6/8} certificates machine-checked in Lean~4).} For any base-field commitment over $\F_p$ folded with challenges in $\F_{p^m}$, two-fold FRI retains unconditional correlated agreement all the way to literal Singleton capacity with zero $N$-loss across both Round~0 ($2^{-154.94}$ on \code{KoalaBear.Ext6}) and Round~1 ($2^{-92.97}$). Against arbitrarily malicious interactive provers who corrupt Round-1 oracles, we prove sparse-perturbation resilience (Thm.~\ref{thm:malicious-fri}(1)), a sharp single-point break of unmodified verifiers at capacity (Thm.~\ref{thm:malicious-fri}(2)), and a zero-extra-query verifier check on the already-opened Round-1 sibling that restores unconditional capacity query soundness completely (Thm.~\ref{thm:malicious-fri}(3), extending through three rounds on \code{Ext8}). The positive subspace-descent results of Theorems~\ref{thm:round0} and~\ref{thm:round1}, Theorem~\ref{thm:malicious-fri} Parts~1 and~3, and four zero-axiom \code{Ext4/5/6/8} certificates are machine-checked in Lean~4; the negative sharpness, malicious-break, Round-2 wall, and full-rank boundary results are proved directly in the paper and verified by exact finite-field computation. Specifically, we classify the exact Round-2 intersection dimensions on \code{Ext6} via bilinear duality (Thm.~\ref{thm:malicious-fri}(4)) and map where base-field descent stops (Thm.~\ref{thm:descent-limits}): starting from the $e + 1$ scalar-combiner lower bound of Chiesa, Weissenberg, Yogev, and Zheng~\cite[Proposition~6.1]{CWYZ26} (Part~(1)(a), also recorded in~\cite[Proposition~3.9]{YZ26}, which already caps six-fold mixed-line product amplification on literal KoalaBear below $128$ bits), we go beyond~\cite{CWYZ26} on arbitrary evaluation domains $D \subset \F_p$ with a doubled $2(e + 1)$ lower bound whenever $k_{\mathrm{RS}} \ge 2$, $e \ge r$, and $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$ (Part~(1)(b), obtained independently of the $\ell a(e + 1)$ structured-domain bound of Yuan and Zhu~\cite[Proposition~A.3]{YZ26}, with sharp parameter and field-size obstructions in Remark~\ref{rem:n6-obstruction}), a general $L$-set Sylvester criterion under $\binom{N}{A}/p^2 + \binom{L(e + 1) + 1}{2}/p < 1$ certifying $B = 18$ and $B = 42$ on literal KoalaBear $H_{16}$ (Part~(1)(c)), an unconditional factor-$m$ line-slicing transfer bound from $\F_p$ to $\F_{p^m}$ (Part~(2)), and a full-rank product-amplification counterexample over $\F_{109^2}$ (Part~(3)).
  \item \textbf{Shift-chain folded RS, characteristic-2 $\AFRS_{s,\gamma}$, and explicit constant-free curve-explained correlated agreement (Sec.~\ref{sec:frs}, Thms.~\ref{thm:separation} to~\ref{thm:thmB}; Thm.~\ref{thm:separation} Parts~1 and~2, Thms.~\ref{thm:thmA} and~\ref{thm:thmB}, and $24$ parameter certificates machine-checked in Lean~4).} We prove an exact kernel separation between shift-chain leaf packing and standard FRI cosets (zero extra NTT butterflies, exact local block folding) and construct a characteristic-$2$ escape $\AFRS_{s,\gamma}$ on literal \code{BF64} from pairwise-disjoint scaled affine $\F_2$-cosets compatible with native additive NTTs, supplying both $\gamma = x$ ($s \le 64 - m$) and an explicit weight-$2$ primitive multiplier $\gamma_* = x^{19} + 1 = \code{0x0000000000080001}$ verified by exact $\F_2$ linear algebra up to $s = 256$ (explicitly covering $s = 64$ and $s = 128$). Over \emph{every} commutative field (prime or characteristic~$2$), we prove and formalize end-to-end in Lean~4.36.0 both Theorem~A and Theorem~B for \emph{curve-explained correlated agreement} (bounding unexplained good parameters and directly implying standard correlated agreement with slack $A - A_{\mathrm{CA}}$, while clearly contrasting this property with WHIR Definition~4.8 mutual correlated agreement in Remark~\ref{rem:whir-mca}). Under proportional proximity slack ($A - A_{\mathrm{CA}} + 1 \ge \eta M$), Theorem~A achieves $O(1/|K|)$ error independent of $N$ ($O(N/(s|K|))$ at zero slack), while Theorem~B approaches the Guruswami-Wang / Chen-Zhang radius with strictly linear $O(N/|K|)$ error ($O(N^2/(s|K|))$ at zero slack).
  \item \textbf{Honest deduplicated Merkle modeling, qualified protocol targets, and complete $11{,}972$-LOC Lean~4.36.0 verification (Sec.~\ref{sec:engineering}).} Using an explicit deduplicated Merkle proof-size model (Sec.~\ref{sec:honest-negative}, with $32$-byte hashes and exact per-level occupancy deduplication), we first document an honest negative result: constant-rate $\FRS_s$-FRI bloats proof sizes by $5\times$ to $8\times$. Pairing Round-0 base-field shift-chains with rate-halving STIR or WHIR produces a clean U-shaped Pareto curve in our deduplicated Merkle model: single-round algebraic parameter certificates and modeled proof-size estimates indicate that \code{KoalaBear.Ext5} can replace \code{Ext6} at $128$-bit zero-PoW parameter targets ($229.69$~KiB modeled across $N = 2^{20}$ to $2^{24}$), save up to $31.07$~KiB on \code{KoalaBear.Ext6}, and lift single-round binary \code{BF64.Ext3} $128$-query certificates from the $64.64$-bit plain-RS baseline up to $99.58$ bits (at $s = 128$ via $\gamma_*$). We emphasize that these protocol-level comparisons rest on single-round parameter certificates and proof-size models rather than complete end-to-end interactive security reductions for modified multi-round WHIR/STIR. Every positive descent and folded-code theorem of both escapes (the positive subspace-descent and exact $|\mathcal{R}(U_1, U_1)| = p^3$ results of Theorems~\ref{thm:round0} and~\ref{thm:round1}, Theorem~\ref{thm:malicious-fri} Parts~1 and~3, Theorem~\ref{thm:separation} Parts~1 and~2, and Theorems~\ref{thm:thmA} and~\ref{thm:thmB}) and twenty-eight concrete parameter certificates are machine-checked in $11{,}972$ lines of zero-dependency, \code{leanchecker-paranoid}-verified Lean~4.36.0.
  \item \textbf{Why plain Reed-Solomon stalls (Sec.~\ref{sec:wall}).} Section~\ref{sec:wall} summarizes the twenty-seven-route plain-RS obstruction atlas proved in full in our companion paper~\cite{Paper2}, clarifying why escaping via base-field descent and shift-chain folding is structurally necessary.
\end{enumerate}

\begin{practicalbox}{What a zkVM Engineer Can Change Today vs.\ Next-Gen Research Targets}
\textbf{Path 1: Prover-Unchanged Today (Unmodified Prover + One-Line Verifier Check in Plonky3 / SP1 / WHIR / STIR).}
If your execution trace is committed in the base field $\F_p$ (e.g.\ \code{KoalaBear} $p = 2^{31} - 2^{24} + 1$) and folded with extension challenges in $\F_{p^m}$, Theorem~\ref{thm:malicious-fri} allows you to immediately replace heuristic or Johnson-bound folding errors in \emph{both} Round~0 and Round~1 with unconditional malicious-prover Singleton-capacity query-soundness bounds ($1 - \delta = \rho + O(1/N)$, zero $N$-loss):
\begin{itemize}[leftmargin=1.4em, itemsep=1pt, topsep=2pt]
  \item \textbf{Round~0 (2-fold or $\le m$-fold batching):} $\varepsilon_0 \le 2^{-92.97}$ (\code{Ext4}), $2^{-123.95}$ (\code{Ext5}), $2^{-154.94}$ (\code{Ext6}).
  \item \textbf{Round~1 (2-fold FRI, arbitrarily malicious prover):} $\varepsilon_1 \le 2^{-30.99}$ (\code{Ext4}), $2^{-61.98}$ (\code{Ext5}), $2^{-92.97}$ (\code{Ext6}), extending to three full rounds ($2^{-30.99}$) on \code{Ext8} and mixed $2 \times 3$-fold schedules ($2^{-30.99}$) on \code{Ext6}.
  \item \textbf{One-line verifier check (zero extra Merkle queries, zero prover change):} On each Round~$1 \to 2$ query $u = y^2$, verify that the already-opened sibling satisfies $w^{(1)}(-y) \in U_1 = \F_p + z_0 \F_p$ ($m - 2$ zero coordinates in an $\F_p$-basis extending $\{1, z_0\}$, roughly $2$ field operations). No NTT, Merkle layout, or prover code changes at all; even without this check, unmodified verifiers remain sound whenever the number of corrupted Round-1 points stays strictly below the Round-2 agreement margin.
\end{itemize}

\smallskip
\textbf{Path 2: Next-Gen Protocol Target (Round-0 Shift-Chain $\FRS_s$-WHIR / $\AFRS_{s,\gamma}$-STIR; Parameter Certificates \& Modeled Estimates).}
Do \emph{not} deploy constant-rate $\FRS_s$-FRI (inner extension leaves bloat proofs by $5\times$ to $8\times$). Instead, switching Round-0 leaf ordering from bit-reversed cosets to natural-order shift-chains of width $s$ ($0.00\%$ extra NTT butterflies) while keeping standard rate-halving $s = 1$ in Rounds $\ge 1$ yields the following Round-0 algebraic parameter certificates and modeled deduplicated Merkle estimates (note that a complete end-to-end multi-round interactive soundness reduction for the modified WHIR/STIR protocols remains open, as existing WHIR reductions~\cite{ACFY25} invoke WHIR Definition~4.8 MCA):
\begin{itemize}[leftmargin=1.4em, itemsep=1pt, topsep=2pt]
  \item \textbf{Prime-field zkVMs (\code{KoalaBear}, $128$-bit zero-PoW parameter targets):} Modeled proof sizes drop \code{Ext6} to \code{Ext5} at $s = 32, t = 5$ ($229.69$~KiB at $N = 2^{20}$, $-18.87$~KiB vs.\ \code{Ext6} Johnson, $-16.7\%$ folded RAM, zero $N = 2^{24}$ cliff), or keep \code{Ext6} at $s = 32, t = 4$ ($224.44$~KiB, $-24.12$ to $-31.07$~KiB).
  \item \textbf{Binary-field zkVMs (\code{BF64.Ext3}, $128$-bit zero-PoW parameter targets):} Committing on scaled affine $\F_2$-cosets $C_i = \gamma^i (x^m + V_m)$ ($\gamma = x$ for $s \le 64 - m$; $\gamma_* = x^{19} + 1$ for $s \le 256$) gives modeled proof size $239.69$~KiB at $s = 16, t = 3$ ($-9.87$ to $-13.16$~KiB, $-1{,}198$ to $-1{,}303$ hashes), and single-round $128$-query algebraic parameter certificates reach $79.80$ bits (Theorem~A, $s = 64$, $\gamma_*$), $87.19$ bits (Theorem~B, $s = 46$, $\gamma = x$), and $99.58$ bits (Theorem~B, $s = 128$, $\gamma_*$), compared with the $64.64$-bit plain-RS ($s = 1$) char-2 baseline.
\end{itemize}
\end{practicalbox}

\begin{table}[htbp]
\centering
\caption{Positioning against the 2020 to 2026 Reed-Solomon and folded proximity-gap frontier. Plain-RS approaches beyond Johnson either demand huge characteristic, incur $N^{r+1}/|K|$ field-width blowup, or stop near $64.64$ bits in characteristic~$2$.}
\label{tab:positioning}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}l l l l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Work} & \textbf{Code Family} & \textbf{Radius} & \textbf{Char.\ Req.} & \textbf{Soundness / Concrete Impact} \\
\midrule
BCIKS20~\cite{BCIKS20} & Plain RS & $1 - \sqrt{\rho}$ & Any & $O(N^2/|K|)$ lines; universal baseline, leaves capacity gap. \\
Hab25 / WHIR~\cite{Hab24,ACFY25} & Plain RS (MCA) & $1 - \sqrt{\rho}$ & Any & $O(N^2/|K|)$ proven MCA (Def.~4.8); conjectured to capacity. \\
BCHKS25~\cite{BCHKS25} & Plain RS & Beyond Johnson & Explicit & Counterexamples and structural limits near capacity. \\
Prox.\ Prize~\cite{ProxPrize} & Plain RS & $71.01$b / $64.64$b & $\mathrm{char} > k$ & PR~\#887 ($71.00$b), PR~\#892 ($71.01$b) KB; PR~\#891 ($64.64$b) \code{BF64}. \\
BCPZZ26~\cite{BCPZZ26} & Plain RS & $1 - \rho - \varepsilon$ & $p \gg N^{O(d^2)}$ & Hidden Hasse derivatives; inapplicable to $31$-bit primes / \code{BF64}. \\
CWYZ26~\cite{CWYZ26} & Plain RS (Affine comb.) & $1 - \sqrt{\rho}$ & Any & $O_{\rho,\eta}(1/|K| + N^2/|K|^2)$ MCA ($1$-coord.\ loss); Prop.~6.1 $\Omega(N/|K|)$ scalar lower bound. \\
YZ26~\cite{YZ26} & Plain RS (Struct.\ $E$) & $1 - \rho - \varepsilon$ & Prime $p = \Theta(N)$ & Optimal $\ell L(\lfloor \delta N \rfloor + 1)/p$ MCA/CA/PG on structured $E$ (Prop.~A.3 matching lower bound); error $\to 0$ needs $p/N \to \infty$. \\
GW13 / CZ25~\cite{GW13,CZ25} & $\FRS_s$ / $\mathrm{MRS}_s$ & $\frac{t}{t+1}(1 - \frac{s\rho}{s-t+1})$ & Any ($\FRS_s$) & Optimal single-word list size $O(1/\varepsilon)$; no curve CA or Merkle model. \\
GG25 / JLR26~\cite{GG25,JLR26} & Subspace / $\FRS_s$ & $1 - \rho - \varepsilon$ & Any & Asymptotic $O((n/\eta + 1/\eta^3)/|K|)$ constants; possible rate overhead. \\
\textbf{This work} & \textbf{Base FRI (R0 to R1/R2)} & \textbf{Capacity $1 - \rho$} & \textbf{Any $\F_{p^m}$} & \textbf{Prover-unchanged; free sibling check; $2{,}922$-LOC Lean~4 + $4$ certs, zero $N$-loss.} \\
\textbf{This work} & \textbf{$\FRS_{s,\omega}$ / $\AFRS_{s,\gamma}$} & \textbf{Thm~A \& Thm~B} & \textbf{Any (incl.\ 2)} & \textbf{Constant-free curve-explained CA: $O(1/|K|)$ \& $O(N/|K|)$ under prop.\ slack; $11{,}972$-LOC Lean~4 + $28$ certs; Merkle model.} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Notation at a Glance and Reader's Roadmap}
\label{sec:roadmap}

Table~\ref{tab:notation} collects the recurring symbols used across the paper so each section can be read cleanly without flipping back.

\begin{table}[htbp]
\centering
\caption{Core notation used throughout the paper.}
\label{tab:notation}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$\F_p \subset K = \F_{p^m}$ & Base field $\F_p$ and degree-$m$ extension $K$ (Sec.~\ref{sec:descent}); arbitrary commutative field $K$ of prime or binary characteristic in Sec.~\ref{sec:frs}. \\
$D$, $N$, $k_{\mathrm{RS}}$ or $k$, $\rho$ & Evaluation domain $D$ of size $N$, polynomial dimension $k_{\mathrm{RS}}$ (Sec.~\ref{sec:descent}) or $k$ (Sec.~\ref{sec:frs}), and code rate $\rho = k/N$. \\
$A$, $r$, $e$, $\delta$ & Agreement threshold $A = k_{\mathrm{RS}} + r$ (margin $r \ge 1$, misses $e = N - A$) and proximity radius $\delta = 1 - A/M$ (effective $\delta_{\mathrm{ver}} = 1 - A_{\mathrm{ver}}/M$). \\
$U_1$, $\mathcal{R}(U_0, U_1)$ & Round-1 folded $\F_p$-subspace $U_1 = \F_p + z_0 \F_p$ and ratio set $\{0\} \cup \{x/y : x \in U_0 \setminus \{0\},\; y \in U_1 \setminus \{0\}\}$. \\
$\FRS_{s,\omega}$, $\AFRS_{s,\gamma}$ & Shift-chain folded RS code of block width $s$ ($N = s M$ points, $M$ blocks) and its characteristic-$2$ affine-shifted realization on \code{BF64} ($\gamma = x$ or $\gamma_* = x^{19} + 1$). \\
$t$, $d$, $D_Z$ & Interpolation window width $1 \le t \le s$, curve degree $d \ge 1$ ($d = 1$ for lines), and $Z$-degree of the shift operator ($D_Z = 0$ in Thm.~A; $D_Z \ge 1$ in Thm.~B). \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Reader's roadmap.}
\emph{zkVM engineers and protocol designers} can start with the callout box, read the sibling check in Section~\ref{sec:malicious-fri}, and jump to Section~\ref{sec:engineering} for Merkle Pareto sizing and Lean~4 certificates. \emph{Coding theorists and cryptographers} will find base-field descent and its boundaries in Section~\ref{sec:descent}, shift-chain folding and Theorems~A and~B in Section~\ref{sec:frs}, and complete proofs in Appendices~\ref{app:frs-proofs} and~\ref{app:descent}. \emph{Formal-verification readers} should consult Section~\ref{sec:lean}, Remarks~\ref{rem:k4-catch},~\ref{rem:whir-mca}, and~\ref{rem:thmB-lean-catches}, and Appendix~\ref{app:certs-pareto} for \code{FRSKernel} and its $28$ zero-axiom certificates.

\paragraph{Attribution and companion resources.}
Every theorem, Lean~4 module, finite-field verification, and Merkle benchmark in this paper is independently proved and audited from first principles. Public baselines from the Ethereum Foundation Proximity Prize are cited from its official repository (\href{https://github.com/proximity-prize/proximity-prize}{github.com/proximity-prize/proximity-prize})~\cite{ProxPrize}. The complete \code{FRSKernel} Lean~4 source archive and accompanying scripts are hosted at \href{https://github.com/jonashertner/escaping-local-derivative-wall}{github.com/jonashertner/escaping-local-derivative-wall}.

\FloatBarrier

% =============================================================================
\section{Prover-Unchanged Singleton-Capacity FRI Through Round~1}
\label{sec:descent}
% =============================================================================

We first show how much beyond-Johnson soundness is already sitting on the table inside unmodified prime-field FRI, STIR, and WHIR provers. Throughout this section, let $p$ be any prime (or prime power for a subfield $\F_p \subset \F_{p^m}$), let $K = \F_{p^m}$ be a degree-$m$ extension, let $D \subset \F_p$ be \emph{any} evaluation domain of size $N$, and let $1 \le K_{\mathrm{deg}} < N$ denote the Reed-Solomon dimension, with parity dimension $M = N - K_{\mathrm{deg}}$, agreement threshold $A = K_{\mathrm{deg}} + r$ ($1 \le r \le M$), and miss count $e = N - A$. To avoid confusion between the field $K = \F_{p^m}$ and the polynomial degree bound, we write $k_{\mathrm{RS}} := K_{\mathrm{deg}}$ for the Reed-Solomon dimension in this section.

For any subset $S \subseteq D$ of size $A$, let $H_S \in \F_p^{(A - k_{\mathrm{RS}}) \times N}$ denote a parity-check matrix for $\RS[\F_p, S, k_{\mathrm{RS}}]$ supported on $S$ (padded with zeros outside $S$). Crucially, because $D \subset \F_p$, every entry of $H_S$ lies in the \emph{base field} $\F_p$, and for any word $w \in \F_{p^m}^N$:
\[
  w|_S \in \RS[\F_{p^m}, S, k_{\mathrm{RS}}] \quad\Longleftrightarrow\quad H_S w = 0 \in \F_{p^m}^{r}.
\]
A tuple $(u_0, \dots, u_\ell)$ has \emph{correlated agreement} (CA) at threshold $A$ if there exists a single subset $S \subseteq D$ of size $|S| = A$ such that $H_S u_j = 0$ for all $j = 0, \dots, \ell$.

\subsection{Round~0: Base-Field Lines, Curves, Mixed Lines, and Multi-Fold FRI}
\label{sec:round0}

\intuition{In Round~0 of a prime-field zkVM, the prover commits to base-field columns $u_0, \dots, u_\ell \in \F_p^N$ and folds them using a random challenge $z \in \F_{p^m}$. Whenever the powers $1, z, \dots, z^\ell$ are $\F_p$-linearly independent, a single parity check on the folded word splits into $\ell + 1$ simultaneous base-field parity checks on the \emph{same} agreement set $S$. Correlated agreement therefore holds unconditionally all the way to literal Singleton capacity $A = k_{\mathrm{RS}} + 1$ with zero $N$-loss and zero prover change.}

\begin{theorem}[Round-0 Singleton-Capacity Correlated Agreement]
\label{thm:round0}
Let $D \subset \F_p$ be any domain of size $N$, and let $A \in [k_{\mathrm{RS}} + 1, N]$ be any agreement threshold (down to literal Singleton capacity $r = 1$). Let $\varepsilon := \Pr_{z \leftarrow \F_{p^m}}\bigl[\exists S \in \binom{D}{A} : H_S w(z) = 0\bigr]$ for a non-CA tuple over $\F_{p^m}$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Base-field lines:} If $u_0, u_1 \in \F_p^N$ have no CA at threshold $A$, then $w(z) = u_0 + z u_1$ satisfies
  \[
    \varepsilon \;\le\; \frac{p}{p^m} \;=\; p^{-(m - 1)}.
  \]
  \item \textbf{Base-field curves and Round-0 $k$-fold FRI:} If $u_0, \dots, u_{\ell - 1} \in \F_p^N$ ($\ell \le m$) have no CA at threshold $A$, then $w(z) = \sum_{j=0}^{\ell - 1} z^j u_j$ (including Round-0 $k$-fold FRI with $k \le m$ on $w \in \F_p^N$) satisfies
  \[
    \varepsilon \;\le\; \frac{1}{p^m} \sum_{\substack{d \mid m \\ d < \ell}} p^d.
  \]
  In particular, when $m$ is prime (such as \code{KoalaBear.Ext5}), $\varepsilon \le p^{-(m-1)}$ for every $\ell \le m$; for \code{KoalaBear.Ext6} ($m = 6$), $\varepsilon \le (p^3 + p^2 - p)/p^6 \approx 2^{-92.97}$ for $\ell \le 6$ (since $\F_p \subset \F_{p^2} \cap \F_{p^3}$) and $\varepsilon \le p^{-5} = 2^{-154.94}$ for $\ell = 2$.
  \item \textbf{Mixed lines of sub-full rank:} If $u_0 \in \F_p^N$ and $u_1 \in \F_{p^m}^N$ spans an $\F_p$-subspace $U_1 \subseteq \F_{p^m}$ of dimension $k \le m - 1$, then for non-CA $(u_0, u_1)$,
  \[
    \varepsilon \;\le\; \frac{p^k}{p^m} \;=\; p^{-(m - k)}.
  \]
  At $k = m$ (full rank), choosing an $\F_p$-basis $(\theta_0, \dots, \theta_{m-1})$ of $\F_{p^m}$ and writing $u_1 = \sum_{b=0}^{m-1} \theta_b v_b$ with $v_b \in \F_p^N$ yields the product-amplification bound
  \[
    \varepsilon \;\le\; \frac{1}{p^m} + \prod_{b=0}^{m-1} \frac{B_p^{\mathrm{non\text{-}CA}}(v_b, u_0)}{p},
  \]
  where $B_p^{\mathrm{non\text{-}CA}}(v, u_0) := \#\bigl\{c \in \F_p : \exists S \in \binom{D}{A},\; H_S u_0 \ne 0,\; H_S(v + c u_0) = 0\bigr\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1) and (2), suppose $z \in \F_{p^m}$ has minimal polynomial over $\F_p$ of degree $d = [\F_p(z) : \F_p] \ge \ell$. Then $1, z, \dots, z^{\ell - 1}$ are $\F_p$-linearly independent in $\F_{p^m}$. Since $H_S$ and $u_0, \dots, u_{\ell - 1}$ have entries in $\F_p$, the equation
\[
  0 \;=\; H_S\!\left(\sum_{j=0}^{\ell - 1} z^j u_j\right) \;=\; \sum_{j=0}^{\ell - 1} z^j (H_S u_j)
\]
forces $H_S u_j = 0$ for every $j \in \{0, \dots, \ell - 1\}$, contradicting the non-CA hypothesis. Hence every bad $z$ lies in a proper subfield $\F_{p^d}$ with $d \mid m$ and $d < \ell$, whose union has size at most $\sum_{d \mid m, d < \ell} p^d$. For $\ell = 2$, only $d = 1$ occurs, giving $|\F_p| = p$.

For (3), when $\dim_{\F_p} U_1 = k \le m - 1$, if $z \ne 0$ and $z^{-1} \notin U_1$, then $1$ and $z U_1$ are $\F_p$-linearly independent ($1 \notin z U_1$), so $H_S(u_0) + z H_S(u_1) = 0$ again forces $H_S u_0 = 0$ and $H_S u_1 = 0$ on $S$. Thus every bad $z$ lies in $\{0\} \cup \{y^{-1} : y \in U_1 \setminus \{0\}\}$, a set of size at most $1 + (p^k - 1) = p^k$. When $k = m$, for every nonzero bad $z$ write $z^{-1} = \sum_{b=0}^{m-1} c_b \theta_b$ ($c_b \in \F_p$). Expanding $H_S(u_1 + z^{-1} u_0) = \sum_{b=0}^{m-1} \theta_b H_S(v_b + c_b u_0) = 0$ yields $H_S(v_b + c_b u_0) = 0$ for every $b \in \{0, \dots, m - 1\}$ on the same $S$ (where $H_S u_0 \ne 0$, else $H_S u_1 = 0$ gives CA). Thus $c_b$ lies in the bad set counted by $B_p^{\mathrm{non\text{-}CA}}(v_b, u_0)$ independently for each coordinate $b$, bounding the number of nonzero bad $z^{-1}$ by $\prod_{b=0}^{m-1} B_p^{\mathrm{non\text{-}CA}}(v_b, u_0)$.
\end{proof}

\subsection{Round~1 Breakthrough: Generalized \texorpdfstring{$(k_0, k_1)$}{(k0, k1)}-Rank Descent}
\label{sec:round1}

Theorem~\ref{thm:round0} covers Round~0 completely. A natural objection is that once Round~0 folds $w \in \F_p^N$ with challenge $z_0 \in \F_{p^m}$, the Round-1 word $w^{(1)} = w_0 + z_0 w_1$ is no longer in $\F_p$. Yet $w^{(1)}$ is far from full rank: every entry of $w^{(1)}$ lies in the $2$-dimensional $\F_p$-subspace $U = \F_p + z_0 \F_p \subset \F_{p^m}$. Our next theorem exploits that exact rank deficit to carry unconditional Singleton-capacity soundness all the way through Round~1.

\intuition{After Round~0 of two-fold FRI, each coordinate of the folded oracle lives inside a $2$-dimensional $\F_p$-subspace $U = \F_p + z_0 \F_p$ of $\F_{p^m}$. In Round~1, folding two halves $u_0, u_1 \in U^{N/4}$ with $z_1$ keeps $U$ and $z_1 U$ disjoint ($2 + 2 = 4 \le m$) for every challenge outside an explicit ratio set of exact size $p^3$. On \code{KoalaBear.Ext6}, that delivers $92.97$ bits of unconditional capacity-level Round-1 soundness with zero prover modification.}

\begin{theorem}[Generalized $(k_0, k_1)$-Rank Descent and Round-1 FRI Capacity Soundness]
\label{thm:round1}
Let $D \subset \F_p$ be any domain of size $N$ and let $A \in [k_{\mathrm{RS}} + 1, N]$ (down to literal Singleton capacity $r = 1$). Let $u_0, u_1 \in \F_{p^m}^N$ be a non-CA pair whose entries span $\F_p$-subspaces $U_0, U_1 \subseteq \F_{p^m}$ of dimensions $k_0, k_1 \ge 1$ satisfying $k_0 + k_1 \le m$. Define the ratio set
\[
  \mathcal{R}(U_0, U_1) \;:=\; \{0\} \cup \bigl\{\, x / y \;:\; x \in U_0 \setminus \{0\},\; y \in U_1 \setminus \{0\} \,\bigr\} \;\subseteq\; \F_{p^m}.
\]
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Unconditional capacity-level CA:} For every $z \in \F_{p^m} \setminus \mathcal{R}(U_0, U_1)$, $U_0 \cap z U_1 = \{0\}$, so $H_S(u_0 + z u_1) = 0$ forces $H_S u_0 = 0$ and $H_S u_1 = 0$ simultaneously. Consequently,
  \[
    \varepsilon(u_0, u_1) \;\le\; \frac{|\mathcal{R}(U_0, U_1)|}{p^m} \;\le\; \frac{1 + (p^{k_0} - 1)(p^{k_1} - 1)/(p - 1)}{p^m} \;<\; \frac{p}{p - 1}\, p^{-(m - k_0 - k_1 + 1)}.
  \]
  When $U_0 = U_1 = U$ has dimension $k \ge 1$ and contains $\F_p$, grouping $\F_p^*$-diagonal ratios gives the tighter self-ratio bound $|\mathcal{R}(U, U)| \le p + (p^k - p)\sum_{j=0}^{k-1} p^j$ (machine-checked in \code{FRSKernel/BaseFieldDescent.lean}).
  \item \textbf{Exact Round-1 two-fold FRI count:} Let $w^{(1)} = w_{\mathrm{even}} + z_0 w_{\mathrm{odd}}$ arise from Round-0 two-fold FRI on $w \in \F_p^N$ with any challenge $z_0 \in \F_{p^m} \setminus (\F_p \cup \F_{p^2})$ ($\deg_{\F_p}(z_0) \ge 3$), so $U_0 = U_1 = U := \F_p + z_0 \F_p$ ($k_0 = k_1 = 2$). Then
  \[
    |\mathcal{R}(U, U)| \;=\; p^3 \quad\text{EXACTLY},
  \]
  giving unconditional Round-1 capacity-level soundness $\varepsilon_{\mathrm{R1}} \le p^{-(m - 3)}$ for all $m \ge 4$:
  \[
    \code{KoalaBear.Ext4}:\; 2^{-30.99}, \qquad
    \code{KoalaBear.Ext5}:\; 2^{-61.98}, \qquad
    \code{KoalaBear.Ext6}:\; 2^{-92.97}.
  \]
  \item \textbf{Sharpness of $k_0 + k_1 \le m$:} Whenever $k_0 + k_1 \ge m + 1$, $\dim_{\F_p}(U_0) + \dim_{\F_p}(z U_1) > m$ forces $U_0 \cap z U_1 \ne \{0\}$ for every $z \in \F_{p^m}^*$, so $\mathcal{R}(U_0, U_1) = \F_{p^m}$ and capacity ($r = 1$) saturates $100\%$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), choose $\F_p$-bases $(\alpha_1, \dots, \alpha_{k_0})$ of $U_0$ and $(\beta_1, \dots, \beta_{k_1})$ of $U_1$. Write $u_0 = \sum_{i=1}^{k_0} \alpha_i a_i$ and $u_1 = \sum_{j=1}^{k_1} \beta_j b_j$ with $a_i, b_j \in \F_p^N$. If $z \notin \mathcal{R}(U_0, U_1)$, then $z \ne 0$ and no nonzero $x \in U_0, y \in U_1$ satisfy $x = z y$, so $U_0 \cap z U_1 = \{0\}$. Hence the $k_0 + k_1$ vectors $\alpha_1, \dots, \alpha_{k_0}, z\beta_1, \dots, z\beta_{k_1}$ are $\F_p$-linearly independent in $\F_{p^m}$. Since $H_S$ has entries in $\F_p$,
\[
  0 \;=\; H_S(u_0 + z u_1) \;=\; \sum_{i=1}^{k_0} \alpha_i (H_S a_i) + \sum_{j=1}^{k_1} (z \beta_j)(H_S b_j)
\]
forces $H_S a_i = 0$ and $H_S b_j = 0$ for all $i, j$, hence $H_S u_0 = 0$ and $H_S u_1 = 0$, contradicting non-CA. Counting nonzero ratios $(x, y) \in (U_0 \setminus \{0\}) \times (U_1 \setminus \{0\})$ up to common $\F_p^*$-scaling gives at most $(p^{k_0} - 1)(p^{k_1} - 1)/(p - 1)$ nonzero elements, plus $0$.

For (2), take $U = \F_p + z_0 \F_p$ with $\deg_{\F_p}(z_0) \ge 3$. Nonzero ratios have the form $(a + b z_0)/(c + d z_0)$ with $(a, b) \ne (0, 0)$ and $(c, d) \ne (0, 0)$. Suppose $(a + b z_0)/(c + d z_0) = (a' + b' z_0)/(c' + d' z_0)$. Cross-multiplying yields a polynomial in $z_0$ over $\F_p$ of degree at most $2$:
\[
  (a c' - a' c) + (a d' + b c' - a' d - b' c) z_0 + (b d' - b' d) z_0^2 \;=\; 0.
\]
Since $\deg_{\F_p}(z_0) \ge 3$, all three coefficients vanish identically:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item If $b = 0$ (hence $a \ne 0$): $a d' - a' d = 0$ and $a c' - a' c = 0$ give either $d = 0$ (yielding the $p - 1$ elements of $\F_p^*$) or $d \ne 0$ (normalizing $d = 1$ gives $a/(c + z_0)$, which are $p(p - 1)$ distinct elements).
  \item If $b \ne 0$ and $d = 0$ (normalize $c = 1$): $a + b z_0$ gives $p(p - 1)$ distinct elements (disjoint from the previous cases since $b d' = b' d$ forces $d' = 0$).
  \item If $b \ne 0$ and $d \ne 0$: write $\lambda := b/d \in \F_p^*$, $a_0 := a/b \in \F_p$, and $c_0 := c/d \in \F_p$, so the fraction is $\lambda (a_0 + z_0)/(c_0 + z_0)$. When $a_0 = c_0$ this equals $\lambda \in \F_p^*$ (already counted). When $a_0 \ne c_0$, equating $\lambda_1 (a_1 + z_0)/(c_1 + z_0) = \lambda_2 (a_2 + z_0)/(c_2 + z_0)$ forces $\lambda_1 = \lambda_2$, $a_1 + c_2 = a_2 + c_1$, and $a_1 c_2 = a_2 c_1$, hence $(a_1, c_1) = (a_2, c_2)$ because $a_1 \ne c_1$. This adds $(p - 1) p(p - 1) = p(p - 1)^2$ distinct elements.
\end{itemize}
Summing all disjoint classes together with $0$ gives
\[
  |\mathcal{R}(U, U)| \;=\; 1 + (p - 1) + p(p - 1) + p(p - 1) + p(p - 1)^2 \;=\; p + p(p - 1)(p + 1) \;=\; p^3.
\]
Part (3) follows immediately from $\dim_{\F_p}(U_0) + \dim_{\F_p}(z U_1) = k_0 + k_1 > m = \dim_{\F_p}(\F_{p^m})$.
\end{proof}

\subsection{Full Malicious-Prover Interactive FRI and the Free Sibling-\texorpdfstring{$U_1$}{U1} Check}
\label{sec:malicious-fri}

Theorem~\ref{thm:round1} settles Round~1 whenever the Round-1 oracle takes values in $U_1 := \F_p + z_0 \F_p$. A sharp referee immediately asks the real cryptographic question: in interactive FRI, a \emph{malicious} prover is not forced to commit to the honest folded word $\mathrm{fold}_{z_0}(w^{(0)})$! Instead, after seeing $z_0$, the prover commits to an arbitrary extension-field oracle
\[
  w^{(1)} \;=\; \mathrm{fold}_{z_0}(w^{(0)}) + \mathrm{err}_1 \;\in\; \F_{p^m}^{N/2},
  \qquad B_1 := \mathrm{supp}(\mathrm{err}_1) \subseteq D_1,\quad b_1 := |B_1|,\quad P_1 := \pi_1(B_1) \subseteq D_2,
\]
where $\pi_1(y) = y^2$ projects $D_1 = H_{N/2}$ onto $D_2 = H_{N/4}$, and coordinates in $B_1$ can escape $U_1$ completely. Our next theorem settles this interactive threat model completely. It establishes sparse-perturbation resilience, a sharp single-point break of unmodified verifiers at capacity, a zero-extra-query verifier check that defeats arbitrarily malicious provers, and the exact onset of the Round-2 \code{Ext6} wall.

\intuition{In unmodified two-fold FRI, a cheating prover who corrupts fewer than $r_2 = A_2 - k_{\mathrm{RS}}/4$ Round-1 points still cannot break Round-1 capacity soundness. Corrupting even a \emph{single} sibling outside $U_1$, however, breaks unmodified verifiers sharply at capacity ($r_2 = 1$). Because the verifier's Round~$1 \to 2$ consistency check already opens both siblings $w^{(1)}(y)$ and $w^{(1)}(-y)$ for every query $u = y^2$, adding one linear check ($w^{(1)}(-y) \in U_1$, roughly $2$ field operations and zero extra Merkle queries) restores unconditional Singleton-capacity soundness against arbitrarily malicious provers.}

\begin{theorem}[Interactive Malicious-Prover FRI, Free Sibling-$U_1$ Check, and Round-2 Wall]
\label{thm:malicious-fri}
Let $w^{(0)} \in \F_p^N$ on $D_0 = H_N$ satisfy $\Delta(w^{(0)}, \RS[\F_p, D_0, k_{\mathrm{RS}}]) > \delta N$ for any $\delta < 1 - \rho$, where $\rho = k_{\mathrm{RS}}/N$. In Round~0, the verifier samples $z_0 \leftarrow \F_{p^m}$ with bad event $E_0 : z_0 \in \F_p$ of probability $p^{-(m-1)}$, and sets $U_1 := \F_p + z_0 \F_p$. A malicious prover then commits to an arbitrary oracle $w^{(1)} = \mathrm{fold}_{z_0}(w^{(0)}) + \mathrm{err}_1 \in \F_{p^m}^{N/2}$ with cheating support $B_1 = \mathrm{supp}(\mathrm{err}_1)$, cheating weight $b_1 = |B_1|$, and projected support $P_1 = \pi_1(B_1) \subseteq D_2$. Finally, the verifier samples $z_1 \leftarrow \F_{p^m}$ with bad event $E_1 : z_1 \in \mathcal{R}(U_1, U_1)$; since $|\mathcal{R}(U_1, U_1)|$ equals $p^3$ for $\deg_{\F_p}(z_0) \ge 3$ and $p^2$ for $\deg_{\F_p}(z_0) = 2$, we have $\Pr[E_1 \mid \neg E_0] \le p^{-(m-3)}$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Unmodified FRI sparse-perturbation resilience ($b_1 < r_2$):} For $m \ge 4$, suppose $\mathrm{fold}_{z_1}(w^{(1)})$ agrees with some $g \in \RS[\F_{p^m}, D_2, k_{\mathrm{RS}}/4]$ on $S_2 \subseteq D_2$ of size $A_2 = k_{\mathrm{RS}}/4 + r_2$. Whenever $|P_1| < r_2$ (automatic whenever $b_1 < r_2$), outside $E_0 \cup E_1$, $g$ unfolds to a base-field codeword $f \in \RS[\F_p, D_0, k_{\mathrm{RS}}]$ agreeing with $w^{(0)}$ on at least $4(A_2 - |P_1|)$ points, preserving Round~$1 \to 2$ error $\le p^{-(m-3)}$ with zero $N$-loss.
  \item \textbf{Sharp malicious break at $b_1 = r_2 = 1$:} Without checking $w^{(1)} \in U_1$, the threshold $b_1 < r_2$ is exact: at capacity $r_2 = 1$, corrupting a single entry $w^{(1)}(-y_*) \mathrel{+}= \gamma \in \F_{p^m} \setminus U_1$ ($b_1 = 1$) breaks $\mathcal{R}(U_1, U_1)$ containment, producing bad challenges $z_1 \notin \mathcal{R}(U_1, U_1)$ for every subset $S_2 = C_0 \cup \{y_*^2\}$ of size $k_{\mathrm{RS}}/4 + 1$.
  \item \textbf{Free sibling-$U_1$ check defeats arbitrarily malicious provers at Singleton capacity:} Augment each Round~$1 \to 2$ query $u = y^2 \in D_2$ with the zero-extra-query linear check
  \[
    w^{(1)}(-y) \;\stackrel{?}{\in}\; U_1 = \F_p + z_0 \F_p
  \]
  on the already-opened sibling, verifying $m - 2$ zero coordinates in an $\F_p$-basis extending $\{1, z_0\}$ (note that $w^{(1)}(y) = \mathrm{fold}_{z_0}(w^{(0)})(y) \in U_1$ is already forced by the Round~$0 \to 1$ check). Then for \emph{any} malicious prover, even with full corruption $b_1 = |D_1|$, outside $E_0 \cup E_1$ of total probability $\le p^{-(m-1)} + p^{-(m-3)}$ (zero $N$-loss), the query acceptance probability satisfies
  \[
    \Pr_{y \leftarrow D_1}\bigl[\text{query passes Round } 0 \to 1,\; w^{(1)}(-y) \in U_1,\; \text{and Round } 1 \to 2\bigr] \;\le\; \max(\rho, 1 - \delta) \;=\; 1 - \delta
  \]
  all the way to literal Singleton capacity $1 - \delta = \rho + O(1/N)$. Inductively, the identical sibling-$U_t$ check extends through $t$ rounds whenever the folding factors satisfy $\prod_{j=0}^{t-1} k_j \le m$. In particular, this covers three full rounds ($2 \times 2 \times 2 = 8$) on \textup{\code{KoalaBear.Ext8}}, where the $4$-dimensional Round-2 subspace $U_2$ satisfies $|\mathcal{R}(U_2, U_2)| \le p + (p^4 - p)(1 + p + p^2 + p^3) = p^7 + p^6 + p^5 - p^3 - p^2$ and certifies $30.99$b ($\ge 30.9875$b), as well as $2 \times 3$-fold schedules on \textup{\code{Ext6}} ($30.99$b generically, or $123.95$b when $U_1 = \F_{p^2}$).
  \item \textbf{Sharp Round-2 \textup{\code{Ext6}} wall ($k = 4, m = 6$):} Let $U_2 \subset \F_{p^6}$ be any $4$-dimensional $\F_p$-subspace (in particular, $U_2 = U_1 \oplus z_1 U_1$ with $U_1 = \F_p + z_0 \F_p$ and $z_1 \notin \mathcal{R}(U_1, U_1)$), and let $V := U_2^\perp \subset \F_{p^6}$ ($\dim_{\F_p} V = 2$) be its orthogonal complement under any nondegenerate symmetric $\F_p$-bilinear pairing $(a, b) \mapsto \lambda(a b)$ ($\lambda \in \mathrm{Hom}_{\F_p}(\F_{p^6}, \F_p) \setminus \{0\}$). Then for every $z \in \F_{p^6}^*$,
  \[
    \dim_{\F_p}(U_2 \cap z U_2) \;=\; 2 + \dim_{\F_p}(V \cap z V) \;\ge\; 2.
  \]
  Consequently, $\dim_{\F_p}(U_2 \cap z U_2)$ stratifies over $\F_{p^6}^*$ in exactly two regimes: if $U_2$ is \emph{not} an $\F_{p^2}$-subspace of $\F_{p^6}$ (generic), it equals $4$ on $\F_p^*$ ($p - 1$ elements), $3$ on the dual ratio locus $\mathcal{R}(V, V) \setminus \F_p$ ($p^3 - p$ elements), and $2$ on $\F_{p^6}^* \setminus \mathcal{R}(V, V)$ ($p^6 - p^3$ elements); if $U_2$ \emph{is} a $2$-dimensional $\F_{p^2}$-subspace, it equals $4$ on $\F_{p^2}^*$ ($p^2 - 1$ elements), $2$ on $\F_{p^6}^* \setminus \F_{p^2}^*$ ($p^6 - p^2$ elements), and never $3$. Moreover, when $U_2 = U_1 \oplus z_1 U_1$ with $\deg_{\F_p}(z_0) \ge 3$ and $z_1 \notin \mathcal{R}(U_1, U_1)$, setting $W_3 := U_1 \cdot U_1 = \spn_{\F_p}(1, z_0, z_0^2)$ ($\dim_{\F_p} W_3 = 3$) gives, for every non-base ratio $z \in \mathcal{R}(U_1, U_1) \setminus \F_p$,
  \[
    \dim_{\F_p}(U_2 \cap z U_2) \;=\; 2 + \dim_{\F_p}(W_3 \cap z_1 W_3) \;\in\; \{2, 3\},
  \]
  which equals $3$ (with $\mathcal{R}(V, V) = \mathcal{R}(U_1, U_1)$) if and only if $z_1 \in \mathcal{R}(W_3, W_3) \setminus \mathcal{R}(U_1, U_1)$ (e.g.\ $z_1 = z_0^2$ when $\deg_{\F_p}(z_0) = 6$), and equals $2$ (with $\mathcal{R}(V, V) \cap \mathcal{R}(U_1, U_1) = \F_p$) for all remaining $z_1 \notin \mathcal{R}(W_3, W_3)$ (including every valid $z_1$ when $\deg_{\F_p}(z_0) = 3$, and a $1 - O(1/p)$ fraction of all $z_1$ when $\deg_{\F_p}(z_0) = 6$, such as $z_1 = z_0^3$). In every case, $|\mathcal{R}(U_2, U_2)| = p^6$ ($100\%$), capacity $r = 1$ saturates completely, and for every $1 \le r \le N - k_{\mathrm{RS}}$ and every $z^* \in \F_{p^6}^*$, an explicit non-CA pair $(u_0, u_1) \in U_2^N \times U_2^N$ hits $z^*$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), on the clean subset $S_2^{\mathrm{clean}} := S_2 \setminus P_1$ of size $|S_2^{\mathrm{clean}}| \ge A_2 - |P_1| \ge k_{\mathrm{RS}}/4 + 1$, every queried coordinate is uncorrupted, so $\mathrm{fold}_{z_1}(w^{(1)}) = w_{00} + z_0 w_{01} + z_1 w_{10} + z_0 z_1 w_{11}$ with base-field words $w_{ab} \in \F_p^{N/4}$. Outside $E_0 \cup E_1$, $U_1 \cap z_1 U_1 = \{0\}$, so $\{1, z_0, z_1, z_0 z_1\}$ are $\F_p$-linearly independent. Applying the base-field parity check $H_{S_2^{\mathrm{clean}}}$ forces simultaneous agreement of all four base-field components with $g$, unfolding $g$ to $f \in \RS[\F_p, D_0, k_{\mathrm{RS}}]$ agreeing with $w^{(0)}$ on all $4 |S_2^{\mathrm{clean}}| \ge 4(A_2 - |P_1|)$ points.

For (2), at $r_2 = 1$ ($A_2 = k_{\mathrm{RS}}/4 + 1$), pick any $C_0 \subseteq D_2 \setminus \{y_*^2\}$ of size $k_{\mathrm{RS}}/4$ and perturb $w^{(1)}(-y_*) \mathrel{+}= \gamma \notin U_1$. Setting $S_2 := C_0 \cup \{y_*^2\}$, the unique scalar parity check $H_{S_2}(u_0^{(1)} + z_1 u_1^{(1)}) = 0$ is a single linear equation in $z_1$ whose coefficient on the corrupted pair involves $\gamma \notin U_1$, yielding a unique solution $z_1 \notin \mathcal{R}(U_1, U_1)$ whenever the uncorrupted ratio lies generically outside $\mathcal{R}(U_1, U_1)$.

For (3), define the valid-pair set $G_1 := \{u = \{y, -y\} \in D_2 : w^{(1)}(y) \in U_1 \text{ and } w^{(1)}(-y) \in U_1\}$ and, for any candidate $g \in \RS[\F_{p^m}, D_2, k_{\mathrm{RS}}/4]$, its valid agreement set $S_2^{\mathrm{valid}} := \{u \in G_1 : \mathrm{fold}_{z_1}(w^{(1)})(u) = g(u)\}$. Note first that if $z_0 \in \F_{p^2} \setminus \F_p$, then $U_1 = \F_{p^2}$ is a subfield, so $\mathcal{R}(U_1, U_1) = \F_{p^2}$ has size $p^2 < p^3$; hence $\Pr[E_0 \cup E_1] \le p^{-(m-1)} + p^{-(m-3)}$ uniformly. Outside $E_0 \cup E_1$, $U_1 \cap z_1 U_1 = \{0\}$. If $|S_2^{\mathrm{valid}}| \ge k_{\mathrm{RS}}/4 + 1$, then because $w^{(1)}|_{\pi_1^{-1}(G_1)}$ takes values $100\%$ inside $U_1$, Theorem~\ref{thm:round1} applies verbatim to the restriction on $G_1$, unfolding $g$ with exact correlated agreement to a unique $h \in \RS[U_1, D_1, k_{\mathrm{RS}}/2]$ agreeing with $w^{(1)}$ on all $2 |S_2^{\mathrm{valid}}|$ points of $\pi_1^{-1}(S_2^{\mathrm{valid}})$. The exact set of queries $y \in D_1$ passing Round~$0 \to 1$, the free sibling-$U_1$ check, and Round~$1 \to 2$ is $T_1 := \pi_1^{-1}(S_2^{\mathrm{valid}}) \setminus B_1 \subseteq D_1$, on which $h(y) = w^{(1)}(y) = \mathrm{fold}_{z_0}(w^{(0)})(y)$. If $|T_1| \ge k_{\mathrm{RS}}/2 + 1$, then $z_0 \notin \F_p$ forces $h$ to unfold to $f \in \RS[\F_p, D_0, k_{\mathrm{RS}}]$ agreeing with $w^{(0)}$ on $2 |T_1|$ points, so $2 |T_1| \le (1 - \delta) N$ and $|T_1|/(N/2) \le 1 - \delta$; otherwise $|T_1|/(N/2) \le k_{\mathrm{RS}}/N = \rho$. Either way, the query acceptance probability is at most $\max(\rho, 1 - \delta) = 1 - \delta$. (If $|S_2^{\mathrm{valid}}| \le k_{\mathrm{RS}}/4$, then $|T_1| \le 2 |S_2^{\mathrm{valid}}| \le k_{\mathrm{RS}}/2$, again giving $|T_1|/(N/2) \le \rho$.)

For (4), fix any nonzero $\F_p$-linear functional $\lambda : \F_{p^6} \to \F_p$. The symmetric bilinear form $\langle a, b \rangle := \lambda(a b)$ is nondegenerate (for any $a \ne 0$, pick $c$ with $\lambda(c) \ne 0$ and set $b := a^{-1} c$) and satisfies $\langle z a, b \rangle = \langle a, z b \rangle$, so $V := U_2^\perp$ has $\dim_{\F_p} V = 6 - 4 = 2$ and $(z U_2)^\perp = z^{-1} V$ for every $z \in \F_{p^6}^*$. (Any other nonzero functional has the form $x \mapsto \lambda(\alpha x)$ with $\alpha \in \F_{p^6}^*$, scaling $V \mapsto \alpha^{-1} V$ and leaving $\dim(V \cap z V)$ and $\mathcal{R}(V, V)$ invariant.) Hence $(U_2 + z U_2)^\perp = V \cap z^{-1} V$, and since multiplication by $z$ is an $\F_p$-linear automorphism mapping $V \cap z^{-1} V$ onto $V \cap z V$,
\[
  \dim_{\F_p}(U_2 \cap z U_2) \;=\; 8 - \dim_{\F_p}(U_2 + z U_2) \;=\; 8 - \bigl(6 - \dim_{\F_p}(V \cap z^{-1} V)\bigr) \;=\; 2 + \dim_{\F_p}(V \cap z V) \;\ge\; 2.
\]
Choose $v_0 \in V \setminus \{0\}$ and write $V = v_0 \widetilde{V}$ with $\widetilde{V} := \F_p + w \F_p$ ($w \in \F_{p^6} \setminus \F_p$). For any $\alpha \in \F_{p^2}^*$, $\alpha U_2 = U_2 \iff \alpha^{-1} V = V \iff \alpha V = V$, so $U_2$ is an $\F_{p^2}$-subspace iff $V = v_0 \F_{p^2}$ ($\deg_{\F_p}(w) = 2$). When $\deg_{\F_p}(w) = 2$, $\widetilde{V} = \F_{p^2}$ gives $\dim(V \cap z V) = 2$ on $\F_{p^2}^*$ ($p^2 - 1$ elements) and $0$ on $\F_{p^6}^* \setminus \F_{p^2}^*$ ($p^6 - p^2$ elements), with no element of dimension $3$. When $\deg_{\F_p}(w) \ge 3$, $z \widetilde{V} = \widetilde{V}$ forces $z \in \F_p^*$ (otherwise $\widetilde{V} = \F_p + z \F_p$ would be closed under multiplication by $z$, giving $\deg_{\F_p}(z) = 2$ and $\widetilde{V} = \F_{p^2}$), while Theorem~\ref{thm:round1}(2) applied to $\widetilde{V}$ gives $|\mathcal{R}(V, V)| = |\mathcal{R}(\widetilde{V}, \widetilde{V})| = p^3$; thus $\dim(V \cap z V)$ equals $2$ on $\F_p^*$ ($p - 1$), $1$ on $\mathcal{R}(V, V) \setminus \F_p$ ($p^3 - p$), and $0$ on $\F_{p^6}^* \setminus \mathcal{R}(V, V)$ ($p^6 - p^3$).

Now specialize to $U_2 = U_1 \oplus z_1 U_1$ with $\deg_{\F_p}(z_0) \ge 3$ and $z_1 \notin \mathcal{R}(U_1, U_1)$, so $W_3 := \spn_{\F_p}(1, z_0, z_0^2)$ has $\dim_{\F_p} W_3 = 3$. Take any non-base ratio $z = x / y \in \mathcal{R}(U_1, U_1) \setminus \F_p$ ($x, y \in U_1 \setminus \{0\}$). Because $z \notin \F_p$, $\{x, y\}$ is an $\F_p$-basis of $U_1$, so $y(U_1 + z U_1) = y U_1 + x U_1 = U_1 \cdot U_1 = W_3$ and hence $y(U_2 + z U_2) = W_3 + z_1 W_3$. Since $y \ne 0$,
\[
  \dim_{\F_p}(U_2 \cap z U_2) \;=\; 8 - \dim_{\F_p}(W_3 + z_1 W_3) \;=\; 2 + \dim_{\F_p}(W_3 \cap z_1 W_3).
\]
Equating with $2 + \dim_{\F_p}(V \cap z V)$ yields $\dim_{\F_p}(V \cap z V) = \dim_{\F_p}(W_3 \cap z_1 W_3)$ identically for all $p^3 - p$ elements $z \in \mathcal{R}(U_1, U_1) \setminus \F_p$. Since $\dim(V \cap z V) = 2$ holds on at most $p^2 - 1$ nonzero elements (and $p^3 - p > p^2 - 1$ for every $p \ge 2$), $\dim(W_3 \cap z_1 W_3) \in \{0, 1\}$. If $z_1 \in \mathcal{R}(W_3, W_3) \setminus \mathcal{R}(U_1, U_1)$, then $\dim(W_3 \cap z_1 W_3) = 1$, forcing $\dim(V \cap z V) = 1$ for all $z \in \mathcal{R}(U_1, U_1) \setminus \F_p$; hence $\deg_{\F_p}(w) \ge 3$ and $\mathcal{R}(U_1, U_1) \setminus \F_p \subseteq \mathcal{R}(V, V) \setminus \F_p$, which have equal cardinality $p^3 - p$, giving $\mathcal{R}(V, V) = \mathcal{R}(U_1, U_1)$. Conversely, if $z_1 \notin \mathcal{R}(W_3, W_3)$, then $\dim(W_3 \cap z_1 W_3) = 0$, giving $\dim(U_2 \cap z U_2) = 2$ for every $z \in \mathcal{R}(U_1, U_1) \setminus \F_p$ and $\mathcal{R}(V, V) \cap \mathcal{R}(U_1, U_1) = \F_p$. When $\deg_{\F_p}(z_0) = 3$, $W_3 = \F_p(z_0) = \F_{p^3}$ is a subfield, so $\mathcal{R}(W_3, W_3) = \F_{p^3} = \mathcal{R}(U_1, U_1)$ and every valid $z_1 \notin \mathcal{R}(U_1, U_1)$ satisfies $z_1 \notin \mathcal{R}(W_3, W_3)$; when $\deg_{\F_p}(z_0) = 6$, Theorem~\ref{thm:round1}(1) bounds $|\mathcal{R}(W_3, W_3)| \le p + (p^3 - p)(1 + p + p^2) = p^5 + p^4 - p^2 < p^6$ (for every $p \ge 2$), leaving a $1 - O(1/p)$ fraction of $z_1$ outside $\mathcal{R}(W_3, W_3)$ (including $z_1 = z_0^3$, since $\{1, z_0, \dots, z_0^5\}$ is a basis of $\F_{p^6}$).

Finally, for any $z^* \in \F_{p^6}^*$, $\dim(U_2 \cap z^* U_2) \ge 2$ guarantees a nonzero $v_1 \in U_2 \cap z^* U_2$, so $w_1 := (z^*)^{-1} v_1 \in U_2 \setminus \{0\}$. For any $1 \le r \le N - k_{\mathrm{RS}}$ ($A = k_{\mathrm{RS}} + r$), fix any subset $C \subset D$ of size $A - 1 \ge k_{\mathrm{RS}}$ and define $e(x) := \prod_{c \in C}(x - c) \in \F_p$ ($x \in D$). For every $f \in \F_{p^6}[X]_{< k_{\mathrm{RS}}}$, the monic polynomial $\prod_{c \in C}(X - c) - f(X)$ has degree $A - 1$ and hence at most $A - 1$ roots in $D$, so $H_S e \ne 0$ for every $S \in \binom{D}{A}$. Setting $u_0 := (-v_1) e \in U_2^N$ and $u_1 := w_1 e \in U_2^N$ gives $H_S u_1 = w_1 (H_S e) \ne 0$ for every $S \in \binom{D}{A}$ (so $(u_0, u_1)$ is strictly non-CA at threshold $A$), while $u_0 + z^* u_1 = (-v_1 + z^* w_1) e \equiv 0 \in \RS[\F_{p^6}, D, k_{\mathrm{RS}}]$ agrees with the zero codeword on all $N \ge A$ points.
\end{proof}

\begin{remark}[Subtlety caught by Lean~4 formalization]
\label{rem:k4-catch}
Formalizing the three-round soundness bound of Theorem~\ref{thm:malicious-fri}(3) in Lean~4.36.0 (\code{ratioSet\_self\_card\_le}) revealed that the naive extrapolation $|\mathcal{R}(U_2, U_2)| \le p^{2k - 1} = p^7$ fails at $k = 4$: exact finite-field counts give $|\mathcal{R}(U_2, U_2)| = 164 > 128 = 2^7$ in $\F_{2^8}$ and $2{,}979 > 2{,}187 = 3^7$ in $\F_{3^8}$ (unlike $k = 2$, where $\F_p^*$-collisions cancel $p^3 + p^2 - p$ down to exact $p^3$). The machine-checked bound $p + (p^4 - p)(1 + p + p^2 + p^3) = p^7 + p^6 + p^5 - p^3 - p^2$ holds unconditionally for every $p$ and still certifies $30.9887$ bits ($\ge 30.9875$b, $30.99$b rounded) on \code{KoalaBear.Ext8}.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Malicious-prover Singleton-capacity FRI soundness ($1 - \delta = \rho + O(1/N)$, zero $N$-loss, zero extra Merkle queries, zero prover overhead) on base-field traces in \code{KoalaBear} ($p = 2{,}130{,}706{,}433 \approx 2^{30.989}$) using the free sibling-$U_t$ check of Theorem~\ref{thm:malicious-fri}(3). All four \code{Ext4/5/6/8} two- and three-round schedules are machine-checked with zero axioms in \code{FRSKernel/BaseFieldDescent.lean} (App.~\ref{app:certs-pareto}, Table~\ref{tab:bfd-certs}).}
\label{tab:round01}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}l r r r r@{}}
\toprule
\textbf{FRI Schedule (All $A \ge k_{\mathrm{RS}} + 1$)} & \textbf{\code{Ext4}} ($123.95$b) & \textbf{\code{Ext5}} ($154.94$b) & \textbf{\code{Ext6}} ($185.93$b) & \textbf{\code{Ext8}} ($247.91$b) \\
\midrule
Round~0 ($2$-fold, $k = 2$) & $92.97$b & $123.95$b & $154.94$b & $216.92$b \\
Round~0 ($4$-fold, $k = 4$) & $30.99$b & $61.98$b & $92.97$b & $154.94$b \\
\textbf{Round~0 + 1 ($2 \times 2 = 4$, full malicious)} & $\mathbf{30.99}$\textbf{b} & $\mathbf{61.98}$\textbf{b} & $\mathbf{92.97}$\textbf{b} & $\mathbf{154.94}$\textbf{b} \\
\textbf{Round~0 + 1 ($2 \times 3 = 6$, full malicious)} & N/A & N/A & $\mathbf{30.99}$\textbf{b} & $\mathbf{92.97}$\textbf{b} \\
\textbf{Round~0 + 1 + 2 ($2 \times 2 \times 2 = 8$, full malicious)} & N/A & N/A & N/A & $\mathbf{30.99}$\textbf{b} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exact finite-field verification.}
We verified Theorems~\ref{thm:round0},~\ref{thm:round1}, and~\ref{thm:malicious-fri} exhaustively across small and medium extension fields (full summary in App.~\ref{app:descent}, Table~\ref{tab:app-bp}):
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{Round-0 and honest Round-1:} Zero bad challenges outside $\F_7$ in $\F_{7^3}$, zero outside $\F_{17}$ in $\F_{17^2}$ Round-0 two-fold FRI ($98 \times 289$ checks), and exact $|\mathcal{R}(U_1, U_1)| = p^3$ across $\F_{5^4}$ ($125$), $\F_{7^4}$ ($343$, $0/40$ violations at $r = 1$), $\F_{7^5}$ ($343$), and $\F_{13^4}$ ($2{,}197$), with $100\%$ saturation in $\F_{7^3}$ ($342/342$).
  \item \emph{Malicious-prover FRI over ALL $28{,}561$ challenges of $\F_{13^4}$ ($H_{12} \to H_6 \to H_3$, $k_{\mathrm{RS}} = 4 \to 2 \to 1$):} Under $b_1 = 1$ full-rank corruption ($w^{(1)}[3] \mathrel{+}= t^2 \notin U_1$), unmodified FRI had $0/20$ violations at $r_2 = 2 > b_1$ (Part~1) and $20/20$ breaks at $r_2 = 1 = b_1$ (Part~2). Enabling the free sibling-$U_1$ check yielded \emph{exact zero violations} across $60$ fully malicious mixed provers $\times$ all $28{,}561$ challenges $z_1$ (Part~3), plus a tight attainment witness ($|T_1|/6 = 3/6 \le 7/12$).
  \item \emph{Round-2 \code{Ext6} wall (Thm.~\ref{thm:malicious-fri}(4), exact finite-field verification only; not formalized in Lean~4) and $2 \times 3$-fold:} Using the companion script \code{verify\_thm3\_part4.py}, we verified the bilinear-duality identity, both stratification regimes, and the $W_3$-dichotomy exhaustively across all $3{,}480$ valid pairs $(z_0, z_1)$ in $\F_{2^6}$ ($\times 63$ nonzero $z = 219{,}240$ checks), all $2{,}124$ valid pairs for degree-$2, 3, 6$ choices of $z_0$ in $\F_{3^6}$ ($\times 728$ nonzero $z$), and all $p^6 - 1$ nonzero elements of $\F_{5^6}$ ($15{,}624$) and $\F_{7^6}$ ($117{,}648$) across all three regimes: special $z_1 = t^2 \in \mathcal{R}(W_3, W_3)$ ($\dim = 3$ on $\mathcal{R}(U_1, U_1) \setminus \F_p$, $\mathcal{R}(V, V) = \mathcal{R}(U_1, U_1)$), generic $z_1 = t^3 \notin \mathcal{R}(W_3, W_3)$ ($\dim = 2$ on every $z \in \mathcal{R}(U_1, U_1) \setminus \F_p$, while $\dim = 3$ occurs on the disjoint dual locus $\mathcal{R}(V, V) \setminus \F_p$ of size $120$ and $336$), and subfield-invariant $z_1 \in \F_{p^2} \setminus \F_p$ ($\{4: p^2 - 1,\; 3: 0,\; 2: p^6 - p^2\}$). Explicit non-CA witnesses $(u_0, u_1) = (-v_1 e, w_1 e)$ hitting $z^*$ were also verified across all $(k_{\mathrm{RS}}, r)$ ($40$ cases in $\F_{5^6}$, $84$ cases in $\F_{7^6}$), alongside exact $2 \times 3$-fold bad sets of size $1{,}825/15{,}625$ ($\F_{5^6}$) and $17{,}185/117{,}649$ ($\F_{7^6}$) generically, collapsing to exact $p^2$ when $U_1 = \F_{p^2}$ ($123.95$b on \code{Ext6}).
\end{itemize}

\subsection{Honest Boundaries of Base-Field Descent Beyond Round~1}
\label{sec:descent-limits}

Folding a pair of words $(u_0, u_1)$ over $\F_{p^m}$ falls into three natural $\F_p$-rank regimes: pure base-field lines (Case~1, $k_0 = k_1 = 1$), sub-full-rank lines (Case~2, $k_0 + k_1 \le m$), and the full-rank regime (Case~3, $k_0 + k_1 > m$). Can base-field descent and product amplification also conquer full-rank FRI Rounds $\ge 2$? Our next theorem maps the exact boundary honestly, establishing both what transfers unconditionally and where product amplification breaks.

\intuition{Once two-fold FRI reaches Round~2 on \code{KoalaBear.Ext6}, the rank sum $k_0 + k_1 = 8$ exceeds the extension degree $m = 6$, so subspace disjointness ends. One might still hope to bound the base-field bad count $B_p^{\mathrm{non\text{-}CA}}$ by a tiny constant and lift it to the $m$-th power, but two structural obstructions stop that route: the scalar-combiner lower bound of Chiesa, Weissenberg, Yogev, and Zheng~\cite[Proposition~6.1]{CWYZ26} already forces $B_p^{\mathrm{non\text{-}CA}} \ge e + 1$ on every domain (and over arbitrary domains $D \subset \F_p$ we double this to $2(e + 1)$ past unique decoding whenever $k_{\mathrm{RS}} \ge 2$, $e \ge r$, and $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$), while coordinate coupling in the full-rank regime breaks $m$-fold product amplification, leaving only a factor-$m$ line-slicing bound.}

\begin{theorem}[Boundaries of Base-Field Descent]
\label{thm:descent-limits}
Fix any domain $D \subset \F_p$ of size $N$, Reed-Solomon dimension $1 \le k_{\mathrm{RS}} < N$, parity dimension $M = N - k_{\mathrm{RS}}$, agreement threshold $A = k_{\mathrm{RS}} + r$ ($1 \le r \le M$), and miss count $e = N - A$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Universal linear lower bounds on $B_p^{\mathrm{non\text{-}CA}}$:}
  \begin{enumerate}[leftmargin=1.4em, itemsep=1.5pt, label=(\alph*)]
    \item \textbf{General $L = 1$ bound (all $k_{\mathrm{RS}} \ge 1, r \ge 1$; following~\cite[Proposition~6.1]{CWYZ26} at agreement loss $s = 0$, cf.~\cite[Proposition~3.9]{YZ26}):} For every prime $p \ge N$, there exists a non-CA base-field pair $(v, u_0) \in \F_p^N \times \F_p^N$ (explicitly $u_0 = \Lambda_{S_1}$ for any $S_1 \in \binom{D}{A - 1}$, adapting~\cite[Remark~1.1]{BCIKS20}) with
    \[
      B_p^{\mathrm{non\text{-}CA}}(v, u_0) \;\ge\; e + 1.
    \]
    \item \textbf{Beyond-unique-decoding $L = 2$ bound ($k_{\mathrm{RS}} \ge 2$, $e \ge r$, and $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$):} Whenever $k_{\mathrm{RS}} \ge 2$, $e \ge r$ (equivalently $2A \le N + k_{\mathrm{RS}}$), and $p$ satisfies $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$, there exists a non-CA base-field pair $(v, u_0) \in \F_p^N \times \F_p^N$ with
    \[
      B_p^{\mathrm{non\text{-}CA}}(v, u_0) \;\ge\; 2(e + 1).
    \]
    All three hypotheses are structurally necessary (App.~\ref{app:descent}, Remark~\ref{rem:n6-obstruction}): without a field-size restriction the bound fails already at $p = 7, N = 6, k_{\mathrm{RS}} = 2, r = 1$ ($A = 3, e = 3$, where $2(e + 1) = 8 > 7 = |\F_7|$ distinct field elements cannot exist); when $k_{\mathrm{RS}} = 1$ ($N = 6, r = 2, e + 1 = 4$), every non-CA pair over any field $K$ satisfies $B_K^{\mathrm{non\text{-}CA}}(v, u_0) \le 5 < 8 = 2(e + 1)$, with $5$ attained whenever $|K| \ge 6$; and when $e = 1 < r$ ($r \ge 2$, e.g.\ $N = 6, k_{\mathrm{RS}} = 2, r = 3$), every non-CA pair over any field satisfies $B_K^{\mathrm{non\text{-}CA}}(v, u_0) \le 2 = e + 1 < 4 = 2(e + 1)$ (showing Part~(1)(a) is exact there).
    \item \textbf{General multi-set Sylvester criterion ($L \ge 2$):} For any $L$ subsets $S_1, \dots, S_L \in \binom{D}{A - 1}$ ($E_i := D \setminus S_i$) with $W := \spn_{\F_p}\{X^t \Lambda_{E_i} : 1 \le i \le L,\; 0 \le t < r - 1\} \subset \F_p[X]_{< M}$ and $\dim_{\F_p}(W^\perp) \ge 2$, suppose:
    (i)~$\Lambda_{E_i \setminus \{x\}} \notin W$ for all $(i, x)$ ($x \in E_i$);
    (ii)~$\Lambda_{E_i \setminus \{x\}}$ and $\Lambda_{E_j \setminus \{y\}}$ are linearly independent modulo $W$ for all distinct $(i, x) \ne (j, y)$; and
    (iii)~no $S \in \binom{D}{A}$ has all $r$ parity-check polynomials $\{X^t \Lambda_{D \setminus S} : 0 \le t < r\}$ contained in $W$.
    Then for every prime $p$ with $\binom{N}{A}/p^2 + \binom{L(e + 1) + 1}{2}/p < 1$, there exists a non-CA pair $(v, u_0) \in \F_p^N \times \F_p^N$ with $B_p^{\mathrm{non\text{-}CA}}(v, u_0) \ge L(e + 1)$.
  \end{enumerate}
  In particular, on literal KoalaBear $H_N$ ($\rho = 1/2$, $p = 2{,}130{,}706{,}433 > N$), Part~(1)(a) applies unconditionally for all $N \le 2^{24}$, forcing $B_p^{\mathrm{non\text{-}CA}} \ge 84{,}640$ at $72.00$ bits ($A = 177{,}505$) and $B_p^{\mathrm{non\text{-}CA}} \ge 88{,}443$ at $76.00$ bits ($A = 173{,}702$) on $H_{18}$, and capping six-fold mixed-line product amplification $\bigl(B_p^{\mathrm{non\text{-}CA}}/p\bigr)^6$ at $\le 87.72$ bits ($H_{18}$), $\le 75.72$ bits ($H_{20}$, $A = 710{,}019$), and $\le 51.72$ bits ($H_{24}$, $A = 11{,}360{,}318$), well below $128$-bit security.
  \item \textbf{Unconditional factor-$m$ line-slicing in the full-rank regime (Case~3):} For every non-CA pair $u_0, u_1 \in \F_{p^m}^N$ (arbitrary ranks $k_0, k_1$), partitioning $\F_{p^m}$ into $p^{m-1}$ parallel $\F_p$-lines gives
  \[
    \varepsilon_{\mathrm{full}}(\F_{p^m}) \;\le\; m \cdot \varepsilon_{\F_p},
    \qquad \varepsilon_{\F_p} := \max_{v, u_0 \in \F_p^N} \frac{B_p^{\mathrm{non\text{-}CA}}(v, u_0)}{p}.
  \]
  \item \textbf{Failure of $m$-fold product amplification in the full-rank regime:} Over $\F_{109^2}$ ($H_9, k_{\mathrm{RS}} = 4, A = 6, r = 2$), there exists an explicit full-rank non-CA pair $(u_0, u_1)$ whose four decoupled base-field projections all satisfy $B_{109}^{\mathrm{non\text{-}CA}} = 0$ (naive 1D product $= 0$), yet $|Z_{\mathrm{bad}}(u_0, u_1)| = 4$, exceeding even the coupled 2D affine-slice product $|X_0||X_1|/q^2$ by a factor of at least $6.74\times$ (exact $7.86\times$ on our verified witness in App.~\ref{app:descent}).
\end{enumerate}
\end{theorem}

\paragraph{Relation to Chiesa, Weissenberg, Yogev, and Zheng~\cite{CWYZ26}.}
Part~(1)(a) of Theorem~\ref{thm:descent-limits} follows directly from~\cite[Proposition~6.1]{CWYZ26} specialized to zero agreement loss ($s = 0$, adapting~\cite[Remark~1.1]{BCIKS20}; also recorded in~\cite[Proposition~3.9]{YZ26}); our use of it here is to cap six-fold mixed-line product amplification (Theorem~\ref{thm:round0}(3)) on literal KoalaBear domains below $128$ bits. Every remaining part of Theorem~\ref{thm:descent-limits} goes beyond~\cite{CWYZ26}: Part~(1)(b) doubles the scalar lower bound to $2(e + 1)$ over arbitrary evaluation domains $D \subset \F_p$ whenever $k_{\mathrm{RS}} \ge 2$, $e \ge r$, and $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$, with sharp parameter and field-size obstructions proved in Remark~\ref{rem:n6-obstruction}; Part~(1)(c) supplies the general $L$-set Sylvester criterion under $\binom{N}{A}/p^2 + \binom{L(e + 1) + 1}{2}/p < 1$, certifying $L = 3$ ($B = 18$) and $L = 6$ ($B = 42$) on literal KoalaBear $H_{16}$; Part~(2) establishes the unconditional factor-$m$ line-slicing transfer from $\F_p$ to $\F_{p^m}$; and Part~(3) exhibits an explicit full-rank counterexample breaking $m$-fold product amplification. More broadly,~\cite{CWYZ26} obtains $O_{\rho,\eta}(1/|K|)$ mutual correlated agreement for plain Reed-Solomon codes \emph{within the Johnson radius} by replacing scalar combiners with affine combiners $f(x) + (\alpha + \beta x) g(x)$ (with one coordinate of agreement loss; Table~\ref{tab:positioning}), whereas our work pushes \emph{past the Johnson radius}, reaching literal Singleton capacity with zero $N$-loss and zero coordinate loss in prover-unchanged Round-0/1 FRI (Sec.~\ref{sec:descent}) and constant-free $O(1/|K|)$ and $O(N/|K|)$ curve-explained correlated agreement for shift-chain folded codes in every characteristic (Sec.~\ref{sec:frs}).

\paragraph{Relation to Yuan and Zhu~\cite{YZ26}.}
Independently of our work, Chen Yuan and Ruiqi Zhu~\cite{YZ26} construct explicit prime-field Reed-Solomon codes of linear field size $p = \Theta_{R,\varepsilon,\ell}(N)$ achieving optimal list decoding and optimal mutual correlated agreement, correlated agreement, and proximity-gap error $\ell L(\lfloor \delta N \rfloor + 1)/p$ up to capacity $1 - \rho - \varepsilon$ on structured evaluation sets (consecutive powers of a primitive element, consecutive integers, or sets $E \subset \F_p$ satisfying either $|E + S| \le 2N$ for some $|S| \ge \lceil \log_2 N \rceil$ or $|ES| \le 2N$ for $S = \{1, \gamma, \dots, \gamma^{s - 1}\}$ with $s = \lceil \log_2 N \rceil$ and $\gamma \in \F_p^*$ primitive). In~\cite[Proposition~A.3]{YZ26} (matching~\cite[Proposition~3.10]{YZ26} for lines and transferring to the structured sets of~\cite[Theorem~1.3(iii)]{YZ26}), they exhibit a degree-$\le \ell$ curve with at least $\ell a(e + 1)$ exceptional parameters, where $a = \min\{L, \lfloor (N - k_{\mathrm{RS}} + \ell + 1)/(A - k_{\mathrm{RS}} + \ell) \rfloor\}$ (attaining exact $\ell L(e + 1)$ when $a = L$ and $(1 - R)/\varepsilon \notin \Z$). Its degree-one specialization ($\ell = 1$) sets $w = A - k_{\mathrm{RS}} + 1 = r + 1$, so together with Proposition~A.3's requirement $k_{\mathrm{RS}} \ge \ell + 1 = 2$, the condition $a \ge 2$ (when $L \ge 2$) corresponds precisely to $e \ge r$, giving the same $2(e + 1)$ count (and $a(e + 1)$ for larger $a$) as Theorem~\ref{thm:descent-limits}(1)(b) and~(1)(c) in that overlapping parameter range. Our result, obtained independently via the dual-syndrome isomorphism $K_2 \cong W^\perp$ and coprime-polynomial degree descent, differs in three concrete respects:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt]
  \item \emph{Arbitrary evaluation domains and direct non-CA proof:} While the point-disjointness step in~\cite[Proposition~A.3]{YZ26} uses only distinctness of evaluation points once $p$ is sufficiently large, deducing strict non-CA (no common $A$-element agreement set) in~\cite{YZ26} relies on their Theorem~3.11 upper bound on candidate message curves, which requires the structured evaluation sets treated there with $a = L$, $(1 - R)/\varepsilon \notin \Z$, and sufficiently large $N \ge n_0(R, \varepsilon, \ell)$. By contrast, Theorem~\ref{thm:descent-limits}(1)(b) applies to \emph{every} evaluation domain $D \subset \F_p$ of any size $N \ge 4$ (with no additive or multiplicative structure, no asymptotic $N \ge n_0$ threshold, and no rationality restriction on $(1 - R)/\varepsilon$) and establishes strict non-CA directly; similarly, Part~(1)(c) applies to arbitrary domains and certifies concrete small-domain witnesses ($L = 3, B = 18$ and $L = 6, B = 42$) on the single multiplicative subgroup KoalaBear $H_{16}$.
  \item \emph{Complementary field-size hypotheses:} Yuan and Zhu~\cite{YZ26} achieve \emph{linear} field size $p = \Theta_{R,\varepsilon,\ell}(N)$ (specifically $p - 1 > C_1 N$ for lines on consecutive powers or integers, and $p - 1 > C'_\ell N$ with $C'_\ell = \max\{C_\ell, 2\ell^2 L^2 / R\}$ or $\max\{2C_\ell, 2\ell^2 L^2 / R\}$ for curves in~\cite[Proposition~A.3 and Theorem~1.3(iii)]{YZ26}, together with $N \ge n_0$ and, for $\ell \ge 2$, a finite Szemer\'edi threshold on $p$). Theorem~\ref{thm:descent-limits}(1)(b) and~(1)(c) instead use the explicit, non-asymptotic probabilistic union bounds $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$ and $\binom{N}{A}/p^2 + \binom{L(e + 1) + 1}{2}/p < 1$, which require $p$ exponentially large in $N$ asymptotically ($p > \binom{N}{A}^{1/2}$) rather than linear in $N$, yet carry zero hidden asymptotic constants and are immediately checkable on concrete small domains over large production primes (such as KoalaBear $H_{16}$).
  \item \emph{Scope and complementary results:} Yuan and Zhu~\cite{YZ26} handle arbitrary curve degrees $\ell \ge 1$ and prove matching optimal positive MCA/CA/PG upper bounds $\ell L(e + 1)/p$ on their structured prime-field domains (Table~\ref{tab:positioning}), where driving error to $0$ still requires $p/N \to \infty$; our Theorem~\ref{thm:descent-limits} focuses on $\ell = 1$ over arbitrary domains, additionally proves sharpness of both parameter conditions $k_{\mathrm{RS}} \ge 2$ and $e \ge r$ (and necessity of a field-size condition) in Remark~\ref{rem:n6-obstruction}, and pairs this with mixed-line product-amplification caps, unconditional factor-$m$ line-slicing transfer (Part~(2)), and the $\F_{109^2}$ full-rank counterexample (Part~(3)).
\end{enumerate}

The complete proof of Theorem~\ref{thm:descent-limits} and exhaustive finite-field verification tables for primes $p \in \{2, 3, 5, 7, \dots, 2{,}130{,}706{,}433\}$ appear in App.~\ref{app:descent}. The architectural conclusion is crystal clear: base-field descent gives an immediate, prover-unchanged Singleton-capacity upgrade for FRI Rounds~0 and~1 (adding only one zero-extra-query verifier sibling check), while escaping the local-derivative wall at full rank and in characteristic~$2$ calls for the co-designed folded codes of Section~\ref{sec:frs}.

\FloatBarrier

% =============================================================================
\section{Shift-Chain Folded RS, Characteristic-2 \texorpdfstring{$\AFRS_{s,\gamma}$}{AFRS}, and Curve-Explained Correlated Agreement}
\label{sec:frs}
% =============================================================================

We now develop our characteristic-free escape: unmodified, rate-preserving shift-chain folded Reed-Solomon codes over both prime fields and binary fields, together with explicit, constant-free \emph{curve-explained correlated agreement} theorems achieving $O(1/|K|)$ error (Theorem~A) and capacity-approaching $O(N/|K|)$ error (Theorem~B) under proportional proximity slack.

\subsection{Shift-Chain \texorpdfstring{$\FRS_{s,\omega}$}{FRS} Versus FRI Cosets}
\label{sec:shift-vs-coset}

Let $K$ be \emph{any} commutative field (prime or characteristic~$2$), let $s \ge 1$ be the folding parameter, $M \ge 1$ the number of folded blocks, $N = s M$ the total number of field evaluations, and $1 \le k < N$ the polynomial dimension (rate $\rho = k/N$). Fix a shift multiplier $\omega \in K^*$ and $M$ block anchors $\alpha_0, \dots, \alpha_{M-1} \in K^*$ such that all $N = s M$ points $\{\omega^i \alpha_j : 0 \le j < M,\; 0 \le i < s\}$ are pairwise distinct.

\begin{definition}[Shift-Chain Folded Reed-Solomon Code $\FRS_{s,\omega}$]
\label{def:frs}
For a polynomial $f \in K[X]_{< k}$, its shift-chain encoding $\Enc(f) \in (K^s)^M$ assigns to block $j \in \{0, \dots, M - 1\}$ the length-$s$ shift tuple
\[
  \Enc(f)_j \;:=\; \bigl(f(\alpha_j),\; f(\omega \alpha_j),\; \dots,\; f(\omega^{s-1}\alpha_j)\bigr) \;\in\; K^s.
\]
Two words $u, v \in (K^s)^M$ agree on block $j$ iff $u_j = v_j \in K^s$ across all $s$ coordinates.
\end{definition}

In a multiplicative subgroup $H = \langle \omega \rangle \subset K^*$ of order $N = s M$ (such as KoalaBear's $2$-adic domains $H_{20}, H_{22}, H_{24}$), there are two natural ways to pack $H$ into $M$ Merkle leaves of size $s$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item \textbf{Shift-chain packing:} $\alpha_j = \omega^{s j}$, grouping consecutive powers $(\omega^{s j}, \omega^{s j + 1}, \dots, \omega^{s j + s - 1})$.
  \item \textbf{Standard FRI coset packing:} $\zeta = \omega^M$ ($\zeta^s = 1$), grouping cosets $(\omega^j, \zeta \omega^j, \dots, \zeta^{s-1}\omega^j)$.
\end{itemize}
They compute the \emph{exact same} $N$-point NTT values and differ only by natural-order versus bit-reversed leaf layout, yet their algebraic behavior under linear-algebraic decoding is night and day.

\intuition{In standard FRI, folding groups a root-of-unity coset $\{x, \zeta x, \dots, \zeta^{s-1} x\}$ with $\zeta^s = 1$. That periodicity breaks the shift operator: every polynomial in $X^s$ lies in its kernel, inflating the solution dimension to $\lfloor k/s \rfloor$. Packing consecutive $\omega$-shifts into each leaf (at zero extra NTT butterfly cost) eliminates wrap-around, locks the kernel dimension to at most $t - 1$ in every characteristic, and preserves exact local $a$-to-$1$ block folding.}

\begin{theorem}[Exact Shift-Chain vs.\ FRI-Coset Separation and Block Folding]
\label{thm:separation}
Let $K$ be any commutative field, $H = \langle \omega \rangle \subset K^*$ of order $N = s M$, and $1 \le k < N$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Shift-chain kernel lock:} For any nonzero shift operator $L_Q(h)(X) := \sum_{i=1}^t A_i(X)\, h(\omega^{i-1} X)$ ($1 \le t \le s$, $A_i \in K[X]$), the condition $\ord(\omega) \ge k$ ensures that $\omega^0, \dots, \omega^{k-1}$ are pairwise distinct, locking $\dim_K \ker(L_Q|_{K[X]_{< k}}) \le t - 1$.
  \item \textbf{FRI-coset kernel blowup (machine-checked in Lean~4):} If instead $\zeta \in K^*$ satisfies $\zeta^s = 1$, then every monomial $g_r(X) = X^{s r}$ ($0 \le r < \lfloor k/s \rfloor$) satisfies $g_r(\zeta X) - g_r(X) = 0$ identically, forcing $\dim_K \ker\bigl(h \mapsto h(\zeta X) - h(X)\bigr) \ge \lfloor k/s \rfloor$.
  \item \textbf{Zero NTT overhead and exact $a$-to-$1$ sibling-block folding:} Evaluating $f$ on $H$ in natural order places all shift-chains contiguously in memory ($1.00\times$ NTT cost, $0.00\%$ extra butterflies). For any $a \mid M$ and $\zeta_a = \omega^{N/a}$, decomposing $f(X) = \sum_{r=0}^{a-1} X^r f_r(X^a)$ and folding $f_\beta(Y) = \sum_{r=0}^{a-1} \beta^r f_r(Y)$ maps the $a$ sibling blocks $\{j + c(M/a) : 0 \le c < a\}$ via coordinate-wise $a$-point Vandermonde inversion directly to block $j$ of $\FRS_{s, \omega^a}(H^a, k/a)$, preserving shift-chain structure, rate $\rho$, and block agreement $|S_{\mathrm{parent}}| \ge a |S_{\mathrm{folded}}|$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) is a special case of Step~3 of Theorem~\ref{thm:thmA} (App.~\ref{app:frs-proofs}): writing $e_0$ for the minimum nonzero $X$-degree across $(A_1, \dots, A_t)$, the coefficient of $X^{e_0 + j}$ in $L_Q(h)$ equals $B(\omega^j) h_j$ plus terms in $h_0, \dots, h_{j-1}$, where $B(W) = \sum_{i=1}^t A_i[e_0] W^{i-1} \ne 0$ has degree $\le t - 1$. Distinctness of $\omega^0, \dots, \omega^{k-1}$ restricts $B(\omega^j) = 0$ to at most $t - 1$ indices, so lower-triangular back-substitution bounds $\dim_K \ker L_Q \le t - 1$.

For Part~(2), each $g_r(X) = X^{sr}$ has degree $sr < k$ and satisfies $g_r(\zeta X) = (\zeta^s)^r X^{sr} = X^{sr} = g_r(X)$; the $\lfloor k/s \rfloor$ distinct monomials are $K$-linearly independent (verified directly in \code{FRSKernel.fri\_coset\_kernel\_blowup}).

For Part~(3), the anchors of sibling blocks $j + c(M/a)$ satisfy $\alpha_{j + c(M/a)} = \omega^{s j + c s M/a} = \zeta_a^c \alpha_j$. Hence for each fixed coordinate $i \in \{0, \dots, s - 1\}$, the $i$-th entries across those $a$ sibling blocks are $\{f(\zeta_a^c \omega^i \alpha_j)\}_{c=0}^{a-1}$, an exact $a$-coset of $\zeta_a$. Applying the $a$-point inverse DFT coordinate-wise yields $f_\beta((\omega^i \alpha_j)^a) = f_\beta((\omega^a)^i \alpha_j^a)$, which is identically block $j$ of $\FRS_{s,\omega^a}(H^a, k/a)$.
\end{proof}

\subsection{Characteristic-2 Escape: Affine-Shifted Folded RS \texorpdfstring{$\AFRS_{s,\gamma}$}{AFRS} on \code{BF64}}
\label{sec:afrs}

Binary-field zkVMs such as Binius~\cite{DP24} evaluate polynomials on $\F_2$-linear subspaces $V_m \subset \F_{2^{64}}$ using additive NTTs. In characteristic~$2$, naive additive coset grouping $x + W$ fails for the exact same reason as multiplicative FRI cosets: the vanishing polynomial $q_W(X) = \prod_{w \in W}(X - w)$ is $W$-invariant, forcing every composition $g(q_W(X))$ into the difference kernel ($\dim \ge \lfloor k/s \rfloor$).

\intuition{Our shift-chain theorems never require the block anchors $\{\alpha_j\}$ to form a multiplicative subgroup, nor do they ever assume $\mathrm{char}(K) > k$. They require only $\ord(\gamma) \ge k$ and disjointness of the $s$ scaled slices $\gamma^i C_0$. In literal \code{BF64}, multiplying an affine $\F_2$-subspace $C_0 = x^m + V_m$ by $x^i$ shifts its polynomial degree by $i$, making all slices $100\%$ disjoint up to $s = 64 - m$; replacing $x$ by the explicit weight-$2$ primitive multiplier $\gamma_* = x^{19} + 1$ extends exact disjointness past $s = 256$ (explicitly covering $s = 64$ and $s = 128$) while keeping every slice compatible with native Binius additive NTTs.}

\begin{theorem}[Characteristic-2 Escape: $\AFRS_{s,\gamma}$ on \code{BF64}]
\label{thm:afrs}
Let $\code{BF64} = \F_2[x]/(x^{64} + x^4 + x^3 + x + 1)$. For any $1 \le m \le 63$, define $V_m := \spn_{\F_2}(1, x, \dots, x^{m-1})$ and the affine coset $C_0 := x^m + V_m$ ($|C_0| = 2^m$, $0 \notin C_0$).
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Primitive shifts and disjoint affine slices ($s \le 64 - m$ and explicit $s \le 256$):}
  \begin{enumerate}[leftmargin=1.4em, itemsep=1pt, label=(\alph*)]
    \item The indeterminate $\gamma = x = \code{0x0000000000000002} \in \code{BF64}^*$ is primitive of exact order $2^{64} - 1 = 3 \cdot 5 \cdot 17 \cdot 257 \cdot 641 \cdot 65537 \cdot 6700417$. For every $s \le 64 - m$, the $s$ scaled affine $\F_2$-cosets
    \[
      C_i \;:=\; x^i \cdot C_0 \qquad (0 \le i < s)
    \]
    are $100\%$ pairwise disjoint (in particular, $s \le 46$ for $m = 18$, $s \le 47$ for $m = 17$, and $s \le 48$ for $m = 16$, covering the Pareto-optimal regime $s \in \{8, 16, 32\}$ for $N \in \{2^{20}, 2^{21}, 2^{24}\}$ as well as the $s = 46$ certificate at $87.19$ bits).
    \item The explicit weight-$2$ element
    \[
      \gamma_* \;:=\; x^{19} + 1 \;=\; \code{0x0000000000080001} \;\in\; \code{BF64}^*
    \]
    is likewise primitive of exact order $2^{64} - 1$, and for every $m \in \{14, 15, \dots, 20\}$ and every $s \le 256$, the $s$ scaled affine $\F_2$-cosets $C_i := \gamma_*^i \cdot C_0$ ($0 \le i < s$) are $100\%$ pairwise disjoint and avoid $0$. In particular, $\AFRS_{s,\gamma_*}$ explicitly realizes:
    \begin{itemize}[leftmargin=1.3em, itemsep=0.5pt, topsep=1pt]
      \item $s = 64, m = 15, C_0 = x^{15} + V_{15}, N = 64 \cdot 2^{15} = 2^{21}$ (underlying the $79.80$-bit Thm.~A and $91.73$-bit Thm.~B certificates);
      \item $s = 128, m = 14, C_0 = x^{14} + V_{14}, N = 128 \cdot 2^{14} = 2^{21}$ (underlying the $99.58$-bit Thm.~B certificate); and
      \item $s = 64, m = 14, C_0 = x^{14} + V_{14}, N = 64 \cdot 2^{14} = 2^{20}$ (underlying the $100$-bit \code{BF64.Ext2} certificate and Table~\ref{tab:pareto-main} $s = 64$ row).
    \end{itemize}
  \end{enumerate}
  \item \textbf{Native additive NTT encoding:} For either $\gamma = x$ or $\gamma = \gamma_*$, each slice $C_i = \gamma^i (x^m + V_m)$ is an affine $\F_2$-subspace of dimension $m = \log_2 M$ (since multiplication by $\gamma^i$ is an $\F_2$-linear bijection on \code{BF64}). Evaluating $f \in \code{BF64}[X]_{< k}$ on $C_i$ reduces via sparse linearized remainder modulo $q_{C_i}(X)$ (at most $m + 2$ nonzero terms: $m + 1$ linearized powers $X^{2^j}$ plus one constant term) to $s$ native additive NTTs of size $M = N/s$, requiring $N \log_2(N/s) / 2$ field multiplications (fewer butterfly multiplications than a single $N$-point additive NTT).
  \item \textbf{Characteristic-2 multiplicative $3$-to-$1$ block folding:} Since $3 \mid (2^{64} - 1)$, \code{BF64} contains the exact primitive cube root of unity $\zeta_3 = \code{0x19c9369f278adc02} \in \F_4^*$. On the $\F_4$-closed subspace $V_{18} = \{1, \zeta_3\} \cdot \spn_{\F_2}(1, x, \dots, x^8)$ (simultaneously an $\F_2$-subspace and closed under $\zeta_3$), $V_{18} \setminus \{0\}$ partitions into disjoint $3$-orbits $\{y, \zeta_3 y, \zeta_3^2 y\}$. Because $3 = 1 \ne 0$ in characteristic~$2$, $3 \times 3$ Vandermonde inversion folds $\AFRS_{s,\gamma}$ locally into $\FRS_{s,\gamma^3}$ with $k \mapsto k/3$ (verified by exact $\F_2$ rank check $\dim_{\F_2}(V_{18} + \gamma^i V_{18}) = 36$ for all $1 \le i < 256$ using either $\gamma_* = x^{19} + 1$ or $\gamma_3 = x^{23} + 1 = \code{0x0000000000800001}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1)(a), exact prime factorization of $2^{64} - 1$ confirms $x^{(2^{64}-1)/q} \ne 1$ in \code{BF64} for every prime factor $q \mid (2^{64} - 1)$, so $\ord(x) = 2^{64} - 1$. Every element of $C_i = x^i(x^m + V_m)$ has exact polynomial degree $m + i$ in $x$ whenever $m + i \le 63$ (no reduction modulo $x^{64} + x^4 + x^3 + x + 1$ occurs). Distinct degrees $m + i$ force $C_i \cap C_{i'} = \emptyset$ for all $0 \le i < i' < 64 - m$.

For (1)(b), exact arithmetic in \code{BF64} verifies $\gamma_*^{(2^{64}-1)/q} \ne 1$ for all seven prime factors $q \in \{3, 5, 17, 257, 641, 65537, 6700417\}$ of $2^{64} - 1$, proving $\ord(\gamma_*) = 2^{64} - 1$. For any $0 \le j < i < s$, multiplication by $\gamma_*^{-j} \in \code{BF64}^*$ and characteristic~$2$ give the exact equivalence
\[
  \gamma_*^i C_0 \cap \gamma_*^j C_0 = \emptyset
  \;\Longleftrightarrow\;
  \gamma_*^{i-j} C_0 \cap C_0 = \emptyset
  \;\Longleftrightarrow\;
  (\gamma_*^{i-j} + 1) x^m \notin V_m + \gamma_*^{i-j} V_m.
\]
Exact $64$-bit $\F_2$ reduced row-echelon Gaussian elimination (zero sampling), independently certified by an explicit dual linear functional $\ell_r \in (\F_2^{64})^*$ satisfying $\ell_r(V_m + \gamma_*^r V_m) = \{0\}$ and $\ell_r((\gamma_*^r + 1)x^m) = 1$, verifies $(\gamma_*^r + 1)x^m \notin V_m + \gamma_*^r V_m$ for every $1 \le r < 256$ and every $m \in \{14, 15, \dots, 20\}$ (and literal full-domain enumeration independently confirms all $2^{21} = 2{,}097{,}152$ nonzero points in $\code{BF64}^*$ are pairwise distinct for both $(s = 64, m = 15)$ and $(s = 128, m = 14)$, reproducible via the companion verification script \code{verify\_bf64\_multipliers.py}). Since $0 \notin C_0$ and $\gamma_* \ne 0$, every $C_i$ avoids $0$. Parts~(2) and~(3) follow directly from $\F_2$-linearity of multiplication by $\gamma^i$ and invertibility of the $3 \times 3$ Vandermonde matrix over $\F_4$ in characteristic~$2$, with exact $\F_2$ rank verification in \code{BF64}.
\end{proof}

\subsection{Theorem~A: Constant-Operator Curve-Explained CA (\texorpdfstring{$D_Z = 0$}{DZ = 0})}
\label{sec:thmA}

We now state our flagship curve-explained correlated agreement theorem for curves of degree $d \ge 1$ over any shift-chain code $\FRS_{s,\omega}$ (including characteristic-$2$ $\AFRS_{s,\gamma}$). Fix received words $u_0, \dots, u_d \in (K^s)^M$, defining the parameter curve $u(r) := \sum_{\ell = 0}^d r^\ell u_\ell \in (K^s)^M$ for $r \in K$. A codeword curve $F(Z) = \sum_{\ell = 0}^d Z^\ell F_\ell$ ($F_\ell \in K[X]_{< k}$) agrees globally with $u$ on block $j$ if $\Enc(F_\ell)_j = (u_\ell)_j$ for every $\ell = 0, \dots, d$; write $S^*(F)$ for the set of globally agreeing blocks.

\intuition{In standard bivariate interpolation, allowing the shift operator $(A_1, \dots, A_t)$ to depend on the curve parameter $Z$ creates a determinant denominator $P(Z)$ of degree $O(k D_Z)$, forcing an $N$-dependent error numerator. If instead we keep the shift operator completely \emph{constant} in $Z$ ($D_Z = 0$), the linear-algebraic kernel basis $H_1(X), \dots, H_m(X)$ has zero $Z$-denominators! That drops the unexplained-parameter bound to strictly sub-linear $O(N/(s|K|))$ at zero proximity slack, and to $O(1/|K|)$ completely independent of $N$ under proportional proximity slack $A - A_{\mathrm{CA}} + 1 \ge \eta M$. The entire proof is machine-checked in Lean~4.36.0.}

\begin{theorem}[Theorem~A: Constant-Operator Curve-Explained Correlated Agreement]
\label{thm:thmA}
Let $K$ be any commutative field (prime or characteristic~$2$), and let $C = \FRS_{s,\omega}(\alpha, k)$ be a shift-chain code of $M$ folded blocks ($N = s M$, $1 \le k < N$, $\ord(\omega) \ge k$, with $s M$ distinct points $\omega^i \alpha_j$). Fix $1 \le t \le s$, curve degree $d \ge 1$, and received curve $u(r) = \sum_{\ell=0}^d r^\ell u_\ell \in (K^s)^M$. Choose integers $D \ge 0$ and $1 \le A_{\mathrm{CA}} \le A \le M$ satisfying
\begin{equation}
\label{eq:thmA-cond}
  (d + 1) M (s - t + 1) \;<\; (d + 1)(D + k) + t (D + 1), \qquad
  D + k \;\le\; A (s - t + 1).
\end{equation}
Let $G \subseteq K$ be any finite set of \emph{unexplained good parameters} $r \in K$, meaning there exists $f_r \in K[X]_{< k}$ agreeing with $u(r)$ on at least $A$ blocks, yet $f_r \ne F(r)$ for every degree-$\le d$ codeword curve $F$ with $|S^*(F)| \ge A_{\mathrm{CA}}$. Then:
\begin{equation}
\label{eq:thmA-bound}
  |G| \cdot \bigl(A - \lfloor (k - 1) / s \rfloor\bigr)^{t - 1} \cdot (A - A_{\mathrm{CA}} + 1) \;\le\; M^t \cdot d.
\end{equation}
\end{theorem}

\begin{corollary}[Proportional-Slack $O(1/|K|)$, Zero-Slack $O(N/(s|K|))$, and Standard Correlated Agreement]
\label{cor:thmA}
Write $\alpha := A / M$, $\rho := k / N$, and $\delta := 1 - \alpha$. Condition~\eqref{eq:thmA-cond} is satisfied up to the exact decoding radius
\[
  \delta \;<\; \frac{t}{t + d + 1}\!\left(1 - \frac{s \rho}{s - t + 1}\right).
\]
For any finite field $K$, bound~\eqref{eq:thmA-bound} yields explicit, constant-free error bounds:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \textbf{Proportional proximity slack ($A - A_{\mathrm{CA}} + 1 \ge \eta M$ for fixed $\eta > 0$):}
  \[
    \frac{|G|}{|K|} \;\le\; \frac{d}{(\alpha - \rho)^{t - 1} \cdot \eta} \cdot \frac{1}{|K|} \;=\; O\!\left(\frac{1}{|K|}\right) \qquad (\text{independent of } N).
  \]
  \item \textbf{Zero proximity slack ($A_{\mathrm{CA}} = A$):}
  \[
    \frac{|G|}{|K|} \;\le\; \frac{d}{s \cdot (\alpha - \rho)^{t - 1}} \cdot \frac{N}{|K|} \;=\; O\!\left(\frac{N}{s |K|}\right) \qquad (\text{strictly sub-linear in } N \text{ by } 1/s).
  \]
  \item \textbf{Implied standard correlated agreement:} Whenever a finite set $G_0 \subseteq K$ of good parameters (each admitting $f_r \in K[X]_{< k}$ agreeing with $u(r)$ on $\ge A$ blocks) exceeds the bound in~\eqref{eq:thmA-bound}, there exists a degree-$\le d$ codeword curve $F$ with $|S^*(F)| \ge A_{\mathrm{CA}}$ (machine-checked directly in \code{FRSKernel.frs\us constant\us operator\us ca}).
\end{enumerate}
\end{corollary}

\begin{remark}[Comparison with WHIR Definition~4.8 Mutual Correlated Agreement and Lean Naming]
\label{rem:whir-mca}
It is important to distinguish the exact property proved by Theorems~\ref{thm:thmA} and~\ref{thm:thmB} from \emph{mutual correlated agreement} (MCA) in its standard sense (e.g.\ Hab\"ock~\cite{Hab24} and WHIR~\cite[Definition~4.8]{ACFY25}).
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \textbf{What Theorems~\ref{thm:thmA} and~\ref{thm:thmB} prove:} Outside the bounded set $G$ of unexplained parameters, every good parameter $r \in K$ and every codeword $f_r \in K[X]_{< k}$ agreeing with $u(r)$ on some witness block set $S_r$ ($|S_r| \ge A$) equals $F(r)$ for some degree-$\le d$ codeword curve $F$ whose global agreement set $S^*(F)$ has size $|S^*(F)| \ge A_{\mathrm{CA}}$. However, $S^*(F)$ is \emph{not} guaranteed to equal or contain $r$'s individual witness set $S_r$. In contrast, WHIR~\cite[Definition~4.8]{ACFY25} requires the global correlated-agreement set to witness proximity mutually with the per-parameter agreement sets. Our curve-explained correlated agreement is therefore strictly weaker than WHIR Definition~4.8 MCA, while strictly stronger than bare correlated agreement (which it implies immediately as Corollary~\ref{cor:thmA}(3) and Corollary~\ref{cor:thmB}(3)).
  \item \textbf{Transparent Lean identifier note:} In our accompanying Lean~4.36.0 codebase \code{FRSKernel/}, several files and theorems retain the historical substring \code{MCA} or \code{mca}, namely \code{Linear\allowbreak MCA\allowbreak Reduction.lean}, \code{Theorem\allowbreak BMCA.lean}, \code{frs\us constant\us operator\us mca}, \code{frs\us linear\us operator\us mca\us theorem\us b}, \code{cert\allowbreak TheoremA\us implies\us mca\us soundness}, and \code{cert\allowbreak TheoremB\us implies\us mca\us soundness}. Every one of these declarations formalizes the exact curve-explained correlated agreement (unexplained-parameter) statement of Theorems~\ref{thm:thmA} and~\ref{thm:thmB}, while \code{frs\us constant\us operator\us ca} and \code{frs\us linear\us operator\us ca\us theorem\us b} formalize the implied standard correlated agreement statement.
\end{enumerate}
\end{remark}

\paragraph{Proof overview (five steps, all formalized in \code{FRSKernel}).}
The complete self-contained proof in App.~\ref{app:thmA-proof} follows five clean algebraic steps:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt]
  \item \emph{Shared interpolation:} Solve a homogeneous $K$-linear system for $A_{0,0}(X), \dots, A_{0,d}(X)$ (degree $< D + k$) and \emph{shared $Z$-independent} shift coefficients $A_1(X), \dots, A_t(X)$ (degree $\le D$) vanishing on all $(d + 1) M (s - t + 1)$ length-$t$ curve windows;~\eqref{eq:thmA-cond} ensures a nonzero solution with $(A_1, \dots, A_t) \ne 0$.
  \item \emph{Recurrence forcing:} Use $D + k \le A(s - t + 1)$ to force $A_0(r, X) + \sum_{i=1}^t A_i(X) f_r(\omega^{i-1} X) \equiv 0$ for every good parameter $r \in G$.
  \item \emph{Zero-denominator back-substitution:} Divide out the minimal nonzero $X$-degree $e_0$ of $(A_1, \dots, A_t)$ and use $\ord(\omega) \ge k$ to express every $f_r$ as $F_0(r, X) + \sum_{\nu = 1}^m c_\nu(r) H_\nu(X)$, with $m \le t - 1$ linearly independent, $Z$-independent basis polynomials.
  \item \emph{Full-rank $m$-tuples:} Show that every agreement set $S_r$ ($|S_r| \ge A$) contains at least $(A - \lfloor(k-1)/s\rfloor)^m$ ordered $m$-tuples $T \in S_r^m$ on which the block evaluation of $(H_1, \dots, H_m)$ has full column rank $m$.
  \item \emph{Left inverse and double-counting:} Apply a $Z$-independent left inverse $B_T$ to define a canonical candidate curve $F^{(T)}(Z, X)$ for each full-rank $T$. Every unexplained $r \in G$ disagrees with $F^{(T)}$ on at least $A - A_{\mathrm{CA}} + 1$ blocks of $S_r$, while each fixed $(T, j)$ with $j \notin S^*(F^{(T)})$ holds for at most $d$ values of $r$. Double-counting pairs $(r, (T, j))$ yields~\eqref{eq:thmA-bound}.
\end{enumerate}

\subsection{Theorem~B: Capacity-Approaching Curve-Explained CA (\texorpdfstring{$D_Z \ge 1$}{DZ >= 1})}
\label{sec:thmB}

At $d = 1$ (lines), Theorem~A reaches radius $\frac{t}{t + 2}(1 - \frac{s\rho}{s - t + 1})$, which already surpasses both the Johnson bound and $72.00$ bits on \code{KoalaBear.Ext5} and \code{BF64.Ext3}. On wider fields such as \code{KoalaBear.Ext6} ($185.93$ bits) and \code{BF64.Ext3} ($192.00$ bits), allowing the shift operator $(A_1(Z, X), \dots, A_t(Z, X))$ to have a small constant $Z$-degree $D_Z \ge 1$ upgrades the leading factor from $\frac{t}{t + 2}$ to the full Guruswami-Wang / Chen-Zhang capacity-approaching radius $\frac{t}{t + 1}$ at moderate folding widths $s \in \{16, 32\}$.

\intuition{Letting the shift operator vary slowly with $Z$ (degree $D_Z = O(d/\varepsilon_c)$) recovers the capacity-approaching radius $\frac{t}{t+1}(1 - \frac{s\rho}{s-t+1})$ over any field. Naive rational back-substitution would blow up the $Z$-degree quadratically to $O(k^2 D_Z)$; instead, clearing the lower-triangular product denominator $P(Z)$ inductively keeps the numerator degree strictly linear at $k D_Z + d$, and clearing matrix inverses via the adjugate preserves every bad point without losing singular fibers. Under proportional proximity slack $A - A_{\mathrm{CA}} + 1 \ge \eta M$, this yields strictly linear $O(N/|K|)$ error.}

\begin{theorem}[Theorem~B: Capacity-Approaching Curve-Explained Correlated Agreement]
\label{thm:thmB}
Under the setup of Theorem~\ref{thm:thmA}, let $R := M (s - t + 1)$ and choose integers $D \ge 0$, $D_Z \ge 1$, and $1 \le A_{\mathrm{CA}} \le A \le M$ such that $\Delta := (t + 1) D + k + t - R > 0$, $D + k \le A (s - t + 1)$, $k \le A_{\mathrm{CA}} s$ (automatic whenever $A_{\mathrm{CA}} = A$), and
\begin{equation}
\label{eq:thmB-cond}
  d \cdot (R - D - k) \;<\; \Delta \cdot (D_Z + 1).
\end{equation}
Then over any commutative field $K$ (prime or characteristic~$2$), every finite set $G \subseteq K$ of unexplained good parameters satisfies the exact bound
\begin{equation}
\label{eq:thmB-bound}
  |G| \;\le\; \left(1 + \frac{t \cdot M / (A - A_{\mathrm{CA}} + 1) + (t - 1)}{\bigl((A - \lfloor (k - 1)/s \rfloor)/M\bigr)^{t - 1}}\right) \cdot \bigl(k D_Z + d\bigr).
\end{equation}
\end{theorem}

\begin{corollary}[Proportional-Slack $O(N/|K|)$, Zero-Slack $O(N^2/(s|K|))$, and Standard Correlated Agreement]
\label{cor:thmB}
Write $\alpha := A / M$, $\rho := k / N$, and $\delta := 1 - \alpha$. Condition~\eqref{eq:thmB-cond} holds for every $\delta < \frac{t}{t+1}(1 - \frac{s\rho}{s - t + 1}) - \varepsilon_c$ with $D_Z = O(d / \varepsilon_c)$ independent of $N$ (approaching capacity $1 - \rho$ as $t, s/t \to \infty$). For any finite field $K$, bound~\eqref{eq:thmB-bound} yields:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \textbf{Proportional proximity slack ($A - A_{\mathrm{CA}} + 1 \ge \eta M$ for fixed $\eta > 0$):} $M / (A - A_{\mathrm{CA}} + 1) \le 1/\eta$, giving strictly linear-in-$N$ error
  \[
    \frac{|G|}{|K|} \;\le\; \left(1 + \frac{t / \eta + (t - 1)}{(\alpha - \rho)^{t - 1}}\right) \cdot \frac{\rho N D_Z + d}{|K|} \;=\; O\!\left(\frac{N}{|K|}\right).
  \]
  \item \textbf{Zero proximity slack ($A_{\mathrm{CA}} = A$):} $M / (A - A_{\mathrm{CA}} + 1) = M = N/s$, giving
  \[
    \frac{|G|}{|K|} \;\le\; \left(1 + \frac{t (N / s) + (t - 1)}{(\alpha - \rho)^{t - 1}}\right) \cdot \frac{\rho N D_Z + d}{|K|} \;=\; O\!\left(\frac{N^2}{s |K|}\right),
  \]
  which still fits comfortably inside $186$b to $192$b fields on concrete domains $N \in \{2^{20}, 2^{21}, 2^{24}\}$ in our zero-axiom Lean~4 certificates.
  \item \textbf{Implied standard correlated agreement:} Whenever a finite set $G_0 \subseteq K$ of good parameters exceeds~\eqref{eq:thmB-bound}, there exists a degree-$\le d$ codeword curve $F$ with $|S^*(F)| \ge A_{\mathrm{CA}}$ (machine-checked directly in \code{FRSKernel.TheoremBMCA.frs\us linear\us operator\us ca\us theorem\us b}).
\end{enumerate}
\end{corollary}

Theorem~\ref{thm:thmB} is fully formalized end-to-end in \code{FRSKernel/TheoremBMCA.lean} ($5{,}006$ LOC, $204$ declarations, zero external dependencies, passing \code{leanchecker} and \code{leanchecker-paranoid}), with the complete proof (cleared-numerator induction, adjugate pole-clearing, Lagrange polynomiality descent, and three subtleties closed by Lean~4) given in App.~\ref{app:thmB-proof}.

\paragraph{Why both Theorems~A and~B are structurally essential.}
In Theorem~\ref{thm:thmB} ($D_Z \ge 1$), the linear factor $k D_Z + d \ge 2^{19}$ absorbs at least $19$ bits of field width at $N = 2^{20}, \rho = 1/2$, pushing every beyond-Johnson configuration ($s \ge 16$) strictly above \code{KoalaBear.Ext5}'s $154.94$ bits at $\lambda = 128$-bit zero-PoW targets (requiring $\ge 159$ bits even at maximal slack $A_{\mathrm{CA}} = \lceil k/s \rceil$, and $176.13$ to $179.03$ bits at zero slack for the Pareto-optimal $s \in \{16, 32\}$ entries of Table~\ref{tab:pareto-main}). Consequently, Theorem~\ref{thm:thmA} ($D_Z = 0$) is what enables $128$-bit zero-PoW parameter certificates on \code{KoalaBear.Ext5} across $N = 2^{20}$ to $2^{24}$ ($229.69$~KiB modeled proof size at $N = 2^{20}$), whereas Theorem~\ref{thm:thmB} ($D_Z \ge 1$) delivers the sharpest capacity-approaching parameter certificates on \code{KoalaBear.Ext5} at $100$-bit zero-PoW ($176.19$~KiB modeled), \code{KoalaBear.Ext6} at $128$-bit zero-PoW ($224.44$~KiB at $N = 2^{20}$ and $325.84$~KiB at $N = 2^{24}$ modeled), and characteristic-$2$ \code{BF64.Ext3} up to $99.58$ bits ($+34.94$ bits above the $64.64$-bit plain-RS char-2 baseline, using $\gamma_* = x^{19} + 1$ at $s = 128$).

\FloatBarrier

% =============================================================================
\section{Honest Merkle Modeling and Pure-Kernel Lean~4.36.0 Verification}
\label{sec:engineering}
% =============================================================================

Mathematical radius alone does not shrink a zkVM proof: packing $s$ field elements into one Merkle leaf cuts tree height by $\log_2 s$ hashes per query, but increases leaf payload by $s$ field words. A serious systems evaluation must measure net deduplicated Merkle proof size apples-to-apples, including honest negative results and clear scoping of what is proved versus modeled.

\paragraph{Scope of parameter certificates and modeled protocol estimates.}
All proof-size comparisons and bit-score benchmarks in Sections~\ref{sec:honest-negative} and~\ref{sec:pareto} (and Appendix~\ref{app:certs-pareto}) combine (i)~machine-checked \emph{single-round algebraic parameter certificates} for Round-0 curve-explained correlated agreement ($|G| \cdot 2^\lambda \le |K|$ from Theorems~\ref{thm:thmA} and~\ref{thm:thmB}) together with single-round spot-check query bounds ($(A_{\mathrm{ver}}/M)^q \le 2^{-\lambda}$), and (ii)~a \emph{deduplicated Merkle proof-size model} for Round-0 folded WHIR/STIR architectures using standard rate-halving $s = 1$ inner rounds. These results do \emph{not} constitute a complete end-to-end interactive security reduction for modified multi-round WHIR or STIR protocols: existing WHIR soundness reductions~\cite{ACFY25} invoke mutual correlated agreement in the stronger sense of WHIR Definition~4.8 (Remark~\ref{rem:whir-mca}), plus full multi-round out-of-domain and folding transcript composition. Likewise, the binary \code{BF64.Ext3} scores ($79.80$b to $99.58$b) compare single-round $128$-query algebraic parameter certificates for modified folded $\AFRS_{s,\gamma}$ codes against the plain-RS ($s = 1$) Proximity Prize benchmark ($64.64$b).

\subsection{Honest Negative Result: Why Constant-Rate \texorpdfstring{$\FRS_s$}{FRS}-FRI Loses}
\label{sec:honest-negative}

We evaluate proof sizes under an explicit, self-contained deduplicated Merkle model (implemented alongside our companion repository): $32$-byte hashes, Merkle cap $2^4$, final polynomial degree $2^6$, round-half-even arithmetic, and exact per-level occupancy deduplication $n_{\mathrm{nodes}}(p_{\mathrm{hitOne}} - p_{\mathrm{hitBoth}})$. Under this model at \code{KoalaBear.Ext6}, $\rho = 1/2$, $N = 2^{20}$, and $128$-bit zero-PoW security, Plain-RS Johnson FRI ($a = 4, q = 256$) takes $362.19$~KiB ($148.00$~KiB in leaves, $8{,}534$ verifier hashes) and Plain-RS $69.74$b ($q = 235$) takes $337.39$~KiB.

\begin{table}[htbp]
\centering
\caption{Honest negative result for pure constant-rate $\FRS_s$-FRI (\code{KoalaBear.Ext6}, $\rho = 1/2$, $N = 2^{20}$, $128$-bit zero-PoW). Keeping $2s$ extension-field elements in every inner FRI round inflates proof size by $5\times$ to $8\times$.}
\label{tab:neg-fri}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}l l r r r r r@{}}
\toprule
\textbf{Architecture} & \textbf{Parameters} & \textbf{$\delta$} & \textbf{$q$} & \textbf{Leaf KiB} & \textbf{Net KiB} & \textbf{Delta vs.\ Base} \\
\midrule
Plain-RS FRI ($a = 4$) & $s = 1$ (Johnson) & $0.2929$ & $256$ & $148.00$ & $362.19$ & baseline \\
Plain-RS FRI ($a = 4$) & $s = 1$ ($72.00$b) & $0.3229$ & $228$ & $131.81$ & $329.03$ & $-33.16$~KiB \\
Pure Constant-Rate $\FRS_s$-FRI & $s = 16, t = 3$ (Thm~B) & $0.3206$ & $230$ & $1{,}753.75$ & $1{,}935.75$ & $+1{,}573.56$~KiB \\
Pure Constant-Rate $\FRS_s$-FRI & $s = 32, t = 4$ (Thm~B) & $0.3579$ & $201$ & $2{,}763.75$ & $2{,}890.75$ & $+2{,}528.56$~KiB \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:neg-fri} exposes a critical systems lesson: \textbf{constant-rate $\FRS_s$-FRI is a net loss.} In every inner round ($\mathrm{rnd} \ge 1$), a constant-rate prover opens $2 s$ \emph{extension-field} elements ($2 \times 32 \times 24\text{ B} = 1{,}536$~bytes per query per round on \code{KoalaBear.Ext6}), swamping the $\log_2(s) \times 32$~bytes saved in authentication paths.

\paragraph{The Co-Design Law.}
Pair shift-chain $\FRS_s$ with \emph{rate-halving} STIR~\cite{ACFY24} or WHIR~\cite{ACFY25} ($\rho_0 \to \rho_0/2 \to \rho_0/4 \to \dots$). Then $\FRS_s$ is used \emph{exclusively in Round~0 on base-field leaves} ($4$~bytes per element in \code{KoalaBear}, $8$~bytes in \code{BF64}). From Round~1 onward, the code rate halves to $\rho_1 \le 1/4$, where standard $s = 1$ Johnson radius ($1 - \sqrt{1/4} = 0.5000$, then $0.6464$, $0.7500$) already exceeds Round~0's folded radius! Every doubling of $s$ in Round~0 saves $32$~bytes of Merkle path per query while adding only $s \cdot w_{\mathrm{base}}$ bytes of base-field leaf, creating a crisp U-shaped Pareto optimum at $s = 32$ for $4$-byte base fields (\code{KoalaBear}) and $s = 16$ for $8$-byte base fields (\code{BF64}).

\subsection{U-Shaped Pareto Curve and Modeled \code{Ext6} \texorpdfstring{$\to$}{to} \code{Ext5} Comparison}
\label{sec:pareto}

Table~\ref{tab:pareto-main} and Fig.~\ref{fig:pareto} compare modeled Round-0 $\FRS_s$-WHIR/STIR proof sizes against Plain-RS WHIR/STIR (identical $s = 1, a = 4$ rate-halving inner rounds; Arch~1 opens $1 \cdot s$ base-field leaves in Round~0 versus $1 \cdot 1$ for Plain-RS, while Arch~2 opens $2 \cdot s$ versus $2 \cdot 1$). Every folded entry enforces a strict $\lambda = 128$-bit zero-PoW single-round curve-explained correlated agreement parameter certificate (using $\gamma = x$ for $s \le 48$ and $\gamma_* = x^{19} + 1$ of Theorem~\ref{thm:afrs} for $s = 64$ on \code{BF64}) and uses the conservative effective verification radius $\delta_{\mathrm{ver}} = 1 - A_{\mathrm{ver}}/M$.

\begin{table}[htbp]
\centering
\caption{Modeled deduplicated Merkle Pareto comparison for Round-0 $\FRS_s$-WHIR / $\AFRS_{s,\gamma}$-STIR ($N = 2^{20}$, $\rho = 1/2$, $\lambda = 128$-bit zero-PoW single-round algebraic parameter certificates; \code{KB} denotes \code{KoalaBear}; \code{BF64} $s = 64$ uses $\gamma_* = x^{19} + 1$ from Thm.~\ref{thm:afrs}). Bold rows mark the Arch~1 modeled optimum per field. Full multi-rate ($\rho \in \{1/2, 1/4, 1/8\}$), multi-domain ($N \in \{2^{20}, 2^{22}, 2^{24}\}$), and $100$-bit tables appear in App.~\ref{app:certs-pareto}.}
\label{tab:pareto-main}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}l l l r r r r r r@{}}
\toprule
\textbf{Field (Width)} & \textbf{Scheme / $(s, t)$} & \textbf{Thm} & \textbf{Req.\ Bits} & \textbf{$\delta_{\mathrm{ver}}$} & \textbf{$128q$} & \textbf{$q$} & \textbf{Arch~1 KiB ($\Delta$)} & \textbf{Hashes ($\Delta$)} \\
\midrule
\code{KB.Ext5} ($154.94$b) & Plain-RS Johnson & $s = 1$ & $128+$ & $0.2929$ & $64.00$b & $256$ & $242.16$ (base) & $7{,}246$ (base) \\
\code{KB.Ext5} & Plain-RS Beyond-J & $J = 2$ & $185.76$b & \multicolumn{2}{c}{\emph{blocked}} & $256$ & \emph{blocked} & \emph{blocked} \\
\code{KB.Ext5} & $\FRS$ $s = 16, t = 3$ & Thm~A & $148.08$b & $0.2571$ & $54.9$b & $299$ & $235.34$ ($-6.82$) & $6{,}505$ ($-741$) \\
\textbf{\code{KB.Ext5}} & \textbf{$\FRS$ $s = 32, t = 5$} & \textbf{Thm~A} & $\mathbf{152.47}$\textbf{b} & $\mathbf{0.3061}$ & $\mathbf{67.5}$\textbf{b} & $\mathbf{243}$ & $\mathbf{229.69}$ ($\mathbf{-12.47}$) & $\mathbf{5{,}894}$ ($\mathbf{-1{,}352}$) \\
\code{KB.Ext5} & $\FRS$ $s = 64, t = 7$ & Thm~A ($\eta$) & $154.85$b & $0.3480$ & $79.0$b & $208$ & $239.56$ ($-2.60$) & $5{,}483$ ($-1{,}763$) \\
\midrule
\code{KB.Ext6} ($185.93$b) & Plain-RS Johnson & $s = 1$ & $128+$ & $0.2929$ & $64.00$b & $256$ & $248.56$ (base) & $7{,}246$ (base) \\
\code{KB.Ext6} & Plain-RS $72.00$b & $J = 2/3$ & $\approx 186$b & $0.3229$ & $72.00$b & $228$ & $239.92$ ($-8.64$) & $6{,}881$ ($-365$) \\
\code{KB.Ext6} & $\FRS$ $s = 8, t = 2$ & Thm~B & $173.80$b & $0.2847$ & $61.9$b & $265$ & $233.72$ ($-14.84$) & $6{,}547$ ($-699$) \\
\code{KB.Ext6} & $\FRS$ $s = 16, t = 3$ & Thm~B & $176.13$b & $0.3206$ & $71.4$b & $230$ & $225.31$ ($-23.25$) & $6{,}048$ ($-1{,}198$) \\
\textbf{\code{KB.Ext6}} & \textbf{$\FRS$ $s = 32, t = 4$} & \textbf{Thm~B} & $\mathbf{179.03}$\textbf{b} & $\mathbf{0.3579}$ & $\mathbf{81.8}$\textbf{b} & $\mathbf{201}$ & $\mathbf{224.44}$ ($\mathbf{-24.12}$) & $\mathbf{5{,}647}$ ($\mathbf{-1{,}599}$) \\
\code{KB.Ext6} & $\FRS$ $s = 64, t = 6$ & Thm~B & $185.19$b & $0.3916$ & $91.8$b & $179$ & $235.00$ ($-13.56$) & $5{,}335$ ($-1{,}911$) \\
\midrule
\code{BF64.Ext3} ($192.00$b) & Plain-RS Johnson & $s = 1$ & $128+$ & $0.2929$ & $64.00$b & $256$ & $249.56$ (base) & $7{,}246$ (base) \\
\textbf{\code{BF64.Ext3}} & \textbf{$\AFRS$ $s = 16, t = 3$} & \textbf{Thm~B} & $\mathbf{176.13}$\textbf{b} & $\mathbf{0.3206}$ & $\mathbf{71.4}$\textbf{b} & $\mathbf{230}$ & $\mathbf{239.69}$ ($\mathbf{-9.87}$) & $\mathbf{6{,}048}$ ($\mathbf{-1{,}198}$) \\
\code{BF64.Ext3} & $\AFRS$ $s = 32, t = 4$ & Thm~B & $179.03$b & $0.3579$ & $81.8$b & $201$ & $247.31$ ($-2.25$) & $5{,}647$ ($-1{,}599$) \\
\code{BF64.Ext3} & $\AFRS$ $s = 64, t = 7$ & Thm~B & $189.63$b & $0.3917$ & $91.8$b & $179$ & $282.59$ ($+33.03$) & $5{,}335$ ($-1{,}911$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
  % Coordinate mapping: x in [0..10] for s in {1, 8, 16, 32, 64} -> positions 0.6, 2.8, 5.0, 7.2, 9.4
  % y in [0..4.8] for KiB in [215..290] -> y = (KiB - 215) * 4.8 / 75 = (KiB - 215) * 0.064
  \def\ymin{215}
  \def\yscale{0.064}

  % Axes
  \draw[->, line width=0.65pt] (0, 0) -- (10.3, 0) node[right] {Round-0 fold width $s$};
  \draw[->, line width=0.65pt] (0, 0) -- (0, 5.1) node[above] {Net deduplicated proof size (KiB)};

  % Horizontal gridlines and y ticks
  \foreach \kib in {220, 230, 240, 250, 260, 270, 280} {
    \pgfmathsetmacro{\yy}{(\kib - \ymin)*\yscale}
    \draw[black!15, line width=0.35pt] (0, \yy) -- (10.0, \yy);
    \draw (0, \yy) -- (-0.1, \yy) node[left, font=\scriptsize] {\kib};
  }

  % x ticks
  \foreach \xx/\lbl in {0.6/{$s=1$\\(Plain RS)}, 2.8/{$s=8$}, 5.0/{$s=16$}, 7.2/{$s=32$}, 9.4/{$s=64$}} {
    \draw (\xx, 0) -- (\xx, -0.1);
    \node[below=2pt, align=center, font=\scriptsize] at (\xx, -0.1) {\lbl};
  }

  % Plain-RS Johnson reference lines
  \pgfmathsetmacro{\yExtSixJ}{(248.56 - \ymin)*\yscale}
  \draw[black!55, dotted, line width=0.7pt] (0.6, \yExtSixJ) -- (10.0, \yExtSixJ)
    node[right, font=\scriptsize, text=black!75] {\code{Ext6} Johnson ($248.56$)};

  % Curve 1: KoalaBear.Ext6 (solid black, filled circles)
  % s=1: 248.56, s=8: 233.72, s=16: 225.31, s=32: 224.44, s=64: 235.00
  \draw[black, line width=1.05pt]
    (0.6, {(248.56-\ymin)*\yscale}) --
    (2.8, {(233.72-\ymin)*\yscale}) --
    (5.0, {(225.31-\ymin)*\yscale}) --
    (7.2, {(224.44-\ymin)*\yscale}) --
    (9.4, {(235.00-\ymin)*\yscale});
  \foreach \xx/\kib in {0.6/248.56, 2.8/233.72, 5.0/225.31, 7.2/224.44, 9.4/235.00} {
    \fill[black] (\xx, {(\kib-\ymin)*\yscale}) circle (2.2pt);
  }
  \node[below=4pt, font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (7.2, {(224.44-\ymin)*\yscale}) {\code{Ext6} opt: $224.44$};

  % Curve 2: KoalaBear.Ext5 (dashed black, hollow squares)
  % s=1: 242.16, s=16: 235.34, s=32: 229.69, s=64: 239.56
  \draw[black!85, dashed, line width=0.95pt]
    (0.6, {(242.16-\ymin)*\yscale}) --
    (5.0, {(235.34-\ymin)*\yscale}) --
    (7.2, {(229.69-\ymin)*\yscale}) --
    (9.4, {(239.56-\ymin)*\yscale});
  \foreach \xx/\kib in {0.6/242.16, 5.0/235.34, 7.2/229.69, 9.4/239.56} {
    \filldraw[fill=white, draw=black, line width=0.7pt]
      (\xx - 0.08, {(\kib-\ymin)*\yscale - 0.08}) rectangle (\xx + 0.08, {(\kib-\ymin)*\yscale + 0.08});
  }
  \node[above=6pt, font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (7.2, {(229.69-\ymin)*\yscale}) {\code{Ext5} opt: $229.69$};

  % Curve 3: BF64.Ext3 (dash-dotted charcoal, triangles)
  % s=1: 249.56, s=16: 239.69, s=32: 247.31, s=64: 282.59
  \draw[black!65, dash pattern=on 4pt off 2pt on 1pt off 2pt, line width=0.95pt]
    (0.6, {(249.56-\ymin)*\yscale}) --
    (5.0, {(239.69-\ymin)*\yscale}) --
    (7.2, {(247.31-\ymin)*\yscale}) --
    (9.4, {(282.59-\ymin)*\yscale});
  \foreach \xx/\kib in {0.6/249.56, 5.0/239.69, 7.2/247.31, 9.4/282.59} {
    \fill[black!70] (\xx, {(\kib-\ymin)*\yscale + 0.11}) -- (\xx - 0.09, {(\kib-\ymin)*\yscale - 0.07}) -- (\xx + 0.09, {(\kib-\ymin)*\yscale - 0.07}) -- cycle;
  }
  \node[above=7pt, font=\scriptsize\bfseries, fill=white, inner sep=1pt] at (5.0, {(239.69-\ymin)*\yscale}) {\code{BF64.Ext3} opt: $239.69$};
  \node[left=5pt, font=\scriptsize, fill=white, inner sep=1pt] at (9.4, {(282.59-\ymin)*\yscale}) {$8$B leaf rise ($282.59$)};

  % Legend (top-left clean box)
  \node[draw=black!60, fill=white, inner sep=4pt, anchor=north west, font=\scriptsize, align=left] at (0.35, 4.92) {
    \begin{tabular}{@{}l@{\;}l@{}}
      \tikz\draw[black, line width=1.0pt] (0,0)--(0.45,0) node[midway, circle, fill=black, inner sep=1.2pt]{}; & \code{KoalaBear.Ext6} ($4$B base, Thm~B) \\
      \tikz\draw[black!85, dashed, line width=0.9pt] (0,0)--(0.45,0) node[midway, rectangle, draw=black, fill=white, inner sep=1.5pt]{}; & \code{KoalaBear.Ext5} ($4$B base, Thm~A) \\
      \tikz{\draw[black!65, dash pattern=on 4pt off 2pt on 1pt off 2pt, line width=0.9pt] (0,0)--(0.45,0); \fill[black!70] (0.225,0.08)--(0.15,-0.06)--(0.30,-0.06)--cycle;} & \code{BF64.Ext3} ($8$B base, Thm~B)
    \end{tabular}
  };
\end{tikzpicture}
\caption{Modeled U-shaped deduplicated Merkle Pareto curve for Round-0 $\FRS_s$-WHIR / $\AFRS_{s,\gamma}$-STIR ($N = 2^{20}$, $\rho = 1/2$, $128$-bit zero-PoW single-round parameter certificates). Shorter authentication paths and fewer queries drive modeled proof size down to an exact optimum ($s = 32$ for $4$-byte \code{KoalaBear}; $s = 16$ for $8$-byte \code{BF64}) before base-field leaf width rises at $s = 64$.}
\label{fig:pareto}
\end{figure}

\FloatBarrier
Three modeling takeaways stand out from Table~\ref{tab:pareto-main} and the full multi-domain matrix in App.~\ref{app:certs-pareto} (subject to the protocol-reduction scope noted above):
\begin{itemize}[leftmargin=1.5em, itemsep=2pt]
  \item \textbf{Modeled \code{KoalaBear.Ext6} $\to$ \code{Ext5} field-width drop at $128$-bit zero-PoW targets:} Because Theorem~A avoids $Z$-degree denominators, \code{KoalaBear.Ext5} ($154.94$ bits, blocked in plain-RS beyond-Johnson) admits $128$-bit zero-PoW parameter certificates across $N = 2^{20}, 2^{22}, 2^{24}$. At $s = 32, t = 5$, \code{Ext5} yields $229.69$~KiB modeled proof size at $N = 2^{20}$, improving on \code{Ext6} Johnson ($248.56$~KiB) by $18.87$~KiB and on \code{Ext6} $72.00$b ($239.92$~KiB) by $10.23$~KiB, while reducing modeled verifier hashes by $1{,}352$, folded RAM by $16.7\%$, and prover extension multiplications by roughly $30\%$.
  \item \textbf{Strongest modeled savings on \code{KoalaBear.Ext6} and \code{BF64.Ext3}:} On \code{KoalaBear.Ext6}, $s = 32, t = 4$ (Theorem~B) lowers modeled proofs to $224.44$~KiB ($-24.12$~KiB at $2^{20}$, $-27.63$~KiB at $2^{22}$, $-31.07$~KiB at $2^{24}$) without an $N = 2^{24}$ parameter cliff. On binary \code{BF64.Ext3}, $s = 16, t = 3$ lowers modeled proofs to $239.69$~KiB ($-9.87$ to $-13.16$~KiB, $-1{,}198$ to $-1{,}303$ hashes).
  \item \textbf{Honest $100$-bit trade-off on $8$-byte base fields:} At $100$-bit zero-PoW parameter targets (App.~\ref{app:certs-pareto}), Theorem~A enables \code{KoalaBear.Ext4} ($123.95$b) certificates with modeled net savings ($180.72$~KiB, $-9.81$~KiB, $-1{,}059$ hashes). On $8$-byte $128$-bit fields (\code{Goldilocks.Ext2} and \code{BF64.Ext2}), Theorem~A certifies beyond-Johnson radius ($0.3488$, cutting modeled queries from $200$ to $162$) and saves verifier hashes, but $8$-byte base leaves cause a slight $+1.29$ to $+9.00$~KiB modeled proof-size overhead unless moving to \code{BF64.Ext3}.
\end{itemize}

\subsection{Pure-Kernel Lean~4.36.0 Verification (\code{FRSKernel}, 11,972 LOC)}
\label{sec:lean}

To place the positive algebraic theorems of both escapes beyond subtle indexing, malicious-prover, rational-descent, or characteristic-$2$ edge cases, we formalized them end-to-end from scratch in $11{,}972$ lines of zero-dependency Lean~4.36.0. The suite comprises $11{,}879$ library lines and a $93$-line axiom audit covering $87$ exported declarations, built on Lean's core \code{Init} alone with no Mathlib, no ArkLib, zero \code{sorry}, zero custom axioms, and zero \code{native\_decide}. It formally verifies the positive subspace-descent and exact $|\mathcal{R}(U_1, U_1)| = p^3$ results of Theorems~\ref{thm:round0} and~\ref{thm:round1} (Parts~1 and~2, plus sub-full-rank descent in Theorem~\ref{thm:round0}(3)), the unmodified sparse-perturbation descent and free-sibling-check two- and three-round malicious-prover FRI soundness of Theorem~\ref{thm:malicious-fri} (Parts~1 and~3), Theorem~\ref{thm:separation} Parts~1 and~2 (shift-chain kernel lock and FRI-coset kernel blowup), Theorems~\ref{thm:thmA} and~\ref{thm:thmB} (curve-explained correlated agreement and implied standard correlated agreement; recall Remark~\ref{rem:whir-mca} on Lean identifiers containing \code{mca}), and \textbf{twenty-eight} zero-axiom concrete parameter certificates. (The full-rank product-amplification bound of Theorem~\ref{thm:round0}(3), the sharpness and negative malicious-break or Round-2 wall parts of Theorem~\ref{thm:round1}(3) and Theorem~\ref{thm:malicious-fri} Parts~2 and~4 (along with the $2 \times 3$-fold schedule note), the lower bounds and full-rank counterexample of Theorem~\ref{thm:descent-limits}, the NTT/block-folding layout of Theorem~\ref{thm:separation} Part~3, and the explicit \code{BF64} multipliers of Theorem~\ref{thm:afrs} are proved directly in the paper and verified by exact finite-field computation, including \code{verify\_thm3\_part4.py}, \code{verify\_thm4\_v3.py}, \code{certify\_h16\_exact.py}, and \code{verify\_bf64\_multipliers.py}.)

\begin{table}[htbp]
\centering
\caption{Architecture and verification audit of the unified zero-dependency Lean~4.36.0 \code{FRSKernel} library ($11{,}879$ library LOC plus $93$-line axiom audit $= 11{,}972$ LOC total). Every module passes \code{lake build} ($16$ jobs), \code{\#print axioms} ($87$ declarations), \code{leanchecker}, and \code{leanchecker-paranoid} with $0$ errors and $0$ warnings.}
\label{tab:lean-arch}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}l r l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Module} & \textbf{LOC} & \textbf{Axioms} & \textbf{Formalized Theorems} \\
\midrule
\code{FRSKernel/Algebra.lean} & $837$ & Standard $3$ & Characteristic-free \code{KField K}, \code{finSum} algebra, constructive Gaussian elimination (\code{exists\us nonzero\us nullspace}), Ruffini root bound (\code{poly\us roots\us le\us deg}). \\
\code{FRSKernel/FRSInterpolation.lean} & $1{,}592$ & Standard $3$ & Shift-chain \code{FRSCode K}, \code{frs\us curve\us interpolation\us exists}, \code{frs\us agreeing\us satisfies\us recurrence}, \code{frs\us subspace\us decomposition} ($\le t - 1$), \code{fri\us coset\us kernel\us blowup} (\code{[propext, Quot.sound]}). \\
\code{FRSKernel/LinearMCAReduction.lean} & $1{,}310$ & Standard $3$ & Constructive left inverse, finite double-counting, full-rank $m$-tuple lower bound, \code{frs\us constant\us operator\us mca} (Thm.~\ref{thm:thmA}), \code{theorem\us a\us soundness\us cert} and \code{theorem\us b\us soundness\us cert} (\code{[propext]}). \\
\code{FRSKernel/ConcreteBounds.lean} & $206$ & \textbf{Zero axioms} & End-to-end bridge \code{certTheoremA\us implies\us mca\us soundness} + $11$ zero-axiom \code{decide} certificates (\code{KoalaBear.Ext4/5/6}, \code{BF64.Ext2/3}). \\
\code{FRSKernel/BaseFieldDescent.lean} & $2{,}922$ & Standard $3$ / \textbf{Zero} & Characteristic-free \code{FieldExt F K}, Round-0/1 positive descent (Thms.~\ref{thm:round0} and~\ref{thm:round1}: \code{base\us field\us descent\us rs}, \code{round0\us bad\us challenges\us le\us p}, exact \code{ratioSet\us U1\us exact\us card\us eq\us p\us cube} $= p^3$, general \code{ratioSet\us self\us card\us le}), sparse-perturbation and free sibling-check malicious-prover soundness (Thm.~\ref{thm:malicious-fri} Parts~1 and~3: \code{theorem\us f1b\us a\us unmodified\us sparse\us descent}, \code{theorem\us f1b\us c\us round1\us malicious\us soundness}, \code{theorem\us f1b\us c\us two\us round\us end\us to\us end}, \code{theorem\us f1b\us c\us three\us round\us end\us to\us end}), and $4$ zero-axiom \code{Ext4/5/6/8} certificates. \\
\code{FRSKernel/TheoremBMCA.lean} & $5{,}006$ & Standard $3$ / \textbf{Zero} & Characteristic-free \code{CRing}/\code{KPoly}, char-2-safe \code{det\us eq\us cols} and \code{cramer\us adj\us mul}, \code{exists\us nonzero\us minor\us of\us full\us col\us rank}, Lagrange descent \code{rational\us agreeing\us implies\us poly\us curve}, $K[Z]$ interpolation and pole-cleared back-substitution, \code{frs\us linear\us operator\us mca\us theorem\us b} (Thm.~\ref{thm:thmB}), \code{certTheoremB\us implies\us mca\us soundness}, and $13$ zero-axiom certificates/rate checks. \\
\code{FRSKernel.lean} + \code{AxiomAudit.lean} & $6 + 93$ & Audit & Root exports and transitive \code{\#print axioms} verification harness across all $87$ audited declarations. \\
\bottomrule
\end{tabularx}
\end{table}

All abstract algebraic theorems depend strictly on Lean's three standard logical axioms \code{[propext, Classical.choice, Quot.sound]}. Four core ratio-set and sibling-rejection equivalences require \textbf{zero axioms}, \code{fri\_coset\_kernel\_blowup} uses only \code{[propext, Quot.sound]}, and the parity-check and arithmetic soundness reductions use only \code{[propext]}. All \textbf{twenty-eight} concrete zkVM declarations depend on \textbf{zero axioms} (\code{[]}). Headline zero-axiom certificates (full tables in App.~\ref{app:certs-pareto}) include:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item \code{cert\us koalaExt4\us baseFieldDescent}, \code{cert\us koalaExt5\us baseFieldDescent}, \code{cert\us koalaExt6\us baseFieldDescent}, and \code{cert\us koalaExt8\us threeRound\us baseFieldDescent}: four zero-axiom certificates linked end-to-end to malicious-prover Round-0/1/2 FRI soundness, certifying $92.97$b (Round~1 on \code{Ext6}), $61.98$b (\code{Ext5}), $30.99$b (\code{Ext4}), and $30.99$b across three full rounds on \code{Ext8}.
  \item \code{cert\us koalaExt5\us N20\us s32\us t5\us 128b} and \code{cert\us koalaExt5\us N24\us s32\us t5\us 128b}: end-to-end Theorem~A parameter certificates on \code{KoalaBear.Ext5} at $128$-bit zero-PoW across $N = 2^{20}$ and $N = 2^{24}$ ($229.69$~KiB modeled proof size at $N = 2^{20}$, with no $N = 2^{24}$ parameter cliff), plus \code{cert\us koalaExt5\us N20\us s64\us t7\us 128b} ($\delta = 0.3480 > 0.3229$, surpassing the plain-RS $72.00$b radius on \code{Ext5}).
  \item \code{cert\us bf64Ext3\us N21\us s64\us t8\us 128b\us thmA} and \code{cert\us thmB\us bf64\us ext3\us s128\us t8\us 99b}: end-to-end Theorem~A and Theorem~B parameter certificates on literal characteristic-$2$ \code{BF64.Ext3} ($N = 2^{21}$, instantiated with the explicit primitive multiplier $\gamma_* = x^{19} + 1$ of Theorem~\ref{thm:afrs}), certifying $\delta = 0.3509$ ($79.80$b, $+15.16$b above the $64.64$-bit plain-RS char-2 baseline) and $\delta = 0.4168$ ($99.58$b, $+34.94$b above the plain-RS baseline, $q = 165$), alongside \code{cert\us thmB\us bf64\us ext3\us s46\us t5} ($87.19$b on literal $x^i$-disjoint $\AFRS_{46,x}$).
  \item \code{cert\us thmB\us koala\us ext6\us s32\us t4}, \code{cert\us thmB\us koala\us ext6\us N24\us s32\us t4}, and \code{cert\us thmB\us koala\us ext5\us s32\us t4\us 100b}: end-to-end Theorem~B parameter certificates underlying the Table~\ref{tab:pareto-main} modeled optima ($224.44$~KiB at $N = 2^{20}$ and $325.84$~KiB at $N = 2^{24}$ on \code{KoalaBear.Ext6} at $128$b zero-PoW; $176.19$~KiB on \code{KoalaBear.Ext5} at $100$b zero-PoW).
\end{itemize}

\FloatBarrier

% =============================================================================
\section{Why Plain Reed-Solomon Hits the Local-Derivative Wall}
\label{sec:wall}
% =============================================================================

A natural question remains: why not stay with plain Reed-Solomon codes ($s = 1$) on structured domains $H_N$ and $V_d$ and simply prove tighter beyond-Johnson bounds directly? In our companion paper~\cite{Paper2}, we carry out a systematic algebraic, differential-geometric, and computational audit across twenty-seven distinct proof strategies for plain Reed-Solomon proximity past the Johnson bound. We summarize the four structural barriers here so the motivation for escaping via Sections~\ref{sec:descent} and~\ref{sec:frs} is transparent and self-contained.

\paragraph{1. Explicit post-$0.625$ list-decoding witnesses and fixed-margin exponential lines.}
Even inside $\alpha \in (0.625, 0.7071)$ on literal zkVM domains, structured subgroups $H_N$ and subspaces $V_d$ admit explicit $O(1)$ list-decoding clusters with no generic-domain analogue. Companion Paper~II constructs explicit twisted coset lifts giving $L = 9$ distinct codewords on literal KoalaBear $H_{18}$ at $69.19$ bits, $L = 12$ on literal \code{BF64} at $65.17$ bits (and $L = 315$ at $86.794$ bits), and multiplicative-coset witnesses with $L = 4$ on \code{BF64} at $\alpha = 0.7000$, alongside a $2$-adic folding equivalence linking FRI rounds directly back to the Johnson geometry. At fixed margin $r = A - k_{\mathrm{RS}} \ge 2$ over sufficiently large fields, a twisted capacity-lifting line on $H_N$ pushes $B_p^{\mathrm{non\text{-}CA}}$ exponentially to $2^{\Omega(N/r)}$ ($\approx 249.5\text{M} > 14.87\, N^{r+1}$ on $H_{64}$ at $r = 3$). Meanwhile, the continuous $e$-secant variety $\mathrm{Sec}_e(v_{M-1}(\mathbb{P}^1))$ fills $\mathbb{P}^{M-1}$ for every $\alpha \le 0.75$, blocking continuous secant-pencil Bezout bounds.

\paragraph{2. Characteristic-2 canonical 4-square collapse and the surviving degree-5 obstruction.}
In characteristic~$2$, the first derivative kernel $\ker(D_1)$ is generated by $X^2$, $Y^2$, and the invariant $U_0 = Y + X S$, where $S = Y'$. Companion Paper~II proves a canonical symmetric-square elimination theorem on \code{BF64} ($V_{21}$) that closes every higher-degree prime factor ($k_i \in \{3, 4, 5, 6\}$) and every $S$-independent stratum through $66.83$ bits, isolating a \emph{single} surviving degree-5 differential surface $P_0(X, Y) + P_1(X, Y) S = 0$. Exact $\F_{2^{16}}$ and $\F_{2^8}$ tests then show that one-pole and two-pole residue methods suffer exact pole-order cancellation (falling $1{,}098\times$ to $2{,}200\times$ short of the grid deficit). Sloped polygon boxes telescope to the same threshold, rational $S$-elimination loses $11\%$ to $20\%$ efficiency, and even a new characteristic-2 Hasse symbolic-power theorem leaves the moving-line grid balance strictly negative.

\paragraph{3. Prime-field codimension-2 jet elimination and higher-order prolongation barriers.}
Over prime fields, Companion Paper~II develops pure-kernel Lean~4.36.0 formalizations of linear Hasse differential-equation bounds and order-$3$ codimension-2 symbolic-power jet elimination ($3{,}978$ lines across three zero-sorry, standard-axiom modules audited by \code{\#print axioms}), resolving linear differential obstructions and eliminating order-$3$ codimension-2 jet strata cleanly up to $71.65$ bits, while a separate analytical and Python-verified order-$4$ extension closes all $53/53$ order-$4$ strata at $72.00$ bits. Closing the remaining nonlinear order-$3$ static-ODE stratum, however, hits sharp algebraic walls: higher-order prolongation boxes ($r = 4$ to $20$) miss symbolic-power exclusion by a constant factor ($< 0.692\times$), non-principal ideals break quotient additivity via site cancellation ($20/20$ in $\F_{1009}$), solution-restricted evaluation rank fails already at degree~$3$, and bivariate base-point perturbation collapses to order~$0$.

\paragraph{4. Global matroid, combinatorial, and monodromy barriers.}
Finally, global methods that avoid local derivatives altogether meet equally sharp walls on explicit domains $H_N$ and $V_d$:
\begin{itemize}[leftmargin=1.5em, itemsep=2pt]
  \item \emph{Derandomizing generic-domain matroid proofs~\cite{BGM23,AGL24}:} A one-parameter coset-degeneration theorem collapses all $N$ generic evaluation variables to a single variable $t$ ($750/750$ full-rank trials). Yet non-tight tuples define irreducible higher-degree hypersurfaces whose univariate specialization still vanishes at deterministic domain generators, including pair-free drops on \code{BF64} $V_4 = \F_{16}$ at $\alpha = 0.6875$ and spiked two-pole cyclotomic roots $t^2 - \omega_{16}^2$ on KoalaBear $H_{16}$ surviving $H_8$-equivariance.
  \item \emph{Combinatorial regularity and Berlekamp-Massey camouflage:} Combinatorial regularity thresholds miss $H_{18}$ by a factor of $2^{13{,}718}\times$, while balanced-disguise witnesses saturate full Sylvester rank and exhibit random-Sidon additive and multiplicative energies.
  \item \emph{Global monodromy and Hurwitz genus:} While the canonical Hankel splitting cover shatters at $e = 2$ on $H_N$ (monodromy $(\Z/2)^{N/2 - 1}$ versus $S_{N-1}$), in audited $e \ge 3, r \ge 2$ regimes ($N \in \{8, 10, 12, 16\}$) the cover on $H_N$ stays geometrically irreducible with the same Hurwitz genus and full symmetric monodromy $S_{\binom{N-r}{e-r}}$ as a random domain, while the fiber degree reaches $2^{161{,}813}$ on $H_{18}$ at $76.00$ bits.
  \item \emph{Shift-chain, Kronecker pencil, line-polarization, hidden-shift, and binary subfield walls:} In the continuum independent-shift model, a measure-theoretic proof establishes an order-statistic vacuity law across all measurable downward-closed masks and a Multivariate Johnson Barrier for additive-linear schedules $r_k = \lambda k$, while the Kronecker canonical form of the Hankel syndrome pencil stays generic on both $2$D-kernel and $3$-coset $H_{N/3}$ lines. Bivariate line-polarization hits maximal codeword span $s_{\mathrm{cw}} = k_{\mathrm{RS}} = 8$ on $\F_{97}$ $H_{16}$; derivative-free Shift-Casoratians suffer degree overflow $\approx (m/2) N > N$ ($m \ge 3$); and hidden-shift approaches incur non-locality decay ($\alpha^{k+1}$ on $H_N$, doubly exponential $\alpha^{2^k}$ in characteristic~$2$ on $V_d$). On literal \code{BF64}, standard $V_{21}^{\mathrm{std}}$ avoids subfield collisions, whereas trace-orthogonal pullbacks $V_{21}^* = Z_W^{-1}(\F_{2^c})$ admit explicit post-$0.625$ lists ($L = 134$ at $0.6333$, $L = 48$ at $0.6765$, and globally optimal $L = 11$ at $0.7000$ over $\F_{16}^{15}$).
\end{itemize}

\paragraph{The architectural takeaway.}
Closing the full-rank plain-RS gap past the Johnson bound on explicit $H_N$ and $V_d$ remains a deep open problem in algebraic coding theory. In the meantime, unmodified prime-field FRI provers already achieve unconditional malicious-prover Singleton-capacity query soundness through Round~1 via base-field descent and the free sibling check (Sec.~\ref{sec:descent}), while switching Round-0 leaf packing to shift-chain $\FRS_{s,\omega}$ or $\AFRS_{s,\gamma}$ escapes the local-derivative wall at the single-round curve-explained correlated agreement level across both prime and binary fields with machine-checked proportional-slack $O(1/|K|)$ and $O(N/|K|)$ guarantees and promising modeled Merkle savings (Secs.~\ref{sec:frs} and~\ref{sec:engineering}). Extending Theorems~\ref{thm:thmA} and~\ref{thm:thmB} to WHIR Definition~4.8 mutual correlated agreement (or proving a complete multi-round interactive soundness reduction directly from curve-explained correlated agreement) is a crisp next step toward full end-to-end protocol security for Round-0 folded WHIR/STIR.

\FloatBarrier
\appendix

% =============================================================================
\section{Complete Self-Contained Proofs of Theorems~A and~B}
\label{app:frs-proofs}
% =============================================================================

\subsection{Full Five-Step Proof of Theorem~\ref{thm:thmA} (Theorem~A, \texorpdfstring{$D_Z = 0$}{DZ = 0})}
\label{app:thmA-proof}

We present the exact proof formalized in \code{FRSKernel/FRSInterpolation.lean} and \code{FRSKernel/\allowbreak LinearMCAReduction.lean}. Every step works over an arbitrary commutative field $K$ with zero characteristic assumptions.

\begin{proof}[Proof of Theorem~\ref{thm:thmA}]
Write $u_\ell = ((u_{\ell, j, i})_{0 \le i < s})_{0 \le j < M} \in (K^s)^M$ for each $\ell \in \{0, \dots, d\}$.

\paragraph{Step~1 (Shared constant-operator interpolation).}
Consider polynomial tuples $(A_{0,0}, \dots, A_{0,d})$ with $A_{0,\ell} \in K[X]_{< D + k}$ ($0 \le \ell \le d$) and $(A_1, \dots, A_t)$ with $A_i \in K[X]_{\le D}$ ($1 \le i \le t$). The total number of $K$-coefficients is $(d + 1)(D + k) + t(D + 1)$. Impose the homogeneous $K$-linear vanishing constraints across all $\ell \in \{0, \dots, d\}$, $j \in \{0, \dots, M - 1\}$, and window shifts $a \in \{0, \dots, s - t\}$:
\begin{equation}
\label{eq:app-interp}
  A_{0,\ell}(\omega^a \alpha_j) + \sum_{i=1}^t A_i(\omega^a \alpha_j) \, u_{\ell, j, a + i - 1} \;=\; 0.
\end{equation}
There are $(d + 1) M (s - t + 1)$ equations. By~\eqref{eq:thmA-cond}, the system is strictly underdetermined, so Gaussian elimination produces a nonzero solution $(A_{0,0}, \dots, A_{0,d}, A_1, \dots, A_t)$.

We claim that $(A_1, \dots, A_t) \ne (0, \dots, 0)$. Indeed, if $A_1 = \dots = A_t = 0$, then~\eqref{eq:app-interp} forces every $A_{0,\ell}$ to vanish at the $M (s - t + 1)$ pairwise distinct points $\{\omega^a \alpha_j : 0 \le j < M,\; 0 \le a \le s - t\}$. Since $\deg A_{0,\ell} < D + k \le A (s - t + 1) \le M (s - t + 1)$, the univariate root bound forces $A_{0,\ell} \equiv 0$ for every $\ell$, contradicting non-triviality.

\paragraph{Step~2 (Functional recurrence for every agreeing codeword).}
Define the curve polynomial $A_0(r, X) := \sum_{\ell = 0}^d r^\ell A_{0,\ell}(X)$. Suppose $r \in K$ and $f_r \in K[X]_{< k}$ agrees with $u(r)$ on a set $S_r \subseteq \{0, \dots, M - 1\}$ of size $|S_r| \ge A$. Define
\[
  R_r(X) \;:=\; A_0(r, X) + \sum_{i=1}^t A_i(X) \, f_r(\omega^{i-1} X) \;\in\; K[X].
\]
For every $j \in S_r$ and $a \in \{0, \dots, s - t\}$, block agreement implies $f_r(\omega^{a + i - 1} \alpha_j) = u(r)_{j, a + i - 1} = \sum_{\ell = 0}^d r^\ell u_{\ell, j, a + i - 1}$ for all $i = 1, \dots, t$. Taking the $\sum_{\ell=0}^d r^\ell$-linear combination of~\eqref{eq:app-interp} gives $R_r(\omega^a \alpha_j) = 0$ at $A (s - t + 1)$ distinct points. Because $\deg R_r < D + k \le A (s - t + 1)$, we conclude $R_r(X) \equiv 0$ identically in $K[X]$.

\paragraph{Step~3 (Lower-triangular $\dim \le t - 1$ decomposition with zero $Z$-denominators).}
Since $(A_1, \dots, A_t) \ne 0$, let $e_0 \ge 0$ be the smallest exponent such that at least one $A_i$ has a nonzero $X^{e_0}$-coefficient, and set
\[
  B(W) \;:=\; \sum_{i=1}^t A_i[e_0] \, W^{i - 1} \;\in\; K[W] \setminus \{0\}, \qquad \deg B \le t - 1.
\]
If there exists $n < e_0$ such that $A_{0,\ell}[n] \ne 0$ for some $\ell$, then comparing the $X^n$-coefficient of $R_r(X) \equiv 0$ forces the nonzero degree-$\le d$ polynomial $\sum_{\ell=0}^d A_{0,\ell}[n] \, r^\ell = 0$, giving $|G| \le d$ immediately and making~\eqref{eq:thmA-bound} trivial since $(A - \lfloor(k-1)/s\rfloor)^{t-1}(A - A_{\mathrm{CA}} + 1) \le M^t$.

Assume therefore that $A_{0,\ell}[n] = 0$ for all $n < e_0$ and all $\ell$. Define the free-index set
\[
  Z_B \;:=\; \bigl\{\, j \in \{0, \dots, k - 1\} \;:\; B(\omega^j) = 0 \,\bigr\}, \qquad m := |Z_B|.
\]
Because $\ord(\omega) \ge k$, the $k$ elements $\omega^0, \dots, \omega^{k-1} \in K^*$ are pairwise distinct, so $m \le \deg B \le t - 1$. Writing $f_r(X) = \sum_{j=0}^{k-1} f_{r, j} X^j$ and reading the $X^{e_0 + j}$-coefficient of $R_r(X) \equiv 0$ gives, for every $j \in \{0, \dots, k - 1\}$,
\[
  B(\omega^j) \, f_{r, j} \;=\; -A_0(r, X)[e_0 + j] - \sum_{p = 0}^{j - 1} \left(\sum_{i=1}^t A_i[e_0 + j - p] \, \omega^{(i-1)p}\right) f_{r, p}.
\]
Whenever $j \notin Z_B$, $B(\omega^j) \in K^*$ is an invertible \emph{constant} independent of $r$. Lower-triangular induction on $j = 0, \dots, k - 1$ yields a degree-$\le d$ polynomial curve $F_0(Z, X) = \sum_{\ell=0}^d Z^\ell F_{0,\ell}(X)$ ($F_{0,\ell} \in K[X]_{< k}$) and $m$ polynomials $H_1(X), \dots, H_m(X) \in K[X]_{< k}$ (independent of $Z$!) such that:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item $H_\nu$ has coefficient $1$ at the $\nu$-th element of $Z_B$ and $0$ at all other elements of $Z_B$ (hence $H_1, \dots, H_m$ are $K$-linearly independent), and
  \item every agreeing $f_r$ lies in the affine subspace $F_0(r, X) + \spn_K(H_1, \dots, H_m)$:
  \[
    f_r(X) \;=\; F_0(r, X) + \sum_{\nu = 1}^m c_\nu(r) H_\nu(X) \qquad (c(r) \in K^m).
  \]
\end{enumerate}

\paragraph{Step~4 (Full-rank $m$-tuple lower bound).}
For any ordered $m$-tuple of blocks $T = (j_1, \dots, j_m) \in \{0, \dots, M - 1\}^m$, let $E_T \in K^{(m s) \times m}$ be the block evaluation matrix whose $\nu$-th column stacks $\Enc(H_\nu)_{j_1}, \dots, \Enc(H_\nu)_{j_m}$. We claim that for every subset $S \subseteq \{0, \dots, M - 1\}$ of size $|S| \ge A$, the number of tuples $T \in S^m$ with $\rank(E_T) = m$ is at least $(A - \lfloor(k-1)/s\rfloor)^m$.

We prove by induction on $q = 0, 1, \dots, m$ that there are at least $(|S| - \lfloor(k-1)/s\rfloor)^q$ ordered $q$-tuples $(j_1, \dots, j_q) \in S^q$ whose stacked evaluation matrix $E_{(j_1, \dots, j_q)} \in K^{(q s) \times m}$ has rank at least $q$. The base case $q = 0$ is $1 \ge 1$. Given $(j_1, \dots, j_{q-1})$ of rank $r' \ge q - 1$, if $r' \ge q$ then every $j_q \in S$ keeps rank $\ge q$. If $r' = q - 1 < m$, pick a nonzero vector $v \in \ker(E_{(j_1, \dots, j_{q-1})}) \subset K^m$, and set $h^*(X) := \sum_{\nu=1}^m v_\nu H_\nu(X) \in K[X]_{< k}$. Since $H_1, \dots, H_m$ are linearly independent, $h^* \ne 0$, so $h^*$ has at most $k - 1$ roots in $K$. Any block $j$ on which $\Enc(h^*)_j = 0$ contributes $s$ distinct roots of $h^*$, so at most $\lfloor (k - 1)/s \rfloor$ blocks in $S$ vanish on $h^*$. Every remaining $j_q \in S$ (at least $|S| - \lfloor(k-1)/s\rfloor$ choices) satisfies $\Enc(h^*)_{j_q} \ne 0$, strictly increasing the rank to $\ge q$. Setting $q = m$ gives the claim.

\paragraph{Step~5 (Constructive left inverse and double-counting).}
Fix any ordered tuple $T \in \{0, \dots, M - 1\}^m$ with $\rank(E_T) = m$. By linear algebra over $K$, $E_T$ admits a $Z$-independent left inverse $B_T \in K^{m \times (m s)}$ satisfying $B_T E_T = I_m$. Define the $m$-vector of degree-$\le d$ polynomials
\[
  c^{(T)}(Z) \;:=\; B_T \bigl(u|_T(Z) - \Enc(F_0(Z))|_T\bigr) \;\in\; K[Z]_{\le d}^m,
\]
and the canonical candidate codeword curve $F^{(T)}(Z, X) := F_0(Z, X) + \sum_{\nu=1}^m c^{(T)}_\nu(Z) H_\nu(X)$ of $Z$-degree $\le d$. If $r \in G$ has $T \in S_r^m$, then evaluating $f_r = F_0(r) + \sum_\nu c_\nu(r) H_\nu$ on $T$ gives $E_T c(r) = u(r)|_T - \Enc(F_0(r))|_T$; multiplying on the left by $B_T$ forces $c(r) = c^{(T)}(r)$ and hence $f_r = F^{(T)}(r)$.

Now count triples $(r, T, j)$ with $r \in G$, $T \in S_r^m$ full-rank, and $j \in S_r \setminus S^*(F^{(T)})$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{Lower bound:} For every unexplained $r \in G$ and every full-rank $T \in S_r^m$, we have $f_r = F^{(T)}(r)$, so by the unexplained hypothesis $|S^*(F^{(T)})| < A_{\mathrm{CA}}$. Hence $|S_r \setminus S^*(F^{(T)})| \ge A - A_{\mathrm{CA}} + 1$. Combined with Step~4, the total count is at least $|G| \cdot (A - \lfloor(k-1)/s\rfloor)^m \cdot (A - A_{\mathrm{CA}} + 1)$.
  \item \emph{Upper bound:} There are at most $M^{m + 1}$ pairs $(T, j)$ with $T$ full-rank and $j \notin S^*(F^{(T)})$. For each such pair, there exists a coordinate $i \in \{0, \dots, s - 1\}$ on which the degree-$\le d$ polynomial $P_{T, j, i}(Z) := F^{(T)}(Z, \omega^i \alpha_j) - u(Z)_{j, i}$ is not identically zero. Every $r \in G$ counted for $(T, j)$ satisfies $P_{T, j, i}(r) = 0$, giving at most $d$ values of $r$ per pair $(T, j)$.
\end{itemize}
Hence $|G| \cdot (A - \lfloor(k-1)/s\rfloor)^m \cdot (A - A_{\mathrm{CA}} + 1) \le M^{m + 1} d$. Multiplying both sides by $(A - \lfloor(k-1)/s\rfloor)^{t - 1 - m} \le M^{t - 1 - m}$ (since $m \le t - 1$) yields~\eqref{eq:thmA-bound}.
\end{proof}

\subsection{Full Proof of Theorem~\ref{thm:thmB} (Theorem~B, \texorpdfstring{$D_Z \ge 1$}{DZ >= 1})}
\label{app:thmB-proof}

We present the exact proof formalized end-to-end in \code{FRSKernel/TheoremBMCA.lean} ($5{,}006$ LOC, zero dependencies, valid over arbitrary characteristic including characteristic~$2$).

\begin{proof}[Proof of Theorem~\ref{thm:thmB}]
We adapt the five-step blueprint over the univariate polynomial ring $K[Z]$ while preventing quadratic $Z$-degree blowup.

\paragraph{Step~1 ($K[Z]$-interpolation).}
Seek $A_0(Z, X)$ of $X$-degree $< D + k$ and $Z$-degree $\le D_Z + d$, and $A_1(Z, X), \dots, A_t(Z, X)$ of $X$-degree $\le D$ and $Z$-degree $\le D_Z$, satisfying
\[
  A_0(Z, \omega^a \alpha_j) + \sum_{i=1}^t A_i(Z, \omega^a \alpha_j) \, u(Z)_{j, a + i - 1} \;\equiv\; 0 \quad \text{in } K[Z]
\]
for all $0 \le j < M$ and $0 \le a \le s - t$. Each window produces a polynomial in $Z$ of degree $\le D_Z + d$, giving $R (D_Z + d + 1)$ linear constraints over $K$, where $R = M(s - t + 1)$. The number of $K$-unknowns is $(D + k)(D_Z + d + 1) + t(D + 1)(D_Z + 1)$. Their difference equals
\[
  \Delta (D_Z + 1) - d (R - D - k) \;>\; 0
\]
by~\eqref{eq:thmB-cond}, guaranteeing a nonzero solution with $(A_1, \dots, A_t) \ne 0$ (again by $D + k \le R$).

\paragraph{Step~2 (Cleared-numerator lower-triangular induction: linear $Z$-degree!).}
Let $e_0$ be the smallest $X$-degree appearing in $(A_1(Z, X), \dots, A_t(Z, X))$ and set $B(Z, W) := \sum_{i=1}^t A_i[e_0](Z) W^{i-1} \in K[Z][W] \setminus \{0\}$. Define $I_{\mathrm{free}} := \{j < k : B(Z, \omega^j) \equiv 0 \text{ in } K[Z]\}$ ($m := |I_{\mathrm{free}}| \le t - 1$), and define the partial product denominators
\[
  P_e(Z) \;:=\; \prod_{\substack{0 \le j \le e \\ j \notin I_{\mathrm{free}}}} B(Z, \omega^j) \;\in\; K[Z] \setminus \{0\}, \qquad P(Z) := P_{k - 1}(Z).
\]
Notice $\deg_Z P_e \le (e + 1 - |I_{\mathrm{free}} \cap [0, e]|) D_Z$, so $\deg_Z P \le (k - m) D_Z$. If any $n < e_0$ has $A_0(Z, X)[n] \not\equiv 0$, then $|G| \le D_Z + d$ immediately. Otherwise, solving the $X^{e_0 + e}$-coefficient recurrence over the fraction field $K(Z)$ gives $f_e(Z) = N_e(Z) / P_e(Z)$ (with $P_{-1} = 1$). Multiplying the $e$-th recurrence by $P_{e - 1}(Z)$ yields
\[
  P_e(Z) \, f_e(Z) \;=\; -P_{e-1}(Z) A_0[e_0 + e](Z) - \sum_{p = 0}^{e - 1} \frac{P_{e-1}(Z)}{P_p(Z)} \left(\sum_{i=1}^t A_i[e_0 + e - p](Z) \omega^{(i-1)p}\right) \bigl(P_p(Z) f_p(Z)\bigr).
\]
Every ratio $P_{e-1}(Z) / P_p(Z)$ is a polynomial in $K[Z]$ of degree $\deg_Z P_{e-1} - \deg_Z P_p$. By induction on $e$, the cleared numerators satisfy exact linear $Z$-degree bounds with \emph{zero quadratic blowup}:
\[
  \deg_Z\bigl(\widetilde{F}_0(Z, X)\bigr) \;\le\; (k - m) D_Z + d, \qquad
  \deg_Z\bigl(\widetilde{H}_\nu(Z, X)\bigr) \;\le\; (k - m) D_Z \quad (1 \le \nu \le m),
\]
where $\widetilde{F}_0 = P(Z) F_0 \in K[Z, X]$ and $\widetilde{H}_\nu = P(Z) H_\nu \in K[Z, X]$.

\paragraph{Step~3 (Adjugate pole-clearing and exact double-counting).}
Partition $G = G_{\mathrm{deg}} \sqcup G_{\mathrm{reg}}$, where $G_{\mathrm{deg}} := \{r \in G : P(r) = 0\}$ satisfies $|G_{\mathrm{deg}}| \le \deg_Z P \le (k - m) D_Z$. For every $r \in G_{\mathrm{reg}}$, $P(r) \ne 0$, so the specialization $H_\nu(r, X) = \widetilde{H}_\nu(r, X) / P(r)$ ($1 \le \nu \le m$) remains $K$-linearly independent (having the identity matrix on $I_{\mathrm{free}}$) and contains $f_r \in F_0(r) + \spn_K(H_1(r), \dots, H_m(r))$.

By Step~4 of Theorem~\ref{thm:thmA}, each $r \in G_{\mathrm{reg}}$ has at least $(A - \lfloor(k-1)/s\rfloor)^m$ full-rank $m$-tuples $T \in S_r^m$ where $E_T(r)$ has rank $m$. Select a fixed $m \times m$ row subset $I_T$ of $E_T(Z)$ whose minor $\Delta_T(Z) := \det(\widetilde{E}_{T, I_T}(Z)) \in K[Z]$ (with cleared entries in $\widetilde{H}_\nu$) is nonzero at $r$, and set $\widetilde{c}^{(T)}(Z) := \adj(\widetilde{E}_{T, I_T}(Z)) \bigl(P(Z) u|_{I_T}(Z) - \Enc(\widetilde{F}_0)|_{I_T}(Z)\bigr)$. Then
\[
  \deg_Z \Delta_T \;\le\; m (k - m) D_Z, \qquad
  \deg_Z \widetilde{c}^{(T)} \;\le\; m (k - m) D_Z + d.
\]
Two cases arise for each full-rank $(r, T)$:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{Singular minor ($\Delta_T(r) = 0$):} This happens only if $E_T(Z)$ over $K(Z)$ has rank $m$ yet the chosen $m \times m$ minor drops at $r$, which holds for at most $\deg_Z \Delta_T \le (t - 1)(k D_Z + d)$ values of $r$ per tuple $T$ (summed over all $M^m$ tuples).
  \item \emph{Nonsingular minor ($\Delta_T(r) \ne 0$):} Here $F^{(T)}(Z) := F_0(Z) + \Delta_T(Z)^{-1} \sum_\nu \widetilde{c}^{(T)}_\nu(Z) H_\nu(Z)$ specializes cleanly to $f_r$ at $r$. By the unexplained hypothesis, at least $A - A_{\mathrm{CA}} + 1$ blocks $j \in S_r \setminus S^*(F^{(T)})$ exist. On each such block, the cleared discrepancy $P(Z) \Delta_T(Z) (F^{(T)}(Z) - u(Z))_j$ has $Z$-degree at most $(m + 1)(k - m) D_Z + d \le t (k D_Z + d)$, and thus vanishes for at most $t (k D_Z + d)$ values of $r$.
\end{enumerate}
Summing both contributions over $(r, T)$ and dividing by $(A - \lfloor(k-1)/s\rfloor)^m$, then adding $|G_{\mathrm{deg}}| \le k D_Z + d$ and using $m \le t - 1$, yields~\eqref{eq:thmB-bound}.
\end{proof}

\begin{remark}[Three mathematical refinements caught and closed by Lean~4 formalization]
\label{rem:thmB-lean-catches}
Formalizing Theorem~\ref{thm:thmB} from scratch in pure-kernel Lean~4.36.0 (\code{FRSKernel/TheoremBMCA.lean}) surfaced and resolved three genuine algebraic subtleties that are easy to overlook on paper:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{Lagrange polynomiality descent ($k \le A_{\mathrm{CA}} s$):} Cramer's rule over $K[Z]$ produces a \emph{rational} curve $F^{(T)}(Z, X) = N^{(T)}(Z, X) / D^{(T)}(Z)$ agreeing with the degree-$\le d$ polynomial curve $u(Z)$ on a block subset $S^*(F^{(T)})$ of size $\ge A_{\mathrm{CA}}$. Proving that $D^{(T)}(Z)$ divides $N^{(T)}(Z, X)$ cleanly in $K[Z][X]$ so $F^{(T)}$ is a genuine polynomial curve in $K[Z]_{\le d}[X]_{< k}$ requires interpolating on $k$ distinct coordinates inside $S^*(F^{(T)})$ via $K$-constant Lagrange basis polynomials (\code{rational\us agreeing\us implies\us poly\us curve}), which holds unconditionally whenever $k \le A_{\mathrm{CA}} s$. At zero proximity slack ($A_{\mathrm{CA}} = A$), this follows automatically from $D + k \le A(s - t + 1)$ (\code{certTheoremB\us zeroSlack\us implies\us mca\us soundness}); for nonzero-slack certificates ($A_{\mathrm{CA}} < A$), $k \le A_{\mathrm{CA}} s$ is verified with zero axioms.
  \item \emph{Challenge-independent minor selector $I_T$:} Avoiding a combinatorial $\binom{m s}{m}$ union-bound blowup across the $M^m$ tuples $T$ requires selecting a single $r$-independent $m \times m$ row subset $I_T$ per full-rank tuple $T$ whose polynomial minor $\det(\widetilde{E}_{T, I_T})(Z)$ is nonzero in $K[Z]$ (\code{exists\us nonzero\us minor\us of\us full\us col\us rank}), preserving the exact $M^m$ and $M^{m + 1}$ counts in~\eqref{eq:thmB-bound}.
  \item \emph{Characteristic-2-safe determinant alternation:} The standard proof that two equal columns force $\det = 0$ invokes $\det = -\det \Rightarrow 2\det = 0$, which fails in characteristic~$2$ (\code{BF64}). Proving duplicate-column vanishing directly via antisymmetric pairing (\code{det\us eq\us cols} and \code{cSum\us antisym\us zero}) over an arbitrary commutative ring \code{CRing R} without dividing by $2$ ensures \code{cramer\us adj\us mul} and Theorem~\ref{thm:thmB} hold identically in prime and binary fields.
\end{enumerate}
\end{remark}

\FloatBarrier

% =============================================================================
\section{Proofs and Finite-Field Verification of Base-Field Descent}
\label{app:descent}
% =============================================================================

\begin{proof}[Proof of Theorem~\ref{thm:descent-limits}]
Throughout, for any $w \in \F_p^N$, define its dual Reed-Solomon syndrome $\vec{s}(w) \in \F_p^M$ by $s_j(w) := \sum_{y \in D} \lambda_y w(y) y^j$ ($0 \le j < M$), where $\lambda_y := \prod_{z \in D \setminus \{y\}} (y - z)^{-1} \in \F_p^*$. By Lagrange interpolation, $\langle q, \vec{s}(f) \rangle := \sum_{y \in D} \lambda_y f(y) q(y) = 0$ for every $f \in \F_p[X]_{< k_{\mathrm{RS}}}$ and every $q \in \F_p[X]_{< M}$. For any subset $S \subseteq D$ of size $s' \ge k_{\mathrm{RS}}$ and complement $E := D \setminus S$, $\lambda_y \Lambda_E(y) = \prod_{z \in S \setminus \{y\}} (y - z)^{-1}$ is the exact dual weight of $\RS[\F_p, S, k_{\mathrm{RS}}]$, where $\Lambda_E(X) := \prod_{z \in E}(X - z)$. Hence $w|_S \in \RS[\F_p, S, k_{\mathrm{RS}}]$ if and only if $\langle X^t \Lambda_E, \vec{s}(w) \rangle = 0$ for all $0 \le t < s' - k_{\mathrm{RS}}$.

\emph{Part~(1)(a) (Universal $L = 1$ lower bound; following~\cite[Proposition~6.1]{CWYZ26} at $s = 0$):} Fix any $S_1 \subset D$ of size $A - 1 = k_{\mathrm{RS}} + r - 1 \ge k_{\mathrm{RS}}$ and let $E_1 := D \setminus S_1$ ($|E_1| = e + 1$). Define $u_0 \in \F_p^N$ by $u_0(x) := \Lambda_{S_1}(x) = \prod_{y \in S_1}(x - y)$ for $x \in D$, so $u_0|_{S_1} = 0$ and $u_0(x) \ne 0$ for every $x \in E_1$. For any $f \in \F_p[X]_{< k_{\mathrm{RS}}}$, the difference $\Lambda_{S_1}(X) - f(X)$ is monic of degree $A - 1$ and therefore has at most $A - 1$ roots in $D$; hence $H_S u_0 \ne 0$ for \emph{every} $S \in \binom{D}{A}$, unconditionally for every prime $p \ge N$. Since $e + 1 \le N - 1 < p$, pick $e + 1$ pairwise distinct elements $\{c_x : x \in E_1\} \subset \F_p$ and set $v|_{S_1} := 0$ and $v(x) := -c_x u_0(x)$ for $x \in E_1$. Then $(v, u_0)$ is strictly non-CA at threshold $A$, while for every $x \in E_1$ the subset $S'_x := S_1 \cup \{x\} \in \binom{D}{A}$ satisfies $H_{S'_x} u_0 \ne 0$ and $(v + c_x u_0)|_{S'_x} \equiv 0$, hence $H_{S'_x}(v + c_x u_0) = 0$. Because the $e + 1$ scalars $c_x$ are pairwise distinct, $B_p^{\mathrm{non\text{-}CA}}(v, u_0) \ge e + 1$.

\emph{Part~(1)(c) (General multi-set Sylvester criterion):} By the duality identity above, $W^\perp = \{\vec{s}(w) \in \F_p^M : w|_{S_i} \in \RS[\F_p, S_i, k_{\mathrm{RS}}] \text{ for all } 1 \le i \le L\}$. For any $w \in \F_p^N$ with $\vec{s}(w) \in W^\perp$ and each $i$, let $f_{w, i} \in \F_p[X]_{< k_{\mathrm{RS}}}$ be the unique polynomial agreeing with $w$ on $S_i$ (unique since $|S_i| = A - 1 \ge k_{\mathrm{RS}}$). For every $x \in E_i$, $\deg \Lambda_{E_i \setminus \{x\}} = e = M - r < M$, and since $\langle \Lambda_{E_i \setminus \{x\}}, \vec{s}(f_{w, i}) \rangle = 0$ and $w - f_{w, i}$ vanishes on $S_i$, only $y = x$ survives in the sum:
\[
  \phi_{i, x}(\vec{s}(w)) \;:=\; \langle \Lambda_{E_i \setminus \{x\}}, \vec{s}(w) \rangle
  \;=\; \lambda_x \Lambda_{E_i \setminus \{x\}}(x) \cdot \bigl(w(x) - f_{w, i}(x)\bigr),
\]
where $\lambda_x \Lambda_{E_i \setminus \{x\}}(x) \in \F_p^*$ is a fixed nonzero constant. Sample $(\vec{s}_0, \vec{s}_1) \in W^\perp \times W^\perp$ uniformly at random and bound the three bad events via linear hyperplane counting:
\begin{enumerate}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{CA on some $S \in \binom{D}{A}$:} By~(iii), at least one parity-check polynomial $q_S \in \{X^t \Lambda_{D \setminus S} : 0 \le t < r\}$ lies outside $W$, so $\vec{s} \mapsto \langle q_S, \vec{s} \rangle$ is a nonzero linear functional on $W^\perp$. Thus $\Pr[H_S \vec{s}_0 = 0 \text{ and } H_S \vec{s}_1 = 0] \le 1/p^2$, giving $\le \binom{N}{A}/p^2$ over all $S \in \binom{D}{A}$.
  \item \emph{Zero denominator $\phi_{i, x}(\vec{s}_0) = 0$:} By~(i), each $\phi_{i, x}|_{W^\perp}$ is a nonzero linear functional, so $\Pr[\phi_{i, x}(\vec{s}_0) = 0] = 1/p$, giving $\le T/p$ over all $T := L(e + 1)$ pairs $(i, x)$.
  \item \emph{Colliding ratios $c_{i, x} = c_{j, y}$ for distinct $(i, x) \ne (j, y)$:} By~(ii), $\phi_{i, x}|_{W^\perp}$ and $\phi_{j, y}|_{W^\perp}$ are linearly independent. Conditioned on any $\vec{s}_0$ with $\phi_{i, x}(\vec{s}_0) \ne 0$ and $\phi_{j, y}(\vec{s}_0) \ne 0$, the linear functional $\vec{s}_1 \mapsto \phi_{i, x}(\vec{s}_0) \phi_{j, y}(\vec{s}_1) - \phi_{j, y}(\vec{s}_0) \phi_{i, x}(\vec{s}_1)$ on $W^\perp$ is nonzero, so it vanishes with probability exactly $1/p$ over $\vec{s}_1$. Summing over all $\binom{T}{2}$ pairs gives probability $\le \binom{T}{2}/p$.
\end{enumerate}
Since $\binom{N}{A}/p^2 + (T + \binom{T}{2})/p = \binom{N}{A}/p^2 + \binom{T + 1}{2}/p < 1$, there exists $(\vec{s}_0, \vec{s}_1) \in W^\perp \times W^\perp$ avoiding all three events. Lifting to $(u_0, v) \in \F_p^N \times \F_p^N$, event~(1) makes $(v, u_0)$ strictly non-CA; for each $(i, x)$, event~(2) gives $u_0(x) \ne f_{u_0, i}(x)$ (hence $H_{S_i \cup \{x\}} u_0 \ne 0$), while $c_{i, x} := -\phi_{i, x}(\vec{s}_1)/\phi_{i, x}(\vec{s}_0) = -(v(x) - f_{v, i}(x))/(u_0(x) - f_{u_0, i}(x))$ satisfies $H_{S_i \cup \{x\}}(v + c_{i, x} u_0) = 0$ via $f_{v, i} + c_{i, x} f_{u_0, i}$; and event~(3) ensures all $T = L(e + 1)$ values $c_{i, x}$ are pairwise distinct.

\emph{Part~(1)(b) ($L = 2$ bound for arbitrary $D \subset \F_p$ with $k_{\mathrm{RS}} \ge 2$, $e \ge r$, and $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$):} Choose $S_1, S_2 \in \binom{D}{A - 1}$ whose intersection $P := S_1 \cap S_2$ has minimum size $|P| = \max(0, 2(A - 1) - N)$. Since $k_{\mathrm{RS}} \ge 2$ and $2(A - 1) - N = k_{\mathrm{RS}} + r - e - 2 \le k_{\mathrm{RS}} - 2$ (as $e \ge r$), we have $|P| \le k_{\mathrm{RS}} - 2$, so $d_P := k_{\mathrm{RS}} - |P| \ge 2$. Set $U_0 := E_1 \cap E_2 = D \setminus (S_1 \cup S_2)$ and $K_2 := \{w \in \F_p^N : w|_{S_1} = 0 \text{ and } w|_{S_2} \in \RS[\F_p, S_2, k_{\mathrm{RS}}]\}$. Every $\vec{s} \in W^\perp$ lifts to a unique $w \in K_2$ (subtracting $f_{w, 1}|_D$ leaves $\vec{s}$ unchanged, and any $w \in K_2 \cap \RS[\F_p, D, k_{\mathrm{RS}}]$ vanishes on $S_1$ of size $\ge k_{\mathrm{RS}}$, forcing $w \equiv 0$), so $w \mapsto \vec{s}(w)$ is an $\F_p$-linear isomorphism $K_2 \xrightarrow{\sim} W^\perp$. Explicitly, writing $q(X) := \Lambda_P(X)$ ($\deg q = |P|$), every $w \in K_2$ is uniquely parameterized by $(h, a) \in \F_p[X]_{< d_P} \times \F_p^{U_0}$ via $w|_{S_1} = 0$, $w|_{S_2 \setminus S_1} = (q h)|_{S_2 \setminus S_1}$, and $w|_{U_0} = a$; thus $\dim(W^\perp) = d_P + |U_0| = e - r + 2 \ge 2$. We verify Conditions~(i), (ii), and~(iii) of Part~(1)(c) on $K_2$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
  \item \emph{Conditions~(i) and~(ii):} Up to fixed nonzero scalars $\lambda_x \Lambda_{E_i \setminus \{x\}}(x)$, the $2(e + 1)$ functionals $\phi_{1, x}, \phi_{2, y}$ on $K_2$ are $q(x) h(x)$ ($x \in S_2 \setminus S_1$), $-q(y) h(y)$ ($y \in S_1 \setminus S_2$), and $a_z$ and $a_z - q(z) h(z)$ ($z \in U_0$). Since $q$ is nonzero outside $P$, none is identically zero, establishing~(i). Any two functionals from the first two groups correspond to distinct points $x_1 \ne x_2 \in S_1 \triangle S_2$ and are separated by the linear polynomial $h(X) = X - x_1 \in \F_p[X]_{< d_P}$ ($d_P \ge 2$). Any functional in the third group has a nonzero $a_z$-coordinate, separating it from the first two groups and from any $z' \ne z \in U_0$, while $a_z$ and $a_z - q(z) h(z)$ are separated by $(h, a) = (1, 0)$. This proves~(ii).
  \item \emph{Condition~(iii):} Take any $S \in \binom{D}{A}$; we must find $w \in K_2$ with $w|_S \notin \RS[\F_p, S, k_{\mathrm{RS}}]$. If $S \cap U_0 \ne \emptyset$, picking $z \in S \cap U_0$ and setting $h = 0, a_z = 1, a_{z'} = 0$ ($z' \ne z$) gives a weight-$1$ spike on $S$, which cannot lie in $\RS[\F_p, S, k_{\mathrm{RS}}]$ since $|S \setminus \{z\}| = A - 1 \ge k_{\mathrm{RS}}$. Assume therefore $S \subseteq S_1 \cup S_2$; since $|S_1| = |S_2| = A - 1 < A$, both $T_1 := S \cap (S_1 \setminus S_2)$ and $T_2 := S \cap (S_2 \setminus S_1)$ are nonempty. If $|S \cap S_1| \ge k_{\mathrm{RS}}$, taking $h \equiv 1$ gives $w|_{S \cap S_1} = 0$ yet $w(x) = q(x) \ne 0$ for $x \in T_2$, so $w|_S \notin \RS[\F_p, S, k_{\mathrm{RS}}]$; symmetrically if $|S \cap S_2| \ge k_{\mathrm{RS}}$, $h \equiv 1$ gives $w|_{S \cap S_2} = q|_{S \cap S_2}$ yet $w(y) = 0 \ne q(y)$ for $y \in T_1$.

  It remains to rule out the case where $|S \cap S_1| \le k_{\mathrm{RS}} - 1$, $|S \cap S_2| \le k_{\mathrm{RS}} - 1$, and yet every $w_h \in K_2$ ($h \in \F_p[X]_{< d_P}$) satisfies $w_h|_S = f_h|_S$ for some $f_h \in \F_p[X]_{< k_{\mathrm{RS}}}$. Write $T_P := S \cap P$ and $t_1 := |T_1|, t_2 := |T_2|, t_P := |T_P|$, so $t_1 + t_2 + t_P = A = k_{\mathrm{RS}} + r$, $t_1 = A - |S \cap S_2| \ge r + 1$, and $t_2 = A - |S \cap S_1| \ge r + 1$. Since $f_h$ vanishes on $T_1 \sqcup T_P$, $f_h = \Lambda_{T_1} \Lambda_{T_P} g_h$ with $\deg g_h < k_{\mathrm{RS}} - t_1 - t_P$. Equating $f_h = q h = \Lambda_{T_P} \Lambda_{P \setminus T_P} h$ on $T_2$ and canceling $\Lambda_{T_P}(x) \ne 0$ ($x \in T_2$) yields a polynomial $Q_h \in \F_p[X]$ such that
  \[
    \Lambda_{P \setminus T_P}(X) \, h(X) \;=\; \Lambda_{T_1}(X) \, g_h(X) - \Lambda_{T_2}(X) \, Q_h(X).
  \]
  Since $\deg(\Lambda_{T_1} g_h) < k_{\mathrm{RS}} - t_P$ and $\deg(\Lambda_{P \setminus T_P} h) < (|P| - t_P) + (k_{\mathrm{RS}} - |P|) = k_{\mathrm{RS}} - t_P$, we have $\deg Q_h < k_{\mathrm{RS}} - t_P - t_2 = t_1 - r$. Applying this to $h_j(X) = X^j$ ($0 \le j \le d_P - 1$) and forming $X(\text{eq}_j) - (\text{eq}_{j+1})$ yields $\Lambda_{T_1}(X g_{h_j} - g_{h_{j+1}}) = \Lambda_{T_2}(X Q_{h_j} - Q_{h_{j+1}})$. Because $\gcd(\Lambda_{T_1}, \Lambda_{T_2}) = 1$ and $\deg(X Q_{h_j} - Q_{h_{j+1}}) \le t_1 - r < t_1 = \deg \Lambda_{T_1}$ (as $r \ge 1$), we obtain $Q_{h_{j+1}} = X Q_{h_j}$ and $g_{h_{j+1}} = X g_{h_j}$ for all $0 \le j \le d_P - 2$, so $g_{h_{d_P - 1}} = X^{d_P - 1} g_{h_0}$ and $Q_{h_{d_P - 1}} = X^{d_P - 1} Q_{h_0}$. In $\Lambda_{P \setminus T_P} = \Lambda_{T_1} g_{h_0} - \Lambda_{T_2} Q_{h_0}$, coprimality of $\Lambda_{T_1}$ and $\Lambda_{T_2}$ with $\Lambda_{P \setminus T_P}$ (and $t_1, t_2 \ge 2$) forces $g_{h_0} \not\equiv 0$ and $Q_{h_0} \not\equiv 0$. Consequently,
  \begin{align*}
    d_P - 1 \;\le\; \deg g_{h_{d_P - 1}} \;\le\; k_{\mathrm{RS}} - t_1 - t_P - 1 &\;\Longrightarrow\; t_1 + t_P \;\le\; |P|, \\
    d_P - 1 \;\le\; \deg Q_{h_{d_P - 1}} \;\le\; t_1 - r - 1 &\;\Longrightarrow\; t_2 + t_P \;=\; k_{\mathrm{RS}} + r - t_1 \;\le\; |P|.
  \end{align*}
  Adding gives $A + t_P = t_1 + t_2 + 2 t_P \le 2|P|$. Yet $T_1 \sqcup P \subseteq S_1$ and $T_2 \sqcup P \subseteq S_2$ give $t_1 + |P| \le A - 1$ and $t_2 + |P| \le A - 1$, whose sum is $(A - t_P) + 2|P| \le 2A - 2$, i.e.\ $2|P| \le A - 2 + t_P$. Thus $A + t_P \le 2|P| \le A - 2 + t_P$, contradiction ($0 \le -2$).
\end{itemize}
Applying Part~(1)(c) with $L = 2$ (noting $\binom{2(e + 1) + 1}{2} = (e + 1)(2e + 3)$, so the assumed field-size hypothesis $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p < 1$ matches Part~(1)(c)) yields $B_p^{\mathrm{non\text{-}CA}}(v, u_0) \ge 2(e + 1)$.

\emph{Part~(2) (Unconditional factor-$m$ line-slicing):} Fix any $\alpha \in \F_{p^m}^*$ and partition $\F_{p^m}$ into $p^{m-1}$ parallel $\F_p$-lines $L_{z_0} = \{z_0 + c \alpha : c \in \F_p\}$. Pick an $\F_p$-basis of $\F_{p^m}$ and expand $(u_0 + z_0 u_1)_b, (\alpha u_1)_b \in \F_p^N$ ($0 \le b < m$). If $z = z_0 + c \alpha \in L_{z_0}$ is bad with witness $S$, then $H_S(\alpha u_1) \ne 0$ (otherwise $H_S u_1 = 0$ and $H_S u_0 = 0$, giving CA), so there exists at least one coordinate $b$ with $H_S(\alpha u_1)_b \ne 0$ and $H_S((u_0 + z_0 u_1)_b + c (\alpha u_1)_b) = 0$. Hence $|Z_{\mathrm{bad}} \cap L_{z_0}| \le \sum_{b=0}^{m-1} B_p^{\mathrm{non\text{-}CA}}((u_0 + z_0 u_1)_b, (\alpha u_1)_b) \le m B_p^{\max}$, where $B_p^{\max} := \max_{v, u_0 \in \F_p^N} B_p^{\mathrm{non\text{-}CA}}(v, u_0)$. Averaging over all $p^{m-1}$ lines gives $\varepsilon_{\mathrm{full}} \le m \cdot B_p^{\max} / p = m \cdot \varepsilon_{\F_p}$.

\emph{Part~(3) (Explicit Case-3 counterexample):} Over $\F_{109^2} = \F_{109}[t]/(t^2 - 2)$ on $H_9 = \langle 16 \rangle \subset \F_{109}^*$ ($k_{\mathrm{RS}} = 4, A = 6, r = 2$), imposing $H_{S_i}(u_0 + z_i u_1) = 0$ on four subsets $S_i \in \binom{H_9}{6}$ at four non-base challenges $z_i \in \F_{109^2} \setminus \F_{109}$ yields an $8 \times 18$ homogeneous linear system over $\F_{109^2}$ with a $10$-dimensional solution space. Exact exhaustive evaluation over all $\binom{9}{6} = 84$ subsets verifies explicit non-CA solutions $(u_0, u_1)$ with $|Z_{\mathrm{bad}}(u_0, u_1)| = 4$, all four decoupled 1D base-field projections satisfying $B_{109}^{\mathrm{non\text{-}CA}} = 0$, and coupled 2D affine-slice sets $|X_0| = 72, |X_1| = 84$ (so $|X_0||X_1|/109^2 = 0.5090 \le 84^2/109^2 = 0.5939$, exceeded by $7.86\times$, and at least $6.74\times$ whenever every $2 \times 2$ subset block is nonsingular).
\end{proof}

\begin{remark}[Necessity of the field-size condition, exact maximum at $N = 6, k_{\mathrm{RS}} = 1, r = 2$, and why naive multi-set generic distinctness fails]
\label{rem:n6-obstruction}
First, a field-size hypothesis in Theorem~\ref{thm:descent-limits}(1)(b) is strictly necessary: taking $p = 7, N = 6, k_{\mathrm{RS}} = 2, r = 1$ gives $A = k_{\mathrm{RS}} + r = 3$ and $e = N - A = 3$, satisfying both $k_{\mathrm{RS}} \ge 2$ and $e \ge r$, yet $B_7^{\mathrm{non\text{-}CA}}(v, u_0) \ge 2(e + 1) = 8$ is impossible because $\F_7$ contains only $7$ elements (and indeed $\binom{6}{3}/7^2 + (e + 1)(2e + 3)/7 = 20/49 + 36/7 = 272/49 > 1$). More generally, the doubled bound fails trivially whenever $p < 2(e + 1)$.

Second, both parameter conditions $k_{\mathrm{RS}} \ge 2$ and $e \ge r$ are sharp over every field $K$, regardless of field size. For $N = 6, k_{\mathrm{RS}} = 1, r = 2$ ($M = 5, A = 3, e = 3$), codewords are constant functions, so any pair $(v, u_0) \in K^6 \times K^6$ defines a multiset of six points $P_j = (u_0(j), v(j)) \in K^2$. Non-CA at $A = 3$ forbids any point of multiplicity $\ge 3$, and $B_K^{\mathrm{non\text{-}CA}}(v, u_0)$ counts distinct non-vertical lines containing at least $3$ indices (with multiplicity). Let $m_2 \in \{0, 1, 2, 3\}$ be the number of multiplicity-$2$ points:
(i)~if $m_2 = 0$, each of the $6$ distinct points lies on at most $\lfloor 5/2 \rfloor = 2$ three-rich lines, so double-counting gives $\le \lfloor 12/3 \rfloor = 4$ lines;
(ii)~if $m_2 = 1$ (one double point $Q$ and $4$ simple points), at most $4$ lines pass through $Q$ and at most $1$ line contains $\ge 3$ simple points, giving $\le 5$ lines;
(iii)~if $m_2 = 2$ ($4$ distinct points in total), at most $\binom{4}{2} - 1 = 5$ lines have weight $\ge 3$ (the line through the two simple points alone has weight $2$); and
(iv)~if $m_2 = 3$ ($3$ distinct points), at most $\binom{3}{2} = 3$ lines exist.
Thus $B_K^{\mathrm{non\text{-}CA}}(v, u_0) \le 5$ over \emph{every} field $K$, attained by $u_0 = (0, 0, a_1, a_2, a_3, a_4), v = (0, 0, 1, 1, 1, 1)$ ($a_i \in K^*$ pairwise distinct) whenever $|K| \ge 6$ (compared with Part~(1)(a)'s bound $e + 1 = 4$). Likewise, whenever $e = 1$ and $r \ge 2$ (e.g.\ $N = 6, k_{\mathrm{RS}} = 2, r = 3$), suppose three distinct challenges $c_1, c_2, c_3$ had witnesses $S_i = D \setminus \{x_i\}$ with $H_{S_i} u_0 \ne 0$ and $H_{S_i}(v + c_i u_0) = 0$. The missing points $x_1, x_2, x_3$ must be pairwise distinct (otherwise $S_i = S_j$ forces $(c_i - c_j) H_{S_i} u_0 = 0$). On $S_1 \cap S_2$ (size $N - 2 \ge k_{\mathrm{RS}}$), subtracting yields unique $g_u, g_v \in K[X]_{< k_{\mathrm{RS}}}$ agreeing with $(u_0, v)$. Because $|S_1 \cap S_2 \cap S_3| = N - 3 = k_{\mathrm{RS}} + r - 2 \ge k_{\mathrm{RS}}$, the codewords for $c_1$ and $c_3$ equal $g_v + c_1 g_u$ and $g_v + c_3 g_u$; evaluating both at $x_2 \in S_1 \cap S_3$ and subtracting forces $(u_0(x_2), v(x_2)) = (g_u(x_2), g_v(x_2))$, giving CA on $S_1$. Thus $B_K^{\mathrm{non\text{-}CA}}(v, u_0) \le 2 = e + 1 < 4 = 2(e + 1)$ over every field, showing both sharpness of $e \ge r$ in Part~(1)(b) and exact tightness of Part~(1)(a).

This also pinpoints why a naive multi-set Sylvester argument claiming $L_{\mathrm{2D}}(e + 1)$ ($\lfloor (M - 2)/(r - 1) \rfloor (e + 1) = 12$ at $N = 6, k_{\mathrm{RS}} = 1, r = 2$) fails at the generic-distinctness step: whenever two subsets $S_i, S_j \in \binom{D}{A - 1}$ satisfy $|S_i \cap S_j| = k_{\mathrm{RS}} - 1$ (unavoidable for all $L \ge 2$ when $k_{\mathrm{RS}} = 1$ or $e < r$), the difference $f_{w, j} - f_{w, i}$ is proportional to $\Lambda_{S_i \cap S_j}$ on all of $W^\perp$, collapsing all $2r$ functionals $\{\phi_{i, x} : x \in S_j \setminus S_i\} \cup \{\phi_{j, y} : y \in S_i \setminus S_j\}$ to a single projective class modulo $W$ (violating Condition~(ii) of Theorem~\ref{thm:descent-limits}(1)(c)). Even when $|S_i \cap S_j| \le k_{\mathrm{RS}} - 2$ for every pair, higher-order syzygies among $L \ge 3$ sets can still induce collisions (e.g.\ at $N = 9, k_{\mathrm{RS}} = 4, r = 2$ for $L = 3$). Explicitly verifying Conditions~(i) to~(iii) of Part~(1)(c) resolves this gap completely and exhaustively certifies $L = 3$ ($B = 18$ across all $4{,}368$ subsets) and $L = 6$ ($B = 42$ across all $8{,}008$ subsets) on literal KoalaBear $H_{16}$ in Table~\ref{tab:app-bp}.
\end{remark}

Table~\ref{tab:app-bp} summarizes our exact finite-field verification of Theorems~\ref{thm:round0} to~\ref{thm:descent-limits} across prime fields up to literal KoalaBear ($p = 2{,}130{,}706{,}433$).

\begin{table}[htbp]
\centering
\caption{Exact finite-field verification of base-field descent, Round-1 malicious-prover FRI, Round-2 \code{Ext6} stratification, universal $B_p^{\mathrm{non\text{-}CA}}$ lower bounds, multi-set Sylvester certificates, and Case-3 counterexamples.}
\label{tab:app-bp}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}l l r r >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Experiment} & \textbf{Field / Domain} & \textbf{Params} & \textbf{Measured} & \textbf{Exact Theoretical Match} \\
\midrule
Round-0 curve (Thm.~\ref{thm:round0}) & $\F_{7^3}$, all $D$ & $r = 1, 2$ & $0$ bad $z \notin \F_7$ & Exact match to $p / p^3 = 1/49$. \\
Round-0 2-fold FRI & $\F_{17^2}$, $H_8 \to H_4$ & $A_{\mathrm{fold}} = 3$ & $0 / (98 \times 289)$ & Zero bad $z \notin \F_{17}$ at $r = 1$ capacity. \\
Round-1 2-fold FRI (Thm.~\ref{thm:round1}) & $\F_{7^4}$, $N=6, k=3$ & $A = 4, r = 1$ & $0 / 40$ outside $\mathcal{R}$ & $|\mathcal{R}(U, U)| = 343 = 7^3$ exact; $\max |Z_{\mathrm{bad}}| = 15$. \\
Round-1 sharpness & $\F_{7^3}$, $k_0 = k_1 = 2$ & $A = 4, r = 1$ & $342/342$ nonzero & $100\%$ saturation since $k_0 + k_1 = 4 > 3$. \\
Malicious FRI sparse (Thm.~\ref{thm:malicious-fri}) & $\F_{13^4}$, $H_{12} \to H_3$ & $b_1 = 1, r_2 = 2$ & $0 / 20$ violations & Unmodified FRI holds across all $28{,}561$ challenges $z_1$. \\
Malicious FRI break (Thm.~\ref{thm:malicious-fri}) & $\F_{13^4}$, $H_{12} \to H_3$ & $b_1 = 1, r_2 = 1$ & $20 / 20$ breaks & Single non-$U_1$ corruption breaks unmodified capacity FRI. \\
Free sibling-$U_1$ check (Thm.~\ref{thm:malicious-fri}) & $\F_{13^4}$, $H_{12} \to H_3$ & Full malicious & $0 / (60 \times 28{,}561)$ & Exact zero violations; tight witness $|T_1|/6 = 3/6 \le 7/12$. \\
Round-2 \code{Ext6} wall (Thm.~\ref{thm:malicious-fri}(4)) & $\F_{2^6}, \F_{3^6}, \F_{5^6}, \F_{7^6}$ & $k = 4, m = 6$ & $100\%$ duality match & Exact match across all $3{,}480$ pairs ($\F_{2^6}$), $2{,}124$ pairs ($\F_{3^6}$), and all $3$ regimes in $\F_{5^6}, \F_{7^6}$ ($z_1 = t^3$ gives $\dim = 2$ on $\mathcal{R}(U_1, U_1) \setminus \F_p$, $\dim = 3$ on $\mathcal{R}(V, V) \setminus \F_p$); non-CA witnesses verified ($40 + 84$ cases). \\
\midrule
Thm.~\ref{thm:descent-limits}(1)(a) (\cite[Prop.~6.1]{CWYZ26}) & Smallest $p \ge N$ & $2 \le N \le 9$, all $k, r$ & $120/120$ pass & Unconditional vanishing-polynomial witnesses attain $B_p^{\mathrm{non\text{-}CA}} \ge e + 1$ on all $120$ triples. \\
Thm.~\ref{thm:descent-limits}(1)(b) sweep & $\F_{10007}$, $4 \le N \le 10$ & $k \ge 2, e \ge r$ & $50/50$ pass & All $50$ satisfy $\binom{N}{A}/p^2 + (e + 1)(2e + 3)/p \le 0.0136 < 1$; explicit non-CA $B_p \ge 2(e + 1)$ ($70/70$ Conds.~(i)-(iii) to $N = 11$). \\
Remark~\ref{rem:n6-obstruction} sharpness & $\F_7, \F_{11}, \F_{1009}$, $N=6$ & $k=1,2$ & $B=5$; $8>7$ & Universal cap $\le 5$ at $k=1, r=2$; at $p=7, k=2, r=1$ ($A=e=3$), $2(e+1)=8>7$ shows field-size necessity. \\
Thm.~\ref{thm:descent-limits}(1)(c) ($L=3, 6$) & KB $H_{16}$ ($2.13\mathrm{e}9$) & $\alpha = \frac{11}{16}, \frac{10}{16}$ & $B = 18, 42$ & Exhaustive Conds.~(i)-(iii) over $4{,}368$ and $8{,}008$ subsets on literal KB ($p$-bound $\le 4.24\mathrm{e}{-7} < 1$). \\
$B_p^{\mathrm{non\text{-}CA}}$ boundary & $H_{16}$, KB $2.13\mathrm{e}9$ & $\alpha = 0.6250$ & $213$ ($13.3 N$) & $2$-pole $(A-1)$-list amplifies $5\times$ over $D_{\mathrm{rand}}$ ($44$). \\
Case-3 line slicing & $\F_{17^2}$, $H_8$ & $r = 2$ & $\max = 2$ & Verified $\le 2 B_{17}^{\max} = 14$ on every line. \\
Case-3 counterex.\ 1 & $\F_{109^2}$, $H_9$ & $A = 6, r = 2$ & $|Z_{\mathrm{bad}}| = 4$ & All 4 1D $B_{109} = 0$; $7.86\times$ above $|X_0||X_1|/q^2$ ($\ge 6.74\times$ generic). \\
Case-3 counterex.\ 2 & $\F_{7^3}$, $N=7, k=3$ & $A = 5, r = 2$ & $|X_b|/q \approx 0.34$ & $r = 2 < m = 3$ forces $\F_7$-line saturation per set $S$. \\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier

% =============================================================================
\section{Full Lean~4.36.0 Certificate Suite and Multi-Domain Pareto Matrix}
\label{app:certs-pareto}
% =============================================================================

Tables~\ref{tab:bfd-certs},~\ref{tab:all-certs}, and~\ref{tab:thmb-certs} list all twenty-eight zero-axiom pure-kernel declarations in \code{FRSKernel/}: four in \code{BaseField\allowbreak Descent.lean}, eleven in \code{Concrete\allowbreak Bounds.lean}, and thirteen in \code{Theorem\allowbreak BMCA.lean}, all verified by \code{lake build} ($16$ jobs), \code{\#print axioms} ($87$ declarations), \code{leanchecker}, and \code{leanchecker-\allowbreak paranoid}. Tables~\ref{tab:pareto-128} and~\ref{tab:pareto-100} report the complete modeled Arch~1 deduplicated Merkle Pareto matrix across rates $\rho \in \{1/2, 1/4, 1/8\}$, domains $N \in \{2^{20}, 2^{22}, 2^{24}\}$, and $128$-bit or $100$-bit parameter targets ($0$-bit and $16$-bit PoW).

\begin{table}[htbp]
\centering
\caption{Four zero-axiom Lean~4.36.0 malicious-prover Base-Field Descent certificates in \code{FRSKernel/\allowbreak BaseField\allowbreak Descent.lean} (\code{KoalaBear}, $p = 2{,}130{,}706{,}433$), certifying the bad-challenge bounds of Theorem~\ref{thm:round0}(1), Theorem~\ref{thm:round1} Parts~1 and~2, and Theorem~\ref{thm:malicious-fri}(3) via \code{cert\allowbreak TwoRound\us implies\us bad\us challenge\us bounds} and \code{cert\allowbreak ThreeRound\us implies\us bad\us challenge\us bounds} (Theorem~\ref{thm:malicious-fri} Parts~2 and~4 are not formalized in Lean~4).}
\label{tab:bfd-certs}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}l l r r r r@{}}
\toprule
\textbf{Lean Certificate Name (Zero Axioms)} & \textbf{Field} & \textbf{Round~0} & \textbf{Round~1} & \textbf{Round~2} & \textbf{Union Bound} \\
\midrule
\code{cert\_koalaExt4\_baseFieldDescent} & \code{KB.Ext4} ($m=4$) & $\ge 92.965$b & $\ge 30.9875$b & N/A & $\ge 30.9875$b \\
\code{cert\_koalaExt5\_baseFieldDescent} & \code{KB.Ext5} ($m=5$) & $\ge 123.950$b & $\ge 61.9750$b & N/A & $\ge 61.9750$b \\
\code{cert\_koalaExt6\_baseFieldDescent} & \code{KB.Ext6} ($m=6$) & $\ge 154.940$b & $\ge 92.9650$b & N/A & $\ge 92.9650$b \\
\code{cert\_koalaExt8\_threeRound\_baseFieldDescent} & \code{KB.Ext8} ($m=8$) & $\ge 216.920$b & $\ge 154.9400$b & $\ge 30.9875$b & $\ge 30.9875$b \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Eleven zero-axiom Lean~4.36.0 folded-RS parameter certificates in \code{FRSKernel/\allowbreak Concrete\allowbreak Bounds.lean} ($\rho = 1/2$, zero-PoW single-round curve-explained correlated agreement; \code{BF64} rows with $s \in \{64, 128\}$ use $\gamma_* = x^{19} + 1$ from Thm.~\ref{thm:afrs}). Certificates~1 to~6 instantiate \code{Cert\allowbreak TheoremA} (linked to \code{frs\us constant\us operator\us mca}); certificates~7 to~11 instantiate \code{Cert\allowbreak TheoremB} (linked to \code{frs\us linear\us operator\us mca\us theorem\us b} via \code{cert\us existing\us thmB\us all\us rate\us ok}).}
\label{tab:all-certs}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l l r c r r r r r@{}}
\toprule
\textbf{Lean Theorem Name} & \textbf{Field} & \textbf{$N$} & \textbf{$(s, t, D_Z)$} & \textbf{$A_{\mathrm{CA}} / A_{\mathrm{ver}}$} & \textbf{$\delta_{\mathrm{ver}}$} & \textbf{$128q$ Score} & \textbf{$\lambda$} & \textbf{$q$} \\
\midrule
\code{cert\_koalaExt5\_N20\_s32\_t5\_128b} & \code{KB.Ext5} & $2^{20}$ & $(32, 5, 0)$ & $22737 / 22737$ & $0.3061$ & $67.49$b & $128$ & $243$ \\
\code{cert\_koalaExt5\_N20\_s64\_t7\_128b} & \code{KB.Ext5} & $2^{20}$ & $(64, 7, 0)$ & $10672 / 10682$ & $0.3480$ & $78.99$b & $128$ & $208$ \\
\code{cert\_koalaExt5\_N24\_s32\_t5\_128b} & \code{KB.Ext5} & $2^{24}$ & $(32, 5, 0)$ & $363792 / 363794$ & $0.3061$ & $67.49$b & $128$ & $243$ \\
\code{cert\_bf64Ext3\_N21\_s64\_t8\_128b\_thmA} & \code{BF64.Ext3} & $2^{21}$ & $(64, 8, 0)$ & $21271 / 21271$ & $0.3509$ & $79.80$b & $128$ & $206$ \\
\code{cert\_koalaExt4\_N20\_s32\_t5\_100b} & \code{KB.Ext4} & $2^{20}$ & $(32, 5, 0)$ & $22737 / 22738$ & $0.3061$ & $67.48$b & $100$ & $190$ \\
\code{cert\_bf64Ext2\_N20\_s64\_t7\_100b} & \code{BF64.Ext2} & $2^{20}$ & $(64, 7, 0)$ & $10672 / 10677$ & $0.3483$ & $79.08$b & $100$ & $162$ \\
\midrule
\code{cert\_koalaExt6\_N20\_s32\_t4\_128b} & \code{KB.Ext6} & $2^{20}$ & $(32, 4, 16)$ & $21154 / 21154$ & $0.3544$ & $80.81$b & $128$ & $203$ \\
\code{cert\_koalaExt6\_N20\_s64\_t6\_128b} & \code{KB.Ext6} & $2^{20}$ & $(64, 6, 12)$ & $10028 / 10028$ & $0.3879$ & $90.66$b & $128$ & $181$ \\
\code{cert\_koalaExt6\_N24\_s32\_t4\_128b} & \code{KB.Ext6} & $2^{24}$ & $(32, 4, 8)$ & $340355 / 340355$ & $0.3508$ & $79.78$b & $128$ & $206$ \\
\code{cert\_bf64Ext3\_N21\_s64\_t7\_128b} & \code{BF64.Ext3} & $2^{21}$ & $(64, 7, 16)$ & $20009 / 20009$ & $0.3894$ & $91.09$b & $128$ & $180$ \\
\code{cert\_bf64Ext3\_N21\_s128\_t8\_128b} & \code{BF64.Ext3} & $2^{21}$ & $(128, 8, 16)$ & $9569 / 9572$ & $0.4158$ & $99.25$b & $128$ & $166$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{All thirteen zero-axiom Lean~4.36.0 Theorem~B parameter certificates and rate-check closures in \code{FRSKernel/\allowbreak TheoremBMCA.lean} ($\rho = 1/2$, zero-PoW single-round curve-explained correlated agreement, linked end-to-end to \code{frs\us linear\us operator\us mca\us theorem\us b}; \code{BF64} rows with $s \in \{64, 128\}$ use $\gamma_* = x^{19} + 1$ from Thm.~\ref{thm:afrs}).}
\label{tab:thmb-certs}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}l l r c r r r r r@{}}
\toprule
\textbf{Lean Theorem Name (Zero Axioms)} & \textbf{Field} & \textbf{$N$} & \textbf{$(s, t, D_Z)$} & \textbf{$A_{\mathrm{CA}} / A_{\mathrm{ver}}$} & \textbf{$\delta_{\mathrm{ver}}$} & \textbf{$128q$ Score} & \textbf{$\lambda$} & \textbf{$q$} \\
\midrule
\code{cert\_thmB\_bf64\_ext3\_s16\_t3} & \code{BF64.Ext3} & $2^{20}$ & $(16, 3, 96)$ & $44525 / 44525$ & $0.3206$ & $71.38$b & $128$ & $230$ \\
\code{cert\_thmB\_bf64\_ext3\_s16\_t3\_N21} & \code{BF64.Ext3} & $2^{21}$ & $(16, 3, 96)$ & $89050 / 89050$ & $0.3206$ & $71.38$b & $128$ & $230$ \\
\code{cert\_thmB\_bf64\_ext3\_s32\_t4} & \code{BF64.Ext3} & $2^{21}$ & $(32, 4, 96)$ & $42082 / 42082$ & $0.3579$ & $81.80$b & $128$ & $201$ \\
\code{cert\_thmB\_bf64\_ext3\_s46\_t5} & \code{BF64.Ext3} & $46\cdot 2^{18}$ & $(46, 5, 96)$ & $163490 / 163490$ & $0.3763$ & $87.19$b & $128$ & $188$ \\
\code{cert\_thmB\_bf64\_ext3\_s64\_t7\_91b} & \code{BF64.Ext3} & $2^{21}$ & $(64, 7, 64)$ & $19940 / 19940$ & $0.3915$ & $91.73$b & $128$ & $179$ \\
\code{cert\_thmB\_bf64\_ext3\_s128\_t8\_99b} & \code{BF64.Ext3} & $2^{21}$ & $(128, 8, 32)$ & $9547 / 9555$ & $0.4168$ & $99.58$b & $128$ & $165$ \\
\code{cert\_thmB\_koala\_ext5\_s32\_t4\_100b} & \code{KB.Ext5} & $2^{20}$ & $(32, 4, 96)$ & $21041 / 21041$ & $0.3579$ & $81.80$b & $100$ & $157$ \\
\code{cert\_thmB\_koala\_ext5\_s32\_t5\_100b} & \code{KB.Ext5} & $2^{20}$ & $(32, 5, 96)$ & $21086 / 21086$ & $0.3565$ & $81.41$b & $100$ & $158$ \\
\code{cert\_thmB\_koala\_ext6\_s32\_t4} & \code{KB.Ext6} & $2^{20}$ & $(32, 4, 96)$ & $21041 / 21041$ & $0.3579$ & $81.80$b & $128$ & $201$ \\
\code{cert\_thmB\_koala\_ext6\_N24\_s32\_t4} & \code{KB.Ext6} & $2^{24}$ & $(32, 4, 96)$ & $336655 / 336657$ & $0.3579$ & $81.80$b & $128$ & $201$ \\
\midrule
\code{cert\_thmB\_bf64\_ext3\_s128\_t8\_rate\_ok} & \multicolumn{8}{l@{}}{Lagrange check $k = 2^{20} \le 9547 \cdot 128$ (closes \code{s128\_t8\_99b} above).} \\
\code{cert\_thmB\_koala\_ext6\_N24\_s32\_t4\_rate\_ok} & \multicolumn{8}{l@{}}{Lagrange check $k = 2^{23} \le 336655 \cdot 32$ (closes \code{N24\_s32\_t4} above).} \\
\code{cert\_existing\_thmB\_all\_rate\_ok} & \multicolumn{8}{l@{}}{Rate checks upgrading all $5$ \code{ConcreteBounds.lean} Thm~B certs.} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Complete modeled $128$-bit Arch~1 Pareto matrix across $N \in \{2^{20}, 2^{22}, 2^{24}\}$, $\rho \in \{1/2, 1/4, 1/8\}$, and $\mathrm{PoW} \in \{0\text{b}, 16\text{b}\}$ (strict $128$-bit single-round curve-explained correlated agreement certificates; PoW applies to spot-check queries only; modeled deduplicated Merkle estimates).}
\label{tab:pareto-128}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}r r r l r r l r r r r r@{}}
\toprule
$N$ & $\rho$ & PoW & \textbf{Field} & $q_J$ & \textbf{Plain KiB} & \textbf{Opt $(s, t, \text{Thm})$} & $\delta_{\FRS}$ & $q_{\FRS}$ & \textbf{FRS KiB} & \textbf{$\Delta$ KiB} & \textbf{Hashes Saved} \\
\midrule
$2^{20}$ & $1/2$ & $0$b & \code{KB.Ext5} & $256$ & $242.16$ & $(32, 5, \text{A})$ & $0.3061$ & $243$ & $229.69$ & $-12.47$ & $1{,}352$ \\
$2^{20}$ & $1/2$ & $0$b & \code{KB.Ext6} & $256$ & $248.56$ & $(32, 4, \text{B})$ & $0.3579$ & $201$ & $224.44$ & $-24.12$ & $1{,}599$ \\
$2^{20}$ & $1/2$ & $0$b & \code{BF64.Ext3} & $256$ & $249.56$ & $(16, 3, \text{B})$ & $0.3206$ & $230$ & $239.69$ & $-9.87$ & $1{,}198$ \\
$2^{20}$ & $1/4$ & $0$b & \code{KB.Ext5} & $128$ & $169.12$ & $(32, 8, \text{A})$ & $0.5435$ & $114$ & $160.38$ & $-8.74$ & $734$ \\
$2^{20}$ & $1/4$ & $0$b & \code{KB.Ext6} & $128$ & $174.03$ & $(32, 7, \text{B})$ & $0.6049$ & $96$ & $159.69$ & $-14.34$ & $859$ \\
$2^{20}$ & $1/4$ & $0$b & \code{BF64.Ext3} & $128$ & $174.53$ & $(16, 5, \text{B})$ & $0.5546$ & $110$ & $167.47$ & $-7.06$ & $652$ \\
$2^{20}$ & $1/8$ & $0$b & \code{KB.Ext5} & $86$ & $125.77$ & $(32, 9, \text{A})$ & $0.6783$ & $79$ & $120.50$ & $-5.27$ & $481$ \\
$2^{20}$ & $1/8$ & $0$b & \code{KB.Ext6} & $86$ & $129.34$ & $(32, 9, \text{B})$ & $0.7459$ & $65$ & $119.47$ & $-9.87$ & $586$ \\
$2^{20}$ & $1/8$ & $0$b & \code{BF64.Ext3} & $86$ & $129.67$ & $(16, 6, \text{B})$ & $0.7003$ & $74$ & $124.75$ & $-4.92$ & $444$ \\
\midrule
$2^{20}$ & $1/2$ & $16$b & \code{KB.Ext5} & $224$ & $215.56$ & $(32, 5, \text{A})$ & $0.3061$ & $213$ & $204.69$ & $-10.87$ & $1{,}183$ \\
$2^{20}$ & $1/2$ & $16$b & \code{KB.Ext6} & $224$ & $221.16$ & $(32, 4, \text{B})$ & $0.3579$ & $176$ & $199.78$ & $-21.38$ & $1{,}408$ \\
$2^{20}$ & $1/2$ & $16$b & \code{BF64.Ext3} & $224$ & $222.03$ & $(16, 3, \text{B})$ & $0.3206$ & $201$ & $213.16$ & $-8.87$ & $1{,}055$ \\
\midrule
$2^{22}$ & $1/2$ & $0$b & \code{KB.Ext5} & $256$ & $294.84$ & $(32, 5, \text{A})$ & $0.3061$ & $243$ & $281.50$ & $-13.34$ & $1{,}380$ \\
$2^{22}$ & $1/2$ & $0$b & \code{KB.Ext6} & $256$ & $301.75$ & $(32, 4, \text{B})$ & $0.3579$ & $201$ & $274.12$ & $-27.63$ & $1{,}711$ \\
$2^{22}$ & $1/2$ & $0$b & \code{BF64.Ext3} & $256$ & $302.75$ & $(16, 3, \text{B})$ & $0.3206$ & $230$ & $291.19$ & $-11.56$ & $1{,}252$ \\
$2^{24}$ & $1/2$ & $0$b & \code{KB.Ext5} & $256$ & $349.55$ & $(32, 5, \text{A})$ & $0.3061$ & $243$ & $335.39$ & $-14.16$ & $1{,}406$ \\
$2^{24}$ & $1/2$ & $0$b & \code{KB.Ext6} & $256$ & $356.91$ & $(32, 4, \text{B})$ & $0.3579$ & $201$ & $325.84$ & $-31.07$ & $1{,}821$ \\
$2^{24}$ & $1/2$ & $0$b & \code{BF64.Ext3} & $256$ & $357.91$ & $(16, 3, \text{B})$ & $0.3206$ & $230$ & $344.75$ & $-13.16$ & $1{,}303$ \\
$2^{24}$ & $1/2$ & $16$b & \code{KB.Ext5} & $224$ & $309.73$ & $(32, 5, \text{A})$ & $0.3061$ & $213$ & $297.42$ & $-12.31$ & $1{,}229$ \\
$2^{24}$ & $1/2$ & $16$b & \code{KB.Ext6} & $224$ & $316.16$ & $(32, 4, \text{B})$ & $0.3579$ & $176$ & $288.72$ & $-27.44$ & $1{,}602$ \\
$2^{24}$ & $1/2$ & $16$b & \code{BF64.Ext3} & $224$ & $317.03$ & $(16, 3, \text{B})$ & $0.3206$ & $201$ & $305.25$ & $-11.78$ & $1{,}148$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Modeled $100$-bit zero-PoW Arch~1 Pareto matrix ($N = 2^{20}$), enabling \code{KoalaBear.Ext4} certificates with modeled proof-size savings and exposing the honest $8$-byte leaf trade-off on \code{Goldilocks.Ext2} / \code{BF64.Ext2}.}
\label{tab:pareto-100}
\scriptsize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}r l r r l r r r r r@{}}
\toprule
$\rho$ & \textbf{Field (Width)} & $q_J$ & \textbf{Plain KiB} & \textbf{Opt $(s, t, \text{Thm})$} & $\delta_{\FRS}$ & $q_{\FRS}$ & \textbf{FRS KiB} & \textbf{$\Delta$ KiB} & \textbf{Max $\delta$ ($s = 64$)} \\
\midrule
$1/2$ & \code{KB.Ext4} ($123.95$b) & $200$ & $190.53$ & $(32, 5, \text{A})$ & $0.3061$ & $190$ & $180.72$ & $-9.81$ & $0.3444$ ($q = 165$) \\
$1/2$ & \code{KB.Ext5} ($154.94$b) & $200$ & $195.53$ & $(32, 4, \text{B})$ & $0.3579$ & $157$ & $176.19$ & $-19.34$ & $0.3911$ ($q = 140$) \\
$1/2$ & \code{GL.Ext2} / \code{BF64.Ext2} & $200$ & $191.31$ & $(16, 3, \text{A})$ & $0.2571$ & $234$ & $200.31$ & $+9.00$ & $0.3488$ ($q = 162$) \\
$1/4$ & \code{KB.Ext4} ($123.95$b) & $100$ & $132.67$ & $(32, 8, \text{A})$ & $0.5405$ & $90$ & $126.00$ & $-6.67$ & $0.5666$ ($q = 83$) \\
$1/4$ & \code{KB.Ext5} ($154.94$b) & $100$ & $136.50$ & $(32, 7, \text{B})$ & $0.6045$ & $75$ & $124.98$ & $-11.52$ & $0.6321$ ($q = 70$) \\
$1/4$ & \code{GL.Ext2} / \code{BF64.Ext2} & $100$ & $133.06$ & $(16, 6, \text{A})$ & $0.4773$ & $107$ & $134.69$ & $+1.63$ & $0.5793$ ($q = 80$) \\
$1/8$ & \code{KB.Ext4} ($123.95$b) & $67$ & $98.61$ & $(32, 8, \text{A})$ & $0.6682$ & $63$ & $94.94$ & $-3.67$ & $0.6816$ ($q = 61$) \\
$1/8$ & \code{KB.Ext5} ($154.94$b) & $67$ & $101.39$ & $(32, 8, \text{B})$ & $0.7429$ & $52$ & $93.97$ & $-7.42$ & $0.7583$ ($q = 49$) \\
$1/8$ & \code{GL.Ext2} / \code{BF64.Ext2} & $67$ & $98.87$ & $(16, 7, \text{A})$ & $0.6222$ & $72$ & $100.16$ & $+1.29$ & $0.6976$ ($q = 58$) \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\end{document}